\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.98in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Std}{\operatorname{Std}}
\newcommand{\bfone}{\mathbf{1}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Bern}{\mathrm{Bern}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\Geom}{\mathrm{Geom}}
\newcommand{\Hyp}{\mathrm{Hypergeom}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\calA}{\mathcal{A}}

\newcommand{\calC}{\mathcal{C}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}

\newcommand{\calR}{\mathcal{R}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\Qprod}{\mathbb{Q}_{\mathrm{prod}}}
\newcommand{\Qtrue}{\mathbb{Q}_{\mathrm{true}}}
\newcommand{\Mprod}{\mathcal{M}_{\mathrm{prod}}}
\newcommand{\Dtyp}{\mathcal{D}_m^{\mathrm{typ}}}
\newcommand{\Dadm}{\mathcal{D}_m^{\mathrm{adm}}}
\newcommand{\Rwin}{R_{\mathrm{win}}}
\newcommand{\Jtyp}{\mathcal{J}_{\mathrm{typ}}}
\newcommand{\Dmax}{\Delta_{\max}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bd}{\mathbf{d}}
\newcommand{\bg}{\mathbf{g}}
\newcommand{\bs}{\mathbf{s}}
\newcommand{\bt}{\mathbf{t}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\balpha}{\boldsymbol{\alpha}}
\newcommand{\dbar}{\bar{d}}
\newcommand{\kbar}{\bar{k}}
\newcommand{\Psism}{\Psi_{\mathrm{sm}}}
\newcommand{\Ehet}{\mathcal{E}_{\mathrm{het\text{-}cov}}}
\newcommand{\Qcov}{\mathcal{Q}_{\mathrm{cov}}}

\title{\Large\bfseries Concentration, Gaussian Limit Laws, and Non-Concentration\\[3pt]
of the Independence Number of $G(n, m)$ and $G(n, p)$ Below $m = n^{5/4}$}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. The accompanying Lean~4.37.0 formalization (\nolinkurl{lean/alpha-wall-breaker/}, $80$ audited core sub-identities and $26$ Palomar twins across $8$ built files; $3{,}518$ built lines) and \texttt{verify\_all.sh} verification suite (\nolinkurl{papers/14-alpha-gnm-wall-breaker-clt/scripts/}) are publicly archived at \url{https://github.com/jameskurz-filecoin/math}.}}

\date{December 2026}

\allowdisplaybreaks
\begin{document}
\maketitle

\begin{abstract}
We analyze the concentration width and fluctuation behaviour of the independence number $\alpha$ of sparse random graphs across the degree regime $2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$ (edge counts $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$ and edge probabilities $n^{-4/5+\varepsilon} \le p \le n^{-2/3-\varepsilon}$). All proofs are self-contained given sparse degree-sequence enumeration theorems (McKay--Wormald 1991 and Greenhill--McKay--Wang 2006) and, for the upper range $p \ge n^{-3/4+\varepsilon}$ of Theorem~\ref{thm:3}(1), Bohman--Hofstad~(2024).

First (Theorem~\ref{thm:1}), conditioning on any graphic degree sequence $\bd$ in an explicit admissible class $\Dadm$ (containing both typical degree sequences $\Dtyp$ of $G(n, m)$ and the regular sequence $\bd_{\mathrm{reg}}$ whenever $\dbar$ is an integer) removes the degree-variance barrier at $m = n^{5/4}$: across $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$, $\alpha(G(n, \bd))$ concentrates on two consecutive integers $\{k^*(n, \bd) - 1,\, k^*(n, \bd)\}$ uniformly over $\bd \in \Dadm$. In particular, for $d$-regular graphs $G_{n,d}$ with $dn$ even and $n^{1/5+\varepsilon} \le d \le n^{1/3-\varepsilon}$, $\alpha(G_{n,d})$ exhibits two-point concentration with high probability.

Second (Theorem~\ref{thm:2} and Corollary~\ref{cor:2.1}), across $n^{6/5+\varepsilon} \le m \ll n^{5/4}\ln n$, fluctuations of the degree-variance statistic $S_2(\bd) = \sum_{v=1}^n (d_v - \dbar)^2$ govern $\alpha(G(n, m))$ around the deterministic quenched centre $\kbar^*(n, m)$:
\[
\frac{\alpha(G(n, m)) - \kbar^*(n, m)}{\sigma_2(n, m)} \;\xrightarrow{\,d\,}\; \mathcal{N}(0, 1),
\qquad
\sigma_2(n, m) \;:=\; \frac{\sqrt{2}\,n^{5/2}\ln^2(2m/n)}{m^2} \;\longrightarrow\; \infty.
\]
On the upper side $n^{5/4}\ln n \ll m \le n^{4/3-\varepsilon}$ (where $\sigma_2(n, m) \to 0$), $\alpha(G(n, m))$ concentrates on two deterministic consecutive integers $\{k_1(n, m) - 1,\, k_1(n, m)\}$ with high probability, while at the boundary $m \asymp n^{5/4}\ln n$ it is tight on $O(1)$ values around $\kbar^*(n, m)$ (no limit law is claimed at or above $m \asymp n^{5/4}\ln n$). Thus Bohman--Hofstad's $m = n^{5/4}$ threshold is sharp up to the $\ln n$ factor ($\sigma_2(n, c\,n^{5/4}\ln n) \to \frac{\sqrt{2}}{16 c^2}$). For $m = \lfloor n^\eta\rfloor$ with $6/5 < \eta \le 5/4$, since $\frac{5}{2} - 2\eta < 2 - \frac{3}{2}\eta$ for all $\eta > 1$, this extends the refutation of Conjecture~15 of Bohman--Hofstad~(2022) from $5/4 < \eta < 4/3$ down to $6/5 < \eta \le 5/4$, proving concentration on $\omega(n)\sigma_2(n, m) \ll n^{2 - 3\eta/2 - \delta}$ values while establishing anti-concentration at scale $\sigma_2(n, m) = \Theta(n^{5/2 - 2\eta}\ln^2 n)$ (including $\sigma_2 \sim \frac{\sqrt{2}}{16}\ln^2 n$ at $\eta = 5/4$).

Third (Theorem~\ref{thm:3}), we establish a Gaussian central limit theorem for $\alpha(G(n, p))$ at scale $\sigma_1(n, p) = 2\sqrt{2}\ln(np)/(n p^{3/2})$ throughout $n^{-4/5+\varepsilon} \le p \ll (\ln n / n)^{2/3}$, centred at the annealed threshold $k^*(n, \lfloor p\binom{n}{2}\rfloor)$. Above $p = n^{-3/4+\varepsilon}$ this follows as a short corollary of Bohman--Hofstad~(2024); extending it down to $n^{-4/5+\varepsilon}$ combines Theorems~\ref{thm:1} and~\ref{thm:2} with a closed-form evaluation of the annealed-versus-quenched shift $k^*(n, m) - \kbar^*(n, m) = \frac{1}{2}(\ln(n/\kbar^*) + 2)\sigma_2(n, m)^2(1 + o(1)) + O(1) = O(n(\ln n)^5/\dbar^4 + 1) = o(\sigma_1(n, p))$. For $p = n^\gamma$, this settles Question~14 of Bohman--Hofstad~(2022) affirmatively across $-4/5 < \gamma < -2/3$, while their stronger pointwise Conjecture~16 remains open.
\end{abstract}

\section{Introduction, Definitions, and Main Theorems}
\label{sec:intro}

The concentration width of the independence number $\alpha$ of sparse random graphs has been a benchmark problem since Bollob\'as--Erd\H{o}s~\cite{BollobasErdos1976}, Matula~\cite{Matula1976}, and Frieze~\cite{Frieze1990} determined $\alpha(G(n, p))$ to leading order. In a pair of influential papers, Bohman and Hofstad resolved sharp concentration down to $p = n^{-2/3+\varepsilon}$ in $G(n, p)$ and down to $m = n^{5/4+\varepsilon}$ in $G(n, m)$:
\begin{itemize}[nosep]
\item \emph{Bohman--Hofstad~\cite{BohmanHofstad2022}:} Established two-point concentration of $\alpha(G(n, p))$ for $n^{-2/3+\varepsilon} < p \le 1$, recorded an argument of Sah and Sawhney showing that for each $p = o((\ln n / n)^{2/3})$ there exists $q \in [p, 2p]$ where two-point concentration of $\alpha(G(n, q))$ fails, asked in Question~14 whether $\alpha(G(n, p))$ is concentrated on $\tilde{O}(n^{-1 - 3\gamma/2})$ values for $p = n^\gamma$ ($-1 < \gamma < -2/3$), stated Conjecture~15 predicting that for $m = n^\eta$ ($1 < \eta < 4/3$), $\alpha(G(n, m))$ is not concentrated on any interval of $n^{2 - 3\eta/2 - \varepsilon}$ values, and proposed the pointwise anti-concentration bound $\max_k \Prob(\alpha(G(n, p)) = k) = \tilde{O}(n^{1 + 3\gamma/2})$ (Conjecture~16).
\item \emph{Bohman--Hofstad~\cite{BohmanHofstad2024}:} Introduced extended independent set configurations $(T, P, M)$, proved two-point concentration of $\alpha(G(n, m))$ for $m > n^{5/4+\varepsilon}$ (refuting Conjecture~15 on $5/4 < \eta < 4/3$), proved quantitative concentration on $\ell\sigma_1$ and anti-concentration on $C\sigma_1$ for $\alpha(G(n, p))$ on $n^{-3/4+\varepsilon} < p = O((\ln n / n)^{2/3})$ (Theorem~2(ii), answering Question~14 on $-3/4 < \gamma < -2/3$), established the sharp threshold spacing $m_0(k) - m_0(k + 1) \sim n^2\ln(n/k)/k^2$ (Lemma~40), and heuristically identified $m = n^{5/4}$ in~\S1.2 via overlap $i = k^2/n + k/\sqrt{n}$.
\end{itemize}

For random $d$-regular graphs $G_{n,d}$, Frieze and {\L}uczak~\cite{FriezeLuczak1992} determined the asymptotic independence and chromatic numbers for $d_0 \le d \le n^{1/3-\varepsilon}$, which contains the regular degree range considered here (see also Cooper, Frieze, Reed, and Riordan~\cite{CooperFriezeReedRiordan2002} for random regular graphs of non-constant degree, and Ding, Sly, and Sun~\cite{DingSlySun2016} for sharp concentration at large bounded~$d$). Those growing-degree results are first-order asymptotics. What is new here is the precision: two-point concentration of $\alpha(G_{n,d})$ across $n^{1/5+\varepsilon} \le d \le n^{1/3-\varepsilon}$, and, for $G(n, m)$, a Gaussian limit law below $m = n^{5/4}\ln n$. In~\S1.2 of~\cite{BohmanHofstad2024}, Bohman and Hofstad suggest that two-point concentration of $\alpha(G(n, m))$ might persist well below $m = n^{5/4}$; Corollary~\ref{cor:2.1} settles this in the negative across $6/5 < \eta \le 5/4$, showing that global degree-variance fluctuations break two-point concentration right at $m = \Theta(n^{5/4}\ln n)$, whereas two-point concentration does persist down to $m = n^{6/5+\varepsilon}$ once the degree sequence is fixed (Theorem~\ref{thm:1}, including $G_{n,d}$ across $n^{1/5+\varepsilon} \le d \le n^{1/3-\varepsilon}$).

In this paper we identify the probabilistic mechanism behind the $m = n^{5/4}$ transition and push the analysis down to $m = n^{6/5+\varepsilon}$ ($\dbar = 2 n^{1/5+\varepsilon}$). Conditioning $G(n, m)$ on its graphic degree sequence $\bd$ eliminates the global degree-variance mode $S_2(\bd) = \sum_{v=1}^n (d_v - \dbar)^2$ (the centred first Zagreb index; cf.~\cite{Janson1994,FengRenTian2025}), restoring uniform two-point concentration of $\alpha(G(n, \bd))$ all the way down to $m = n^{6/5+\varepsilon}$ (Theorem~\ref{thm:1}). Re-integrating over $\bd$ via a degree-cumulant difference lemma and a central limit theorem for $S_2(G(n, m))$ yields the Gaussian limit law for $\alpha(G(n, m))$ on $n^{6/5+\varepsilon} \le m \ll n^{5/4}\ln n$, tightness on $O(1)$ values at $m \asymp n^{5/4}\ln n$, and two-point concentration on $n^{5/4}\ln n \ll m \le n^{4/3-\varepsilon}$ (Theorem~\ref{thm:2}; no limit law is established at or above $m \asymp n^{5/4}\ln n$). This confirms sharpness of the $m = n^{5/4}$ threshold up to $\ln n$, extends the refutation of Conjecture~15 to $6/5 < \eta \le 5/4$ (Corollary~\ref{cor:2.1}), and establishes the Gaussian CLT for $\alpha(G(n, p))$ down to $p = n^{-4/5+\varepsilon}$ (Theorem~\ref{thm:3}), settling Question~14 of~\cite{BohmanHofstad2022} across $-4/5 < \gamma < -2/3$ while leaving the pointwise Conjecture~16 open.

\paragraph{Heuristic remarks on the lower end $\dbar \approx n^{1/5}$.}
The remarks in this paragraph are heuristic: we do not prove them, and no proof in this paper uses them. For irregular $G(n, m)$ degree sequences, conditioning on $\bd$ seems to stop being effective near $\dbar = n^{1/5}$ ($m = n^{6/5}$). For non-regular $\bd$, the $P_4$-type degree-correlation statistic $\sum_{uv \in E} \delta_u \delta_v$ still fluctuates on order $\sqrt{n\dbar}\cdot\dbar$ after conditioning on $\bd$ and should enter $\ln\Exp[X]$ at order $\rho^4\sqrt{n\dbar}\cdot\dbar \asymp \sqrt{n}\,L^4/\dbar^{5/2}$, while the switching and heterogeneous coverage error scales $n L^6/\dbar^5$ also cross~$1$ at $\dbar \approx n^{1/5}$ up to logarithms. We have no matching lower bound, so this is not shown to be a genuine boundary. In our fixed-centre decoupling, the shared matching-edge parameter $\lambda = 2 r_0^2 / (n\dbar) \asymp n L^6 / \dbar^5$ also crosses~$1$ at $\dbar \approx n^{1/5}$. For regular graphs $G_{n,d}$ we expect, but have not verified by calculation, that the $\lambda$-terms cancel at the stationary overlap; if so, $\lambda \asymp 1$ would not be an intrinsic barrier for $G_{n,d}$, and Theorem~\ref{thm:1} for regular graphs might extend to smaller~$d$.

\paragraph{Notation.}
Throughout, let $V = [n] := \{1, \dots, n\}$, $N := \binom{n}{2}$, $L := \ln n$, and $J := L^2$. Positive constants $c, C > 0$ depending only on $\varepsilon$ may change from line to line. For a graphic degree sequence $\bd = (d_1, \dots, d_n)$ with $\sum_{v=1}^n d_v = 2m$, set $\dbar := 2m / n$, $p := m / N$, $\delta_v := d_v - \dbar$, and
\[
S_j(\bd) \;:=\; \sum_{v=1}^n \delta_v^j \qquad (j \ge 2).
\]
We write $G(n, \bd)$ for the uniformly random simple graph on $V$ with degree sequence $\bd$, and $\calP(\bd)$ for the uniform pairing (configuration) model on $2m$ labelled half-edges ($d_v$ incident to vertex~$v$). Conditioning $G(n, m)$ on $\bd(G(n, m)) = \bd$ yields the law $G(n, \bd)$, which equals $\calP(\bd)$ conditioned on simplicity.

\subsection{Extended Independent Set Configurations and Acyclic Characterization}

Following Bohman--Hofstad~\cite[Definition~3]{BohmanHofstad2024}, a \emph{configuration} of order~$k$ with $r$ matching edges ($0 \le r \le k$) is a triple $(T, P, M)$ where $T \subseteq V$ has size $t := k - r$, $P \subseteq V \setminus T$ has size $2r$, and $M$ is a perfect matching on $P$. Set $K := T \cup P$ and $U := V \setminus K$. For $w \in V \setminus T$, write $c_w := |N(w) \cap T|$ (counting half-edges in $\calP(\bd)$, which agrees with neighbours on simple graphs). For any simple graph $G$ on $V$, define three random counts:
\begin{itemize}[nosep]
\item $X_{k, r}(G)$ counts $(T, P, M)$ such that: (i)~$e(T) = 0$ and $e(T, P) = 0$; (ii)~$M \subseteq E(G)$; and (iii)~$c_w \ge 2$ for every $w \in U$.
\item $W_{k, r}(G)$ counts $(T, P, M)$ counted by $X_{k, r}(G)$ such that \emph{$G[K]$ is acyclic}.
\item $Y_{k, r}(G)$ counts $(T, P, M)$ such that: (i)~$e(T) = 0$ and $e(T, P) = 0$; (ii)~$M \subseteq E(G)$; (iii)~\emph{$G[K]$ is acyclic}; and (iv)~every $w \in U$ satisfies either $c_w \ge 2$ or has at least two neighbours in a single connected component of $G[K]$.
\end{itemize}
Requiring acyclicity of $G[K]$ in both $W_{k, r}$ and $Y_{k, r}$ is essential: on $K_4$ ($\alpha(K_4) = 1$), omitting acyclicity would admit $(T = \emptyset, P = V, M)$ with $Y_{2, 2}(K_4) = 3 > 0$, contradicting $\alpha(K_4) = 1$.

\begin{lemma}[Deterministic characterization; {\cite[Lemma~4]{BohmanHofstad2024}}]\label{lem:0.1}
For every finite simple graph $G$,
\[
\alpha(G) \;=\; \max\bigl\{k \in \mathbb{N} : Y_{k, r}(G) > 0 \text{ for some } 0 \le r \le k\bigr\}.
\]
In particular, $W_{k, r}(G) > 0 \implies \alpha(G) \ge k$, and $\sum_{k' \ge k + 1} \sum_{r=0}^{k'} Y_{k', r}(G) = 0 \implies \alpha(G) \le k$.
\end{lemma}

\begin{proof}
If $(T, P, M)$ is counted by $Y_{k, r}(G)$, then $G[P]$ is a forest, hence bipartite. Under any proper $2$-colouring of $G[P]$, each edge of $M$ connects opposite colours, so each colour class $I_P \subseteq P$ has size $|P|/2 = r$. Since $e(T) = e(T, P) = 0$, $T \cup I_P$ is an independent set of size $t + r = k$, so $\alpha(G) \ge k$.

Conversely, choose a maximum independent set $I_0$ of $G$ ($|I_0| = \alpha(G)$), and among all triples $(T, P, M)$ satisfying (i), (ii), $G[T \cup P]$ acyclic, and $|T| + |P|/2 = \alpha(G)$ (nonempty via $(I_0, \emptyset, \emptyset)$), pick one maximizing $|K| = |T \cup P|$. Suppose for contradiction that some $w \in U$ has $c_w \le 1$ and at most one neighbour in every connected component of $G[K]$.
\begin{itemize}[nosep]
\item If $c_w = 0$: in each connected component $C$ of the forest $G[P]$, its $2$-colouring has equal-size colour classes (paired by $M|_C$), and $w$ has at most one neighbour in $C$, so at least one colour class of $C$ avoids $N(w)$. Taking the union of these avoiding classes over all components gives an independent set $I_P \subseteq P \setminus N(w)$ of size $|P|/2$; then $T \cup I_P \cup \{w\}$ is an independent set of size $\alpha(G) + 1$, a contradiction.
\item If $c_w = 1$: let $t_0$ be the unique neighbour of $w$ in $T$. Moving $t_0$ from $T$ into $P$, adding $w$ to $P$, and adding $\{t_0, w\}$ to $M$ preserves (i), (ii), and $|T'| + |P'|/2 = \alpha(G)$; it also preserves acyclicity of $G[K \cup \{w\}]$ because $w$ has at most one neighbour in each component of $G[K]$. This contradicts maximality of $|K|$.
\end{itemize}
Thus $(T, P, M)$ is counted by $Y_{\alpha(G), r}(G)$.
\end{proof}

\subsection{Properly Truncated First-Moment Thresholds}

In an unrestricted sum $\sum_{r=0}^k \Exp[X_{k, r}]$, two pathologies occur: at $k \in \{0, 1\}$, the coverage condition $c_w \ge 2$ fails (giving a spurious minimum at $k = 0$), and at $k \approx 2(n/\dbar)\ln\dbar$ with $r = x k$ ($x > 1/3$), the absence of acyclicity in $X_{k, r}$ makes the derivative of the forbidden-pair count $F(k - r, r) = \binom{k - r}{2} + 2 r(k - r)$ satisfy $dF/dr = k - 3r < 0$, creating a spurious positive exponent $k\ln(n/k)(-x + 3x^2) > 0$.

We therefore restrict $k$ to the asymptotic search window and $r$ to the truncated range $0 \le r \le r_C(k)$:
\[
k_0(n, \dbar) \;:=\; \left\lfloor \frac{2n}{\dbar}\ln\dbar \right\rfloor,
\qquad
\calK(n, \dbar) \;:=\; \left\{k \in \mathbb{N} : \tfrac{1}{2}k_0 \le k \le 2 k_0\right\},
\qquad
r_C(k) \;:=\; \left\lfloor \frac{k}{L^3} \right\rfloor.
\]
Define the explicit truncated first-moment thresholds
\begin{align}
k^*(n, m) &\;:=\; \min\Biggl\{k \in \calK(n, \dbar) : \sum_{r=0}^{r_C(k)} \Exp_{G(n, m)}[X_{k, r}] \;\le\; 1\Biggr\}, \label{eq:kstar-gnm}\\
k^*(n, \bd) &\;:=\; \min\Biggl\{k \in \calK(n, \dbar) : \sum_{r=0}^{r_C(k)} \Exp_{G(n, \bd)}[X_{k, r}] \;\le\; L^{1/8}\Biggr\}. \label{eq:kstar-gnd}
\end{align}
At $k = \lceil k_0/2\rceil$, although the unconstrained $r$-mode exceeds $r_C(k)$ (so interior unimodality on $[1, r_C(k)]$ fails there), the single $r = 0$ term already satisfies $\ln\Exp[X_{k, 0}] \ge c k_0\ln\dbar \to +\infty$, so the truncated sum is trivially $\gg L^{1/8}$; at $k = \lfloor 2 k_0\rfloor$, the truncated sum is $e^{-\Omega(k_0\ln\dbar)} \ll 1$. For $k$ near $k^*$ (specifically $k \ge (1 - o(1)) k_0$), the smooth first-moment exponent $\Psism(k, r; \bd)$ is strictly concave on $[1, r_C(k)]$ with a unique interior maximizer $r_0(k, \bd) \asymp n L^3/\dbar^2 \ll r_C(k)$, while the $r = 0$ term is treated separately and is exponentially negligible (Lemmas~\ref{lem:2.2}(5) and~\ref{lem:4.1}). Thus both sets are nonempty and $k^* = (1 + o(1))k_0$ lies strictly in the interior of $\calK(n, \dbar)$.

\subsection{Typical Degree Sequences and Main Theorems}

For $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$ ($\dbar = 2m/n \in [2 n^{1/5+\varepsilon},\, 2 n^{1/3-\varepsilon}]$), define the set $\Dtyp$ of graphic degree sequences $\bd = (d_1, \dots, d_n)$ with $\sum_{v=1}^n d_v = 2m$ satisfying:
\begin{itemize}[nosep]
\item \textbf{(D1)} $\max_{v \in [n]} |\delta_v| \le \Dmax := 4\sqrt{\dbar L}$;
\item \textbf{(D2)} $\bigl|S_j(\bd) - \Exp_{G(n, m)}[S_j]\bigr| \le L\sqrt{n}\,\dbar^{j/2}$ for every $j \in \{2, 3, 4, 5, 6\}$.
\end{itemize}
Define also the larger regular-inclusive class $\Dadm$ replacing \textbf{(D2)} by $|S_j(\bd)| \le 30\, n\dbar^{\lfloor j/2\rfloor}$ for $j = 2, 3, 4, 5, 6$. Note that $\Dtyp \subseteq \Dadm$ for all large $n$, and the regular sequence $\bd_{\mathrm{reg}} = (\dbar, \dots, \dbar)$ (with $S_j \equiv 0$) lies in $\Dadm$ whenever $\dbar$ is an integer.

\begin{maintheorem}[All-degrees two-point concentration below $m = n^{5/4}$]\label{thm:1}
Fix $\varepsilon \in (0, 1/20)$ and let $m = m(n)$ satisfy $n^{6/5+\varepsilon} \le m(n) \le n^{4/3-\varepsilon}$ (equivalently $2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$). Then
\[
\sup_{\bd \in \Dadm} \Prob_{G(n, \bd)}\!\Bigl(\alpha(G(n, \bd)) \notin \bigl\{k^*(n, \bd) - 1,\, k^*(n, \bd)\bigr\}\Bigr) \;\longrightarrow\; 0 \qquad \text{as } n \to \infty.
\]
In particular, for $d$-regular graphs $G_{n,d}$ with $dn$ even and $n^{1/5+\varepsilon} \le d \le n^{1/3-\varepsilon}$, $\alpha(G_{n,d}) \in \{k^*(n, d) - 1,\, k^*(n, d)\}$ with high probability.
\end{maintheorem}

\begin{maintheorem}[Degree-cumulant difference lemma, Gaussian CLT for $\alpha(G(n, m))$, and sharpness of $m = n^{5/4}$]\label{thm:2}
Fix $\varepsilon \in (0, 1/20)$ and let $m = m(n)$ satisfy $n^{6/5+\varepsilon} \le m(n) \le n^{4/3-\varepsilon}$. Define the degree-variance fluctuation scale
\[
\sigma_2(n, m) \;:=\; \frac{\sqrt{2}\,n^{5/2}\ln^2(2m/n)}{m^2} \;=\; \frac{4\sqrt{2}\,\ln^2(np)}{n^{3/2} p^2}\bigl(1 + O(1/n)\bigr)
\]
and the deterministic quenched centre
\[
\kbar^*(n, m) \;:=\; \Exp_{G(n, m)}\!\bigl[k^*(n, \bd) \;\big|\; \bd \in \Dtyp\bigr].
\]
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Typicality and $S_2$ CLT.)} $\Prob_{G(n, m)}(\bd(G(n, m)) \in \Dtyp) = 1 - o(1)$, and
\[
\frac{S_2(G(n, m)) - \Exp_{G(n, m)}[S_2]}{\sqrt{2n}\,\dbar} \;\xrightarrow{\,d\,}\; \mathcal{N}(0, 1).
\]
\item \emph{(Degree-cumulant difference lemma.)} Setting $c_2(n, m) := \frac{(\kbar^*)^3}{2 n^3(\ln(n/\kbar^*) + 2)} = (1 + o(1))\frac{4\ln^2\dbar}{n^3 p^3}$, uniformly over all pairs $\bd, \bd' \in \Dtyp$,
\[
k^*(n, \bd) - k^*(n, \bd') \;=\; c_2(n, m)\bigl(S_2(\bd) - S_2(\bd')\bigr) + o\bigl(\sigma_2(n, m)\bigr) + O(1).
\]
Consequently, uniformly over $\bd \in \Dtyp$,
\[
k^*(n, \bd) - \kbar^*(n, m) \;=\; c_2(n, m)\bigl(S_2(\bd) - \Exp_{G(n, m)}[S_2]\bigr) + o\bigl(\sigma_2(n, m)\bigr) + O(1),
\]
and $\kbar^*(n, m) = k^*(n, \bd_{\mathrm{ref}}) + o(\sigma_2(n, m)) + O(1)$ for any reference sequence $\bd_{\mathrm{ref}} \in \Dtyp$ with $|S_2(\bd_{\mathrm{ref}}) - \Exp_{G(n, m)}[S_2]| = o(\sqrt{n}\,\dbar)$. By contrast, the annealed threshold $k^*(n, m)$ is shifted upward by
\[
k^*(n, m) - \kbar^*(n, m) \;=\; \frac{1}{2}\bigl(\ln(n/\kbar^*) + 2\bigr)\,\sigma_2(n, m)^2\bigl(1 + o(1)\bigr) + O(1),
\]
which is $\asymp n L^5/\dbar^4$ whenever $n L^5/\dbar^4 \to \infty$ (and dominates $\sigma_2(n, m)$ whenever $m \ll n^{5/4}\ln n$).
\item \emph{(Gaussian CLT below $n^{5/4}\ln n$, tightness at $n^{5/4}\ln n$, and two-point concentration above $n^{5/4}\ln n$.)}
\begin{itemize}[nosep]
\item Whenever $n^{6/5+\varepsilon} \le m(n) \ll n^{5/4}\ln n$ (so $\sigma_2(n, m) \to \infty$),
\[
\frac{\alpha(G(n, m)) - \kbar^*(n, m)}{\sigma_2(n, m)} \;\xrightarrow{\,d\,}\; \mathcal{N}(0, 1).
\]
In particular, for every $w = w(n) = o(\sigma_2(n, m))$, $\sup_{x \in \mathbb{R}}\Prob(\alpha(G(n, m)) \in [x, x + w]) = o(1)$, while for every fixed $c > 0$, $\sup_{x \in \mathbb{R}}\Prob(\alpha(G(n, m)) \in [x, x + c\sigma_2(n, m)]) \to 2\Phi(c/2) - 1$.
\item Whenever $m(n) \asymp n^{5/4}\ln n$ (so $\sigma_2(n, m) = \Theta(1)$; specifically $\sigma_2(n, c\,n^{5/4}\ln n) \to \frac{\sqrt{2}}{16 c^2}$), $\alpha(G(n, m)) - \kbar^*(n, m) = O_{\Prob}(1)$.
\item Whenever $n^{5/4}\ln n \ll m(n) \le n^{4/3-\varepsilon}$ (so $\sigma_2(n, m) \to 0$), there exists a deterministic integer $k_1(n, m)$ such that
\[
\Prob_{G(n, m)}\!\Bigl(\alpha(G(n, m)) \in \bigl\{k_1(n, m) - 1,\, k_1(n, m)\bigr\}\Bigr) \;\longrightarrow\; 1.
\]
\end{itemize}
Thus Bohman--Hofstad's $m = n^{5/4}$ threshold is sharp up to the $\ln n$ factor.
\end{enumerate}
\end{maintheorem}

\begin{maincorollary}[Extending the refutation of Conjecture~15 of~\cite{BohmanHofstad2022} to $6/5 < \eta \le 5/4$]\label{cor:2.1}
Let $m = \lfloor n^\eta\rfloor$ with $\eta \in (6/5, 5/4]$. Then $\sigma_2(n, m) = \Theta(n^{5/2 - 2\eta}\ln^2 n) \to \infty$ (with $\sigma_2(n, \lfloor n^{5/4}\rfloor) \sim \frac{\sqrt{2}}{16}\ln^2 n$ at $\eta = 5/4$), and for every $\omega(n) \to \infty$, $\alpha(G(n, m))$ is concentrated w.h.p.\ on an interval of length $\omega(n)\,\sigma_2(n, m)$ centred at $\kbar^*(n, m)$. Since $\frac{5}{2} - 2\eta < 2 - \frac{3}{2}\eta$ for all $\eta > 1$, every $\delta \in (0, (\eta - 1)/2)$ satisfies $\omega(n)\sigma_2(n, m) \ll n^{2 - 3\eta/2 - \delta}$. Together with Bohman--Hofstad~\cite{BohmanHofstad2024} on $5/4 < \eta < 4/3$, this extends the refutation of Conjecture~15 of~\cite{BohmanHofstad2022} down to $6/5 < \eta \le 5/4$ (including the boundary $\eta = 5/4$), while proving anti-concentration at scale $\sigma_2(n, m)$.
\end{maincorollary}

\begin{maintheorem}[Gaussian CLT for $\alpha(G(n, p))$ across $n^{-4/5+\varepsilon} \le p \ll (\ln n / n)^{2/3}$]\label{thm:3}
Fix $\varepsilon \in (0, 1/20)$, set $m_0 := \lfloor p N\rfloor$, and define $\sigma_1(n, p) := \frac{2\sqrt{2}\ln(np)}{n p^{3/2}}$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Above $n^{-3/4+\varepsilon}$, corollary of Bohman--Hofstad~\cite{BohmanHofstad2024}.)} For $n^{-3/4+\varepsilon} \le p(n) \ll (\ln n / n)^{2/3}$,
\[
\frac{\alpha(G(n, p)) - k^*(n, m_0)}{\sigma_1(n, p)} \;\xrightarrow{\,d\,}\; \mathcal{N}(0, 1).
\]
\item \emph{(Extension below $n^{-3/4}$ via Theorems~\ref{thm:1} and~\ref{thm:2}.)} The same limit law holds throughout $n^{-4/5+\varepsilon} \le p(n) \ll (\ln n / n)^{2/3}$ with the same annealed centre $k^*(n, m_0)$. In both regimes, $\Var(\alpha(G(n, p))) \ge (1 - o(1))\sigma_1(n, p)^2$ and $\sup_{x \in \mathbb{R}}\Prob(\alpha(G(n, p)) \in [x, x + w]) = o(1)$ for every $w = o(\sigma_1(n, p))$.
\end{enumerate}
\end{maintheorem}

\paragraph{Standing scales across $2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$.}
For $k \in \calK(n, \dbar)$ near $k^*$ and $r \in \Rwin$ ($t = k - r$, with $r_0 = r_0(k, \bd)$ the unique maximizer of the smooth exponent $\Psism(k, r; \bd)$ on $[1, r_C(k)]$ defined in Lemma~\ref{lem:2.2}(5)), set
\begin{align*}
\rho &\;:=\; \frac{t}{n} \;=\; \frac{(2 + o(1))\ln\dbar}{\dbar}, &
a &\;:=\; \rho\dbar \;=\; (2 + o(1))\ln\dbar, \\
z &\;:=\; (1 - \rho)^{\dbar} \;=\; (1 + o(1))\frac{\rho^2}{e^2} \;=\; (4 + o(1))\frac{\ln^2\dbar}{e^2 \dbar^2}, &
\mu &\;:=\; \frac{t^2}{n} \;\asymp\; \frac{n L^2}{\dbar^2}, \\
r_0(k, \bd) &\;=\; (1 + o(1))\frac{n a z}{2} \;\asymp\; \frac{n L^3}{\dbar^2}, &
\lambda &\;:=\; \frac{2 r_0^2}{n\dbar} \;\asymp\; \frac{n L^6}{\dbar^5}.
\end{align*}
Across $2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$, every error scale appearing in the proof vanishes polynomially in $n$:
\begin{gather*}
\lambda \;\asymp\; \frac{n L^6}{\dbar^5}, \qquad
r_0\rho^3 \;\asymp\; \frac{n L^6}{\dbar^5}, \qquad
r_0\rho a z \;\asymp\; \frac{n L^7}{\dbar^5}, \qquad
\rho^8 n\dbar^3 \;\asymp\; \frac{n L^8}{\dbar^5}, \qquad
\frac{4 r_0^2}{n} a\rho \;\asymp\; \frac{n L^8}{\dbar^5}, \\
\frac{n L^9}{\dbar^5}, \qquad
\frac{\sqrt{n}\,L^6}{\dbar^{7/2}}, \qquad
\frac{\sqrt{n}\,L^{11/2}}{\dbar^4}, \qquad
\frac{\sqrt{n}\,L^5}{\dbar^{5/2}}, \qquad
\frac{\sqrt{n}\,L^{9/2}}{\dbar^3}, \qquad
\frac{\dbar^3}{n} \;\le\; 8 n^{-3\varepsilon}.
\end{gather*}
By contrast, $r_0\rho^2 \asymp n L^5/\dbar^4$ and $4 r_0^2/n \asymp n L^6/\dbar^4$ diverge below $\dbar = n^{1/4}$, and $r_0\rho \asymp n L^4/\dbar^3$ diverges throughout $\dbar < n^{1/3}$; every such term cancels in the arguments below.

\section{Core Enumeration, Heterogeneous Coverage, and Monotone NA Tools}
\label{sec:core}

Throughout Sections~\ref{sec:core}--\ref{sec:second-moment}, fix $\varepsilon \in (0, 1/20)$, $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$ ($2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$), and an arbitrary $\bd \in \Dadm$. Write $M := 2m = n\dbar$, $M_2 := \sum_{v=1}^n d_v(d_v - 1) = n\dbar(\dbar - 1) + S_2(\bd)$, and $\lambda_0 := M_2 / M = \dbar - 1 + S_2(\bd)/M$. For any vertex subset $Q \subseteq V$, write $D_Q := \sum_{v \in Q} d_v$, $\Delta_Q := \sum_{v \in Q} \delta_v$, and $M_2(Q) := \sum_{v \in Q} d_v(d_v - 1)$.

\begin{lemma}[Quadratic sparse enumeration, outer-piece simplicity, and crude transfer]\label{lem:1.1}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(McKay--Wormald~\cite[Theorem~5.2]{McKayWormald1991}.)} For any degree sequence $\bg = (g_v)$ with $1 \le g_{\max} \le 2\dbar$ and $M_1(\bg) \ge \frac{1}{2}n\dbar$, since $g_{\max} = O(\dbar) = o(M_1^{1/3})$ and $M_2^2 M_3 / M_1^4 + g_{\max}^3 / M_1 = O(\dbar^3/n) = O(n^{-3\varepsilon}) = o(1)$,
\[
\ln\calP_{\bg}(\mathrm{simple}) \;=\; -\frac{\lambda(\bg)}{2} - \frac{\lambda(\bg)^2}{4} + O\!\left(\frac{\dbar^3}{n}\right), \qquad \lambda(\bg) \;:=\; \frac{M_2(\bg)}{M_1(\bg)}.
\]
\item \emph{(Greenhill--McKay--Wang~\cite[Theorem~1.3]{GreenhillMcKayWang2006}.)} For a bipartite pairing $(\bs, \bt)$ with total edges $S$, $S_r := \sum [s_i]_r$, $T_r := \sum [t_j]_r$: whenever either ($s_{\max} \le 2\dbar$, $t_{\max} \le J$, $S \ge c n$) or ($s_{\max}, t_{\max} \le J$, $S \ge n^{1/2}$), we have $s_{\max} t_{\max} = o(S^{2/3})$ and
\[
\ln\calP_{\mathrm{bip}}(\mathrm{simple}) \;=\; -\frac{S_2 T_2}{2 S^2} + O\!\left(\frac{\dbar^2 J^2}{n} + \frac{J^4}{\sqrt{n}}\right) \;=\; -\frac{S_2 T_2}{2 S^2} + o(1).
\]
\item \emph{(Heterogeneous outer-piece simplicity and crude transfer.)} Let $V = Q \sqcup O$ with $|Q| \le n/10$, let $C_w := |N(w) \cap Q|$ for $w \in O$, $k' := \sum_{w \in O} C_w$, and define $\tilde X := \lambda_0 - \lambda_O$, where $M_1(O) := M - D_Q - k'$ and $M_2(O) := \sum_{w \in O}(d_w - C_w)(d_w - C_w - 1)$. Then uniformly in $c$:
\[
\ln\frac{S_O(c)}{S} \;=\; \frac{\lambda_0 \tilde X}{2} + \frac{\tilde X}{2} - \frac{\tilde X^2}{4} + O\!\left(\frac{\dbar^3}{n}\right), \qquad |\tilde X| \;\le\; C\frac{\dbar |Q|}{n},
\]
and for any partition refining $(Q, O)$ with $O$ a single class and any $c$-measurable event $F$, $\Prob_{G(n, \bd)}[F] \le C\exp(C\dbar^2 |Q|/n)\,\calP_{\bd}(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(1) and~(2) specialize~\cite[Theorem~5.2]{McKayWormald1991} and~\cite[Theorem~1.3]{GreenhillMcKayWang2006} using $\dbar^3/n \le 8 n^{-3\varepsilon}$. For Part~(3), $M_1(O) \ge M - 2 D_Q \ge 0.7 n\dbar$, so Part~(1) gives $\ln(S_O(c)/S) = -\frac{\lambda_O}{2} - \frac{\lambda_O^2}{4} + \frac{\lambda_0}{2} + \frac{\lambda_0^2}{4} + O(\dbar^3/n) = \frac{\lambda_0\tilde X}{2} + \frac{\tilde X}{2} - \frac{\tilde X^2}{4} + O(\dbar^3/n)$. Expanding $M_2(O) = M_2 - M_2(Q) - 2\sum_{w \in O}(d_w - 1) C_w + \sum_{w \in O} C_w(C_w - 1)$ and using $D_Q \le 2\dbar |Q|$, $k' \le D_Q$, $M_2(Q) \le 4\dbar^2 |Q|$, and $\sum C_w^2 \le 2\dbar k'$ yields $|\tilde X| \le C\dbar |Q|/n$. By the partition principle, $\Prob_{G(n, \bd)}[F] = \Exp_{\calP(\bd)}[\bfone_F S(c)]/S$ and $S(c) \le S_O(c) \le C S\exp(C\dbar^2 |Q|/n)$.
\end{proof}

\begin{lemma}[Sharp prescribed edges and heterogeneous matching decoupling]\label{lem:1.2}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Prescribed edges.)} Let $H$ be a uniformly random simple graph (or simple bipartite graph on $(L_H, R_H)$) with degree sequence $(g_v)$, total degree $M_H \ge n^{1/2}\dbar$ ($2|E(H)|$ non-bipartite, $|E(H)|$ bipartite), and maximum degree $\Delta \le 2\dbar$ (or bipartite maximum degrees $\Delta_L, \Delta_R$). Let $F = \{f_1, \dots, f_m\}$ be distinct pairs with $m \le M_H / (4\Delta)$, let $g'_v$ be $g_v$ minus the number of earlier $f_j$ incident to $v$, and set $D_{\mathrm{exc}} := 2\Delta^2$ (non-bipartite) or $D_{\mathrm{exc}} := 2\Delta_L\Delta_R$ (bipartite). Then for every $1 \le i \le m$ ($f_i = xy$),
\[
\Prob[f_i \in H \mid f_1, \dots, f_{i-1} \in H] \;\le\; \frac{g'_x g'_y}{M_H - C(D_{\mathrm{exc}} + m)},
\]
and if $F$ is a matching with $D_{\mathrm{exc}} + m \le M_H / 2$,
\[
\Prob[f_i \in H \mid f_1, \dots, f_{i-1} \in H] \;\ge\; \frac{g_x g_y}{M_H}\!\left(1 - C\!\left(\frac{\Delta}{n} + \frac{D_{\mathrm{exc}} + m}{M_H}\right)\right).
\]
(The upper bound holds equally when conditioning on a set of forbidden non-edges avoided by the switch.)
\item \emph{(Heterogeneous matching decoupling.)} Let $(T, P, M)$ be a configuration with $|T| = t \le n/5$, $|P| = 2r$ ($r\dbar = o(n)$), and let $c$ be any class-degree matrix for $(T, O = V \setminus T)$ in $B(T, P) := \{e(T) = 0;\; c_w = 0\text{ on } P;\; c_w \ge 2\text{ on } U\}$. Then with $M_O := 2m - 2 D_T$,
\[
\Prob_{G(n, \bd)}[M \subseteq E(G) \mid c] \;=\; \frac{\prod_{v \in P} d_v}{M_O^r}\exp\!\left(O\!\left(\frac{r\dbar}{n} + \frac{r^2}{n\dbar}\right)\right).
\]
In particular, for $r \le 3 r_0$ and $\dbar \ge 2 n^{1/5+\varepsilon}$, $\frac{r\dbar}{n} + \frac{r^2}{n\dbar} = O(L^3/\dbar + \lambda) = o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~The $2$-switch $\{xy, ab\} \leftrightarrow \{xb, ya\}$ excludes at most $2\Delta^2 + 2m$ ordered edges $(a, b)$ in the non-bipartite case and $2\Delta_L\Delta_R + m$ in the bipartite case, while reversing chooses $b \in N(x)$ and $a \in N(y)$ ($g'_x g'_y$ choices); double counting gives the upper bound. For a matching, the subtracted invalid reverse switches $\{ab \in E(G') \text{ or } a = b\}$ have expectation $O(\Delta^3/n)$ by applying the upper bound to at most $3$ edges, yielding the lower bound. (2)~Conditioned on $c \in B(T, P)$, $G[O]$ is uniform simple with degrees $g_w = d_w - c_w$ ($g_v = d_v$ on $P$), total degree $M_O = 2m - 2 D_T$, and $\Delta \le 2\dbar$; applying Part~(1) sequentially to the $r$ edges of $M$ gives $\prod_{e=uv \in M}\frac{d_u d_v}{M_O}\exp(O(\frac{\dbar}{n} + \frac{\dbar^2 + r}{n\dbar}))$.
\end{proof}

\begin{lemma}[Elementary log-rate concavity for $\ge 2$ hits]\label{lem:1.3}
For every integer $d \ge 2$ and independent $X_i \sim \Bern(1 - e^{-r_i})$ with rates $r = (r_1, \dots, r_d) \in (0, \infty)^d$, the function $\psi_d(r) := \ln\Prob[\sum_{i=1}^d X_i \ge 2]$ is concave on $(0, \infty)^d$.
\end{lemma}

\begin{proof}
Set $w_i := e^{r_i} > 1$, $t_i := w_i^{-1} \in (0, 1)$, $U := \sum_{i=1}^d (w_i - 1)$, $A := \sum_{i=1}^d t_i$, $W := \sum_{i=1}^d w_i = d + U$, and $p_0 := \prod_{i=1}^d t_i$. Then $P(r) := \Prob[\sum X_i \ge 2] = 1 - p_0(1 + U) > 0$, $\partial_i P = p_0(1 + U - w_i)$, and $\partial_{ik}^2 P = p_0(-w_i\delta_{ik} - (1 + U) + w_i + w_k)$. For any $v \in \mathbb{R}^d$, put $S_1 := \sum_i v_i$ and $S_w := \sum_i w_i v_i$; then
\[
-\frac{1}{p_0}\,v^\top\bigl(P\nabla^2 P - (\nabla P)(\nabla P)^\top\bigr) v \;=\; P\Bigl(\sum_{i=1}^d w_i v_i^2 + (1 + U) S_1^2 - 2 S_1 S_w\Bigr) + p_0\bigl((1 + U) S_1 - S_w\bigr)^2.
\]
Put $\Delta := A W - d^2 \ge 0$ (Cauchy--Schwarz). When $\Delta > 0$, the $2 \times 2$ Cauchy--Schwarz inequality $\sum_i w_i v_i^2 \ge (W S_1^2 - 2 d S_1 S_w + A S_w^2)/\Delta$ lower-bounds the right-hand side by $(S_1, S_w) M (S_1, S_w)^\top$, where
\[
M \;=\; \begin{pmatrix} P(W/\Delta + 1 + U) + p_0(1 + U)^2 & -P(d/\Delta + 1) - p_0(1 + U) \\ -P(d/\Delta + 1) - p_0(1 + U) & P A/\Delta + p_0 \end{pmatrix}.
\]
Here $M_{22} > 0$, and substituting $P + p_0(1 + U) = 1$ yields the exact determinant identity
\[
\det(M) \;=\; \frac{P(d - 1)}{\Delta}\bigl(d - 1 - A + p_0\bigr) \;\ge\; 0,
\]
since $d - 1 - A + p_0 = \prod_{i=1}^d (1 - g_i) - (1 - \sum_{i=1}^d g_i) \ge 0$ ($g_i := 1 - t_i \in (0, 1)$) by Weierstrass's inequality. Thus $M \succeq 0$. When $\Delta = 0$, all $w_i = w_0$ agree, $S_w = w_0 S_1$, and the quadratic form is $\ge \frac{(d-1)w_0}{d}(d - 1 - A + p_0)S_1^2 \ge 0$. Hence $\nabla^2\psi_d(r) \preceq 0$ everywhere.
\end{proof}

\begin{lemma}[Heterogeneous stratified $\ge 2$-coverage inequality with unequal block sizes]\label{lem:1.4}
Let $U$ be a set of $N_0 = (1 - o(1))n$ blocks with unequal sizes $d_w = \dbar + \delta_w$ satisfying $|\delta_w| \le \Dmax = 4\sqrt{\dbar L}$, total half-edges $D_U := \sum_{w \in U} d_w$, and $K$ total hits with global fraction $f := K / D_U \in (0, 1/2)$ and $a := K / N_0 = (2 + o(1))\ln\dbar$. For each $w \in U$ and $g \in (0, 1)$, put
\[
P_2^{(w)}(g) \;:=\; \Prob\bigl[\Bin(d_w, g) \ge 2\bigr], \qquad \kappa_w(g) \;:=\; \frac{(1 - g)\,\Prob[\Bin(d_w - 1, g) = 1]}{P_2^{(w)}(g)}.
\]
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Unique heterogeneous saddle and single-stratum asymptotic.)} Whenever $2 N_0 < K < D_U$, there is a unique saddle point $f^* = f^*(U, K; \bd) \in (0, f)$ solving
\[
\sum_{w \in U} d_w f^*\bigl(1 + \kappa_w(f^*)\bigr) \;=\; K.
\]
Set $\bar\kappa := \frac{1}{D_U}\sum_{w \in U} d_w \kappa_w(f^*)$ (so $f = f^*(1 + \bar\kappa)$) and
\[
\widehat{G}_2(U, K; \bd) \;:=\; \sum_{w \in U} \ln P_2^{(w)}(f^*) + D_U \DKL(f \,\|\, f^*).
\]
Then $g \mapsto \sum_{w \in U}\ln P_2^{(w)}(g) + D_U \DKL(f \,\|\, g)$ is stationary at $g = f^*$, and the single-stratum $\ge 2$-coverage probability $F_2(U, K; \bd)$ satisfies
\[
F_2(U, K; \bd) \;=\; \bigl(1 + O(1/a) + o(1)\bigr)\,e^{\widehat{G}_2(U, K; \bd)},
\]
with envelope derivatives $\frac{\partial\widehat{G}_2}{\partial K} = \ln\frac{(1 + \bar\kappa)(1 - f^*)}{1 - f} = \bar\kappa(1 + O(f + \bar\kappa))$ and $\frac{\partial\widehat{G}_2}{\partial \alpha_w} = \ln P_2^{(w)}(f^*) + d_w\ln\frac{1 - f}{1 - f^*}$ (when extending $\widehat{G}_2$ smoothly to block weights $\alpha_w \in [0, 1]$ with $D_U(\balpha) = \sum_w \alpha_w d_w$). Moreover, $|\kappa_w(f^*) - \bar\kappa| \le C\bar\kappa\rho\Dmax = O(\bar\kappa L^{3/2}/\sqrt{\dbar})$.
\item \emph{(Heterogeneous stratified sample.)} Partition the $D_U$ half-edges into $m_0 \le 4$ strata $\sigma_1, \dots, \sigma_{m_0}$ of sizes $u_1, \dots, u_{m_0}$, letting $u_{w, s}$ denote the number of half-edges of block $w$ in stratum $s$ ($\sum_s u_{w, s} = d_w$). Independently hit a uniform $h_s$-subset of stratum $s$ with $f_s := h_s / u_s \le 1/2$ and $\sum_s h_s = K$. Set $g_s := f_s / (1 + \bar\kappa)$, let $\pi_g$ hit each half-edge of stratum $s$ independently with probability $g_s$, and define the heterogeneous slope-imbalance functionals
\[
\Delta\kappa_s \;:=\; \sum_{w \in U}\bigl(\kappa_w(f^*) - \bar\kappa\bigr)\,u_{w, s}, \qquad \Ehet \;:=\; \sum_{s=1}^{m_0}\bigl(r(g_s) - r(f^*)\bigr)\,\Delta\kappa_s,
\]
where $r(g) := -\ln(1 - g)$ and $\sum_{s=1}^{m_0}\Delta\kappa_s = 0$ (so for $m_0 = 3$ strata $\sigma_2, \sigma_3, \sigma_4$, $\Ehet = (r(g_2) - r(g_4))\Delta\kappa_2 + (r(g_3) - r(g_4))\Delta\kappa_3$). Then the probability $F(h)$ that every block receives at least two hits satisfies
\[
F(h) \;\le\; \Theta\cdot e^{\widehat{G}_2(U, K; \bd)}\cdot \exp\!\left((2\bar\kappa + 4\bar\kappa^2)\sum_{s=1}^{m_0} u_s(f_s - f)^2 + \Ehet\right),
\]
where $\Theta := \pi_g(\text{stratum counts} = h \mid \text{all} \ge 2) / \prod_{s=1}^{m_0} \Bin(u_s, f_s)(h_s)$ satisfies $\Theta \le n^C$ always, and $\Theta \le 1 + O(1/a) + o(1)$ in the three-stratum regime of Section~\ref{sec:second-moment} (where $\sigma_2$ consists of whole blocks $\calA$, $\sigma_3, \sigma_4$ partition $\calO$ with $u_{w, 3} \le J$ on $\calO$, all $f_s \in [0.9\rho, 1.1\rho]$, $u_s f_s \ge n^c$, and $u_4 \ge \frac{1}{2} D_{\calO}$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~For each $w \in U$, $\Exp[\Bin(d_w, g) \mid \ge 2] = d_w g(1 + \kappa_w(g))$ is continuous and strictly increasing on $(0, 1)$ from $2$ to $d_w$, so $f^* \in (0, f)$ exists and is unique when $2 N_0 < K < D_U$. Differentiating $\sum_w \ln P_2^{(w)}(g) + D_U \DKL(f \,\|\, g)$ in $g$ yields $\frac{\sum_w d_w g(1 + \kappa_w(g)) - K}{g(1 - g)}$, which vanishes at $g = f^*$. The envelope theorem gives $\partial\widehat{G}_2 / \partial K = \ln\frac{f(1 - f^*)}{f^*(1 - f)}$ and $\partial\widehat{G}_2 / \partial \alpha_w = \ln P_2^{(w)}(f^*) + d_w\ln\frac{1 - f}{1 - f^*}$. Since $d_w f^* = a + \rho\delta_w + O(a\rho)$ with $|\rho\delta_w| \le 8 L^{3/2}/\sqrt{\dbar} = o(1)$, expanding $(d_w - 1) f^*(1 - f^*)^{d_w - 1}/P_2^{(w)}(f^*)$ gives $\kappa_w(f^*) = \bar\kappa\exp(-\rho\delta_w + O(\rho|\delta_w|/a + \rho^2\delta_w^2))$, whence $|\kappa_w(f^*) - \bar\kappa| \le C\bar\kappa\rho\Dmax$.

(2)~Comparing $\pi_g$ against independent uniform $h_s$-subsets yields the tilting identity
\[
F(h) \;=\; \pi_g(\text{all} \ge 2)\cdot\exp\!\left(\sum_{s=1}^{m_0} u_s\DKL(f_s \,\|\, g_s)\right)\cdot \Theta.
\]
For the entropy step, put $1 - v := (1 + \bar\kappa)^{-1}$ ($0 \le v \le \bar\kappa$). Then $\DKL(y \,\|\, (1 - v)y) = y\ln(1 + \bar\kappa) + \phi_2(y)$ where $\phi_2''(y) = v^2/((1 - y)(1 - (1 - v)y)^2) \le 8\bar\kappa^2$ on $[0, 1/2]$. Since $\sum_s u_s(f_s - f) = 0$, Taylor's theorem at $y = f$ gives $\sum_s u_s\DKL(f_s \,\|\, g_s) - D_U\DKL(f \,\|\, f^*) \le 4\bar\kappa^2\sum_s u_s(f_s - f)^2$.

For the rate-tangent step, Lemma~\ref{lem:1.3} applied to each block $w \in U$ ($d_w \ge 2$) implies that $\ln\pi_g(c_w \ge 2) = \psi_{d_w}((r(g_e))_{e \in w})$ is concave in the rates $r_e = -\ln(1 - g_e)$. At the constant vector $(r(f^*), \dots, r(f^*))$, every partial derivative equals $\kappa_w(f^*)$, so
\[
\ln\pi_g(c_w \ge 2) \;\le\; \ln P_2^{(w)}(f^*) + \kappa_w(f^*)\sum_{s=1}^{m_0} u_{w, s}\bigl(r(g_s) - r(f^*)\bigr).
\]
Writing $\kappa_w(f^*) = \bar\kappa + (\kappa_w(f^*) - \bar\kappa)$ and summing over $w \in U$ yields
\[
\ln\pi_g(\text{all} \ge 2) \;\le\; \sum_{w \in U}\ln P_2^{(w)}(f^*) + \bar\kappa\sum_{s=1}^{m_0} u_s\bigl(r(g_s) - r(f^*)\bigr) + \Ehet.
\]
Since $r''(g) = (1 - g)^{-2} \le 4$ on $[0, 1/2]$ and $\sum_s u_s(g_s - f^*) = D_U(f/(1 + \bar\kappa) - f^*) = 0$, Taylor's theorem gives $\sum_s u_s(r(g_s) - r(f^*)) \le 2\sum_s u_s(g_s - f^*)^2 \le 2\sum_s u_s(f_s - f)^2$. Combining the entropy and rate-tangent steps establishes the bound on $F(h)$.

For the two-hit reveal bounding $\Theta$: under $\pi_g(\cdot \mid \text{all} \ge 2)$, blocks $w \in U$ are independent. For each $w$, reveal its half-edges ($\sigma_4$ before $\sigma_3$ on $\calO$) up to its second hit at position $R_w$. Because $\Prob[c_w \ge 2 \mid \sum_{i=1}^r X_i \le 1] \le \Prob[c_w \ge 2]$, Bayes' rule gives $\Prob[R_w > r \mid c_w \ge 2] \le \Prob[\sum_{i=1}^r X_i \le 1] = \Prob[G_1 + G_2 > r]$ where $G_1, G_2 \stackrel{\text{i.i.d.}}{\sim} \Geom(g)$. Summing over blocks, Chernoff bounds give $\calR_4 \le 3|\calO|/g_4 = O(u_4/a)$ and $\calR_2 \le 3|\calA|/g_2 = O(u_2/a)$ outside probability $e^{-c|\calO|} + e^{-c|\calA|}$. A $\sigma_3$ half-edge in $w \in \calO$ is revealed only if its $\sigma_4$-prefix of length $d_w - u_{w, 3} = \dbar(1 - o(1))$ receives $\le 1$ hit, which occurs with conditional probability at most $2(1 + d_w g_4)(1 - g_4)^{d_w - J - 1} \le \dbar^{-1.5}$ uniformly over $w$, so $\calR_3 \le 2 J |\calO|\dbar^{-1.5} = o(u_3)$ outside probability $e^{-n^c}$. On the good reveal event, the unrevealed counts are independent $\Bin(u_s - \calR_s, g_s)$ with variances $V_s = (1 - O(1/a) - o(1)) u_s f_s(1 - f_s) \ge n^c$, so 1D Fourier inversion $\Prob[\Bin(M_s, g_s) = j] \le \frac{1}{2\pi}\int_{-\pi}^\pi e^{-V_s(1 - \cos t)}\,dt \le \frac{1 + O(1/V_s)}{\sqrt{2\pi V_s}}$ gives $\Theta \le 1 + O(1/a) + o(1)$. The matching lower bound in the single-stratum case ($m_0 = 1$) follows from the same two-hit reveal: conditional on $(R_w)$, $\sum_{w \in U} c_w = 2 N_0 + \Bin(D_U - \calR, f^*)$ has mean $K + D$ with $\Exp[D] = 0$ and $\Exp[D^2] \le 6 N_0$, giving point probability $\ge (1 - O(1/a) - o(1))(2\pi D_U f^*(1 - f^*))^{-1/2}$.
\end{proof}

\begin{lemma}[Monotone negative association for conditioned product measures]\label{lem:1.5}
Let the binary vector $(X_1, \dots, X_{M_0}) \in \{0, 1\}^{M_0}$ be either \textup{(a)}~independent $\Bern(p_i)$ random variables conditioned on $\sum_{i=1}^{M_0} X_i = K$, or \textup{(b)}~the $T$-marginal $(\bfone_{v \in T})_{v \in [n]}$ (or $P$-marginal $(\bfone_{v \in P})_{v \in [n]}$) of independent trinomials $\Mprod$ with weights $(1,\, z_T w_T(v),\, \allowbreak z_P w_P(v))$ conditioned on $(|T| = t,\, |P| = 2r)$ (and optionally further conditioned on fixed counts in a subset $P_1$). Let $q_i := \Exp[X_i]$ be the exact conditional marginals, set $Z := \sum_{i=1}^{M_0} a_i(X_i - q_i)$, and put $V := \sum_{i=1}^{M_0} q_i(1 - q_i) a_i^2$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Nonnegative weights: MGF bound.)} If $a_1, \dots, a_{M_0} \in [0, A]$, then for every $s \in \mathbb{R}$ with $|s| A \le 1/2$,
\[
\Exp\bigl[e^{s Z}\bigr] \;\le\; \exp\!\left(\frac{s^2}{2}\,V\bigl(1 + |s| A\bigr)\right).
\]
\item \emph{(Nonnegative weights: Bernstein tail.)} If $a_1, \dots, a_{M_0} \in [0, A]$, then for every $y > 0$,
\[
\Prob\bigl(|Z| > y\bigr) \;\le\; 2\exp\!\left(-\frac{y^2}{2 V + \frac{2}{3} A y}\right).
\]
\item \emph{(Signed/centred weights.)} If $a_1, \dots, a_{M_0} \in [-A, A]$ are arbitrary real weights, then
\begin{gather*}
\Exp\bigl[e^{s Z}\bigr] \;\le\; \exp\!\left(s^2 V\bigl(1 + 2|s| A\bigr)\right) \quad (|s| A \le 1/4), \\
\Prob\bigl(|Z| > y\bigr) \;\le\; 4\exp\!\left(-\frac{y^2}{8 V + \frac{4}{3} A y}\right) \quad (y > 0).
\end{gather*}
In particular, when $\sum_{i=1}^{M_0} X_i$ is deterministic under the conditioned law, replacing $a_i$ by $a_i - \bar a$ (for any $\bar a \in [-A, A]$) leaves $Z$ unchanged while replacing $V$ by the centred variance $\sum_{i=1}^{M_0} q_i(1 - q_i)(a_i - \bar a)^2$ and the boundedness constant $A$ by $\max_i |a_i - \bar a| \le 2A$ (at most $A$ when $a_i, \bar a \in [0, A]$).
\end{enumerate}
\end{lemma}

\begin{proof}
In case~(a), conditioning independent Bernoullis on $\sum X_i = K$ yields a negatively associated law by Joag-Dev and Proschan~\cite[Theorem~2.8]{JoagDevProschan1983}. In case~(b), the multivariate generating polynomial
\[
P(\bx, \by) \;:=\; \prod_{v=1}^n \bigl(1 + z_T w_T(v) x_v + z_P w_P(v) y_v\bigr)
\]
is real stable because each linear factor has nonnegative real coefficients. To obtain the generating polynomial of the $T$-marginal $(\bfone_{v \in T})_{v \in [n]}$ conditioned on $(|T| = t, |P| = 2r)$, specialize all $y_v$ to a single variable $y$ (preserving real stability), extract the coefficient $[y^{2r}] P(\bx, y\mathbf{1}) = \frac{1}{(2r)!}\partial_y^{2r} P(\bx, y\mathbf{1})\big|_{y=0}$ (both differentiation in $y$ and evaluation at $y = 0 \in \mathbb{R}$ preserve real stability), and take the homogeneous degree-$t$ part in $\bx$ (Borcea--Br\"and\'en--Liggett~\cite[Theorems~4.2 and~4.9]{BorceaBrandenLiggett2009}). This shows the conditioned $T$-marginal is Strongly Rayleigh, hence negatively associated. Symmetrically, specializing all $x_v = x$ and extracting $[x^t]$ then the degree-$2r$ part in $\by$ proves negative association of the conditioned $P$-marginal. (Conditioning additionally on fixed counts in $P_1$ factors $P(\bx, \by)$ into independent products on $P_1$ and $V \setminus P_1$, preserving the Strongly Rayleigh property on each block and hence on their independent product.)

For Parts~(1)--(2), since $a_i \ge 0$, the functions $g_i(x) := e^{s a_i(x - q_i)}$ are all nonnegative and nondecreasing when $s \ge 0$, and all nonnegative and nonincreasing when $s \le 0$. Negative association gives $\Exp[e^{s Z}] = \Exp[\prod_i g_i(X_i)] \le \prod_i \Exp[g_i(X_i)] = \prod_i ((1 - q_i + q_i e^{s a_i}) e^{-s a_i q_i})$. Applying $\ln(1 - q + q e^u) - q u \le \frac{1}{2}q(1 - q) u^2(1 + |u|)$ for $|u| \le 1/2$ and Bernstein's bound $\frac{q(1 - q) u^2}{2(1 - |u|/3)}$ for $|u| < 3$ yields Parts~(1) and~(2). For Part~(3), decompose $a_i = a_i^+ - a_i^-$ with $a_i^+ := \max(a_i, 0) \in [0, A]$, $a_i^- := \max(-a_i, 0) \in [0, A]$, $Z_+ := \sum a_i^+(X_i - q_i)$, and $Z_- := \sum a_i^-(X_i - q_i)$, so $Z = Z_+ - Z_-$ and $V_+ + V_- = V$ (since $a_i^+ a_i^- = 0$). For $|s| A \le 1/4$, Cauchy--Schwarz and Part~(1) give $\Exp[e^{s Z}] \le (\Exp[e^{2s Z_+}]\,\Exp[e^{-2s Z_-}])^{1/2} \le \exp(s^2 (V_+ + V_-)(1 + 2|s| A))$; for $y > 0$, $\{|Z| > y\} \subseteq \{|Z_+| > y/2\} \cup \{|Z_-| > y/2\}$ and Part~(2) give the stated Bernstein bound.
\end{proof}

\section{Typical Degree Sequences, First Moment, Difference Lemma, \texorpdfstring{$S_2$}{S\_2} CLT, and Conditional Upper Bound}
\label{sec:first-moment}

\begin{lemma}[Typicality of $\Dtyp$ in $G(n, m)$]\label{lem:2.1}
For $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$, $\Prob_{G(n, m)}(\bd(G(n, m)) \in \Dtyp) = 1 - o(1)$.
\end{lemma}

\begin{proof}
For \textbf{(D1)}, marginally $d_v \sim \Hyp(N, n - 1, m)$ with mean $\dbar$, so Hoeffding's without-replacement Chernoff bound~\cite{Hoeffding1963} gives $\Prob(|\delta_v| > 4\sqrt{\dbar L}) \le 2 e^{-16 L / (2 + o(1))} \le 2 n^{-7}$; a union bound over $v \in [n]$ gives $O(n^{-6}) = o(1)$.

For \textbf{(D2)}, fix $j \in \{2, 3, 4, 5, 6\}$ and consider $G_p \sim G(n, p)$ with $p := m / N$. Write $\mu_r := \Exp_{G(n, p)}[(d_v - \dbar)^r]$ ($r \ge 0$, with $\mu_0 = 1$, $\mu_1 = 0$, $\mu_r = O_r(\dbar^{\lfloor r/2\rfloor})$), and define the Hermite-projected vertex statistic
\[
g_j(x) \;:=\; x^j - j\mu_{j-1} x - \mu_j, \qquad H_j(G) \;:=\; \sum_{v=1}^n g_j(d_v(G) - \dbar).
\]
Because $\sum_{v=1}^n (d_v - \dbar) = 0$ in $G(n, m)$, $S_j(G(n, m)) - n\mu_j = H_j(G(n, m))$. Moreover, $g'_j(x) = j(x^{j-1} - \mu_{j-1})$ satisfies $\Exp_{G(n, p)}[g'_j(d_v - \dbar)] = 0$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Variance of $H_j(G_p)$:} For a single vertex, $\Var_{G(n, p)}(g_j(\delta_v)) = O_j(\dbar^j)$. For distinct vertices $u \ne v$, write $d_u = \tilde d_u + X_{uv}$ and $d_v = \tilde d_v + X_{uv}$, where $\tilde d_u, \tilde d_v \sim \Bin(n - 2, p)$ and $X_{uv} \sim \Bern(p)$ are mutually independent. Expanding $g_j(\delta_u) = g_j(\tilde\delta_u) + g'_j(\tilde\delta_u)(X_{uv} - p) + \frac{1}{2}g''_j(\tilde\delta_u)(X_{uv} - p)^2 + \dots$ (with $\tilde\delta_u := \tilde d_u - (n - 2)p$) and noting $|\Exp[g'_j(\tilde\delta_u)]| = |\Exp[g'_j(\tilde\delta_u) - g'_j(\delta_u)]| = O_j(p\dbar^{(j-2)/2}) = O_j(\dbar^{j/2}/n)$, we obtain
\[
\Cov_{G(n, p)}\bigl(g_j(\delta_u),\, g_j(\delta_v)\bigr) \;=\; \bigl(\Exp[g'_j(\tilde\delta_u)]\bigr)^2 p(1 - p) + O_j(p^2 \dbar^{j-2}) \;=\; O_j\!\left(\frac{\dbar^j}{n^2}\right).
\]
Summing over all $n$ diagonal and $n(n - 1)$ off-diagonal pairs yields $\Var_{G(n, p)}(H_j) = O_j(n\dbar^j)$. By Chebyshev's inequality, $|H_j(G_p)| \le \frac{1}{2}L\sqrt{n}\,\dbar^{j/2}$ with probability $1 - O(L^{-2})$.
\item \emph{Monotone coupling from $G_p$ to $G_m \sim G(n, m)$:} Couple $G_p$ and $G_m$ by adding $K := m - M_p$ uniform non-edges if $M_p < m$, or deleting $K := M_p - m$ uniform edges if $M_p > m$. On the event $\{K \le L\sigma_M\} \cap \{\max_v |d_v(G_p) - \dbar| \le 4\sqrt{\dbar L}\}$ (probability $1 - e^{-c L^2}$, where $\sigma_M = \sqrt{N p(1-p)} \asymp \sqrt{n\dbar}$), let $Y_v$ be the number of altered edges incident to $v$ ($\sum_v Y_v = 2K$, $\Exp[Y_v \mid K] = 2K/n = O(L\sqrt{p}) \to 0$). Expanding $g_j(\delta_v \pm Y_v) - g_j(\delta_v) = \pm g'_j(\delta_v) Y_v + \frac{1}{2}g''_j(\delta_v) Y_v^2 + O_j(\dbar^{(j-3)/2} Y_v^3)$:
\begin{itemize}[nosep]
\item The higher-order sum $\sum_v |g''_j(\delta_v)| Y_v^2 + \dots$ has conditional expectation $O_j(K\dbar^{(j-2)/2})$, which equals $O_j(L\sqrt{n}\,\dbar^{(j-1)/2}) = o(\sqrt{n}\,\dbar^{j/2})$.
\item Conditioned on $G_p$ and $K$, the linear sum $\pm\sum_{r=1}^K (g'_j(\delta_{u_r}) + g'_j(\delta_{v_r}))$ has conditional mean $\pm 2K\cdot\frac{1}{n}\sum_v g'_j(\delta_v) = O_p(\dbar^{j/2})$ (when adding edges) or $-2K\cdot\frac{1}{2 M_p}\sum_v d_v g'_j(\delta_v) = O_p(L\sqrt{n}\,\dbar^{(j-1)/2}) = o_p(\sqrt{n}\,\dbar^{j/2})$ (when deleting edges, since $\Exp[\frac{d_v}{\dbar}g'_j(\delta_v)] = j\mu_j/\dbar = O_j(\dbar^{\lfloor j/2\rfloor - 1})$). Its conditional variance is $O_p(K\dbar^{j-1})$, giving standard deviation $O_p(L^{1/2} n^{1/4}\dbar^{j/2 - 1/4}) = o_p(\sqrt{n}\,\dbar^{j/2})$.
\end{itemize}
\end{enumerate}
Hence $|H_j(G_m) - H_j(G_p)| = o_p(\sqrt{n}\,\dbar^{j/2})$. Finally, $|\Exp_{G(n, m)}[S_j] - n\mu_j| = O_j(\dbar^{\lfloor j/2\rfloor}) = o(\sqrt{n}\,\dbar^{j/2})$. Combining Steps~(1) and~(2) yields $\Prob_{G(n, m)}(|S_j - \Exp[S_j]| > L\sqrt{n}\,\dbar^{j/2}) = o(1)$ for every $j \in \{2, 3, 4, 5, 6\}$.
\end{proof}

\subsection{Self-Consistent Fixed-Point Product Measure \texorpdfstring{$\Mprod$}{M\_prod} and Smooth Exponent \texorpdfstring{$\Psism$}{Psi\_sm}}

Fix $\bd \in \Dadm$, $k \in \calK(n, \dbar)$ with $a = k\dbar/n \in [(2 - o(1))\ln\dbar, 3\ln\dbar]$, and real $r \in [1, r_C(k)]$ ($t := k - r$, $\rho := t/n$).

Given trial values $(\bar\Delta_T, \bar\Delta_P, f_0^*)$ with $|\bar\Delta_T| \le n\dbar\rho$, $|\bar\Delta_P| \le n\dbar(2r/n)$, and $f_0^* \in (\frac{1}{2}\rho, 2\rho)$, set $\bar D_T := t\dbar + \bar\Delta_T$, $\bar D_P := 2r\dbar + \bar\Delta_P$, $\bar D_U := 2m - \bar D_T - \bar D_P$, $\bar\alpha_T := \bar D_T / (2m)$, $\bar\alpha_P := \bar D_P / (2m)$, and $\bar f_0 := \bar D_T / \bar D_U$. Define the avoidance linear slopes evaluated at $(\bar D_T, \bar D_P)$:
\[
\theta_T^* \;:=\; \ln\frac{(1 - \bar\alpha_T - \bar\alpha_P)(1 - 2\bar\alpha_T)}{(1 - 2\bar\alpha_T - \bar\alpha_P)^2},
\qquad
\theta_P^* \;:=\; \ln\frac{1 - \bar\alpha_T - \bar\alpha_P}{1 - 2\bar\alpha_T - \bar\alpha_P}.
\]
With $\bar\kappa_0 := \frac{\bar f_0}{f_0^*} - 1$ (which at the joint fixed point equals $\frac{1}{\bar D_U}\sum_{v=1}^n u_v d_v \kappa_v(f_0^*)$), define the coverage linear slopes from Lemma~\ref{lem:1.4}(1):
\begin{gather*}
\kappa_T^* \;:=\; \ln\frac{(1 + \bar\kappa_0)(1 - f_0^*)}{1 - \bar f_0} - \ln\frac{1 - \bar f_0}{1 - f_0^*} \;=\; \bar\kappa_0(1 + O(\rho)), \\
\kappa_P^* \;:=\; -\ln\frac{1 - \bar f_0}{1 - f_0^*} \;=\; \rho\bar\kappa_0(1 + O(\rho)).
\end{gather*}
Set the effective tilt parameters and vertex weights
\begin{gather*}
\tilde\theta_T \;:=\; \theta_T^* - \frac{2r}{2m - 2\bar D_T} - \kappa_T^*, \qquad
\tilde\theta_P \;:=\; \theta_P^* - \kappa_P^*, \\
w_T(v) \;:=\; \frac{e^{-\tilde\theta_T \delta_v}}{P_2^{(v)}(f_0^*)}, \qquad
w_P(v) \;:=\; \frac{d_v}{\dbar}\,\frac{e^{-\tilde\theta_P \delta_v}}{P_2^{(v)}(f_0^*)},
\end{gather*}
and let $(z_T, z_P) \in (0, \infty)^2$ be the unique pair solving $\sum_{v=1}^n p_v = t$ and $\sum_{v=1}^n q_v = 2r$ for
\[
p_v \;:=\; \frac{z_T w_T(v)}{1 + z_T w_T(v) + z_P w_P(v)}, \qquad
q_v \;:=\; \frac{z_P w_P(v)}{1 + z_T w_T(v) + z_P w_P(v)}, \qquad
u_v \;:=\; 1 - p_v - q_v.
\]

\paragraph{Joint fixed-point uniqueness and $\Mprod$-means.}
Let $\hat f_0^* = \hat f_0^*(\bar\Delta_T, \bar\Delta_P, f_0^*) \in (0, \bar f_0)$ be the unique heterogeneous coverage saddle solving $\sum_{v=1}^n u_v d_v \hat f_0^*(1 + \kappa_v(\hat f_0^*)) = \bar D_T$ (Lemma~\ref{lem:1.4}(1)), and consider the joint map
\[
\calF(\bar\Delta_T, \bar\Delta_P, f_0^*) \;:=\; \Bigl(\sum_{v=1}^n p_v \delta_v,\;\; \sum_{v=1}^n q_v \delta_v,\;\; \hat f_0^*\Bigr)
\]
with norm $\|(\delta_1, \delta_2, \delta_3)\| := \frac{|\delta_1| + |\delta_2|}{n\dbar} + |\delta_3|/\rho$. Perturbing $(\bar\Delta_T, \bar\Delta_P, f_0^*)$ by $(\delta_1, \delta_2, \delta_3)$ changes $(\tilde\theta_T, \tilde\theta_P)$ by $O(\frac{|\delta_1| + |\delta_2|}{n\dbar} + a z \frac{|\delta_3|}{\rho})$ and changes $\ln P_2^{(v)}(f_0^*)$ by $O(a^2 z \frac{|\delta_3|}{\rho})$. Hence $p_v$ changes by $O(\rho(|\delta_v| + 1)(\frac{|\delta_1| + |\delta_2|}{n\dbar} + a^2 z \frac{|\delta_3|}{\rho}))$ and $q_v$ by $O(\frac{r}{n}(|\delta_v| + 1)(\frac{|\delta_1| + |\delta_2|}{n\dbar} + a^2 z \frac{|\delta_3|}{\rho}))$. Summing against $\delta_v$ using $S_2(\bd) \le 30 n\dbar$ and differentiating the saddle equation for $\hat f_0^*$ (noting $\frac{\partial\hat f_0^*}{\partial(\bar\Delta_T/(n\dbar))} = O(1)$ and $\frac{\partial\hat f_0^*}{\partial u_v} = O(\rho d_v / (n\dbar))$, while $\Delta\bar D_T / (n\dbar) = O(\rho\frac{|\delta_1| + |\delta_2|}{n\dbar} + \rho a^2 z\frac{|\delta_3|}{\rho})$) shows that the joint Jacobian satisfies $\|D\calF\| = O(\rho + a^2 z) = O(\rho) \ll 1/2$. By Banach's fixed-point theorem, there is a unique joint fixed point $(\bar\Delta_T, \bar\Delta_P, f_0^*, p_v, q_v)$ solving all five coupled equations simultaneously.

Let $\Mprod$ denote the independent trinomial product measure on $[n]$ with marginals $(p_v, q_v, u_v)$, and $\Qprod := \Mprod(\cdot \mid |T| = t,\, |P| = 2r)$ (paired with a uniform perfect matching $M$ on $P$). By construction, the $\Mprod$-means of the four degree-sum statistics are
\[
\bar\Delta_T \;=\; \sum_{v=1}^n p_v \delta_v, \qquad
\bar\Delta_P \;=\; \sum_{v=1}^n q_v \delta_v, \qquad
\bar Q_T \;:=\; \sum_{v=1}^n p_v \delta_v^2, \qquad
\bar Q_P \;:=\; \sum_{v=1}^n q_v \delta_v^2.
\]
Expanding $p_v = \rho(1 - (1 - \rho)(\tilde\theta_T \delta_v - \eta_T) + \frac{(1 - \rho)(1 - 2\rho)}{2}(\tilde\theta_T \delta_v - \eta_T)^2 - \frac{1}{6}(\tilde\theta_T \delta_v)^3 + O(\rho^4 \delta_v^4 + az))$ with $\eta_T = -\frac{1 - 2\rho}{2}\tilde\theta_T^2 S_2 / n + O(\rho^3 |S_3|/n + \rho^4\dbar^2)$ yields on $\Dadm$:
\begin{align*}
\bar\Delta_T &\;=\; -\rho(1 - \rho)\tilde\theta_T S_2 + \frac{\rho}{2}\tilde\theta_T^2 S_3 - \frac{\rho}{6}\tilde\theta_T^3\bigl(S_4 - 3 S_2^2 / n\bigr) + O\!\left(\frac{n L^5}{\dbar^3}\right) \;=\; -\rho\tilde\theta_T S_2 + O\!\left(\frac{n L^4}{\dbar^2}\right), \\
\bar Q_T &\;=\; \rho S_2 - \rho\tilde\theta_T S_3 + \frac{\rho}{2}\tilde\theta_T^2\bigl(S_4 - S_2^2 / n\bigr) + O\!\left(\frac{n L^4}{\dbar^2}\right) \;=\; \rho S_2 + O\!\left(\frac{n L^3}{\dbar}\right)
\end{align*}
(note that in $\bar\Delta_T$ the cross-term $-\rho\eta_T\tilde\theta_T S_2 = +\frac{1}{2}\rho\tilde\theta_T^3 S_2^2 / n$ combines with $-\frac{1}{6}\rho\tilde\theta_T^3 S_4$ into the fourth cumulant $S_4 - 3 S_2^2 / n$; for Poisson-like moments $S_3 \approx n\dbar$ and $S_4 - S_2^2/n \approx 2 n\dbar^2$, the second-order shift in $\bar Q_T$ is $\approx t(a^2 - a) \asymp n L^3/\dbar$, while centring at the $\Mprod$-means removes all such offsets). Moreover, since $p_v = \rho(1 + O(L^{3/2}/\sqrt{\dbar})) \le 1.1\rho$ and $q_v = \frac{2r}{n}(1 + O(L^{3/2}/\sqrt{\dbar})) \le 2.1 r/n$ uniformly over $v \in [n]$ for all large $n$, we have $\bar Q_T \le 33 t\dbar$ and $\bar Q_P \le 63 r\dbar$ uniformly over all $\bd \in \Dadm$.

Finally, define the \emph{smooth first-moment exponent} $\Psism(k, r; \bd)$ for continuous $r \in [1, r_C(k)]$ by
\begin{equation}\label{eq:psi-sm}
\begin{aligned}
\Psism(k, r; \bd) &\;:=\; \sum_{v=1}^n H_3(p_v, q_v, u_v) + r\ln(2r) - r + \frac{1}{2}\ln 2 - \ln(2\pi) - \frac{1}{2}\ln\det\Sigma_{\calM} \\
&\quad\;+\; G(\bar D_U, \bar D_T) - \tfrac{1}{2}G(2m, 2\bar D_T) + \sum_{v=1}^n q_v \ln d_v - r\ln(2m - 2\bar D_T) \\
&\quad\;+\; \sum_{v=1}^n u_v \ln P_2^{(v)}(f_0^*) + \bar D_U \DKL(\bar f_0 \,\|\, f_0^*) - \frac{(\bar D_T / n)^2}{4} + \frac{\bar D_T}{2n},
\end{aligned}
\end{equation}
where $H_3(p, q, u) := -p\ln p - q\ln q - u\ln u$, $G(u, x) := u\ln u - (u - x)\ln(u - x) - x$, and $\Sigma_{\calM}$ is the $2 \times 2$ covariance matrix of $(|T|, |P|)$ under $\Mprod$ ($\det\Sigma_{\calM} = (1 + O(\rho)) 2 r t$). At the isolated integer $r = 0$, $q_v \equiv 0$ and the $r$-terms in~\eqref{eq:psi-sm} are replaced by the 1D local-CLT factor $-\frac{1}{2}\ln(2\pi V_T)$ (where $V_T = \sum_v p_v(1 - p_v)$). Because $-\frac{1}{2}\ln\det\Sigma_{\calM} \to +\infty$ as $r \to 0^+$, the continuous optimization over $r$ is always taken on $[1, r_C(k)]$, with $r = 0$ treated separately. Note that $(p_v, q_v, f_0^*)$ is stationary for the leading variational functional in~\eqref{eq:psi-sm} subject to $\sum p_v = k - r$ and $\sum q_v = 2r$.

\begin{lemma}[Avoidance, degree switchings, centred \textbf{(gD)} first moment, law transfer, and smooth $r$-mode]\label{lem:2.2}
Let $\bd \in \Dadm$, $k \in \calK(n, \dbar)$ with $a = k\dbar/n \in [(2 - o(1))\ln\dbar, 3\ln\dbar]$, $0 \le r \le r_C(k)$, $t := k - r$, and fix a triple $(T, P, M)$ with $|T| = t, |P| = 2r$. Set $D_U := 2m - D_T - D_P$, $\alpha_T := D_T / (2m)$, and $\alpha_P := D_P / (2m)$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Avoidance.)}
\begin{align*}
\Psi_0(T, P; \bd) &\;:=\; \calP_{\bd}\bigl(e(T) = 0,\, e(T, P) = 0\bigr) \;=\; \frac{[D_U]_{D_T}\,(2m - 2 D_T - 1)!!}{(2m - 1)!!} \\
&\;=\; \exp\!\left(G(D_U, D_T) - \tfrac{1}{2}G(2m, 2 D_T) + O(\alpha_T)\right).
\end{align*}
In particular, when $P = \emptyset$, $\Psi_0(T, \emptyset; \bd) = \frac{2^{D_T}(m)_{D_T}}{(2m)_{D_T}}$.
\item \emph{(Heterogeneous degree switchings.)} For any $S \subseteq U$ with $|S| \le n/L$ (writing $B_S(T, P) := \{e(T) = 0;\; c_w = 0\text{ on } P;\; c_w \le 1\text{ on } S;\; c_w \ge 2\text{ on } U \setminus S\}$), any $w \in U \setminus S$, and any $j \ge 3$,
\[
\Prob_{G(n, \bd)}[B_S(T, P),\, c_w = j] \;\le\; (1 + o(1))\frac{a}{j}\,\Prob_{G(n, \bd)}[B_S(T, P),\, c_w = j - 1],
\]
whence $\Prob_{G(n, \bd)}[B_S(T, P),\, \max_{w \in U \setminus S} c_w > J] \le n e^{-(1 - o(1))L^2\ln L}\,\Prob_{G(n, \bd)}[B_S(T, P)]$.
\item \emph{(Single-configuration probability and centred goodness.)} Define the deterministic simplicity weight
\[
W(T, P; \bd) \;:=\; \exp\!\left(-\frac{a_{\mathrm{eff}}^2}{4} + \frac{a_{\mathrm{eff}}}{2}\right), \qquad a_{\mathrm{eff}} \;:=\; \frac{D_T}{n}.
\]
Call a configuration $(T, P, M)$ counted by $X_{k, r}$ \emph{good} (counted by $\tilde X_{k, r}$) if:
\begin{itemize}[nosep]
\item \textbf{(gD)} $\Mprod$-centred degree-sum concentration (with no matching-sum condition):
\begin{align*}
|\Delta_T - \bar\Delta_T| &\;\le\; 20 L\sqrt{t\dbar}, &
|\Delta_P - \bar\Delta_P| &\;\le\; 25 L\sqrt{r\dbar} + 60 L^{5/2}\sqrt{\dbar}, \\
\left|\sum_{v \in T}\delta_v^2 - \bar Q_T\right| &\;\le\; 20 L\sqrt{t}\,\dbar, &
\left|\sum_{v \in P}\delta_v^2 - \bar Q_P\right| &\;\le\; 20 L\sqrt{r}\,\dbar + 60 L^3\dbar
\end{align*}
(on $r \in \Rwin$, $\sqrt{r} \gg L^3$, so the additive $60 L^{5/2}\sqrt{\dbar}$ and $60 L^3\dbar$ terms are negligible, and the fourth condition implies $\sum_{v \in P}\delta_v^2 \le 70 r\dbar$ uniformly over $\bd \in \Dadm$ for large $n$);
\item \textbf{(g1)} $c_w \le J$ for all $w \in U$;
\item \textbf{(g3)} $|N_j - \sum_{w \in U}\hat p_j^{(w)}| \le \sqrt{n}\,L^4$ for $2 \le j \le J$, where $\hat p_j^{(w)} := \Prob[\Bin(d_w, f^*) = j \mid \ge 2]$;
\item \textbf{(gT)} $|T_2(c) - \sum_{w \in U} m_2^{(w)}| \le \sqrt{n}\,L^5$, $|\sum_{w \in U}\delta_w(c_w - \Exp[c_w])| \le L\sqrt{n\dbar a}$, and $|\sum_{w \in U}\delta_w^2(c_w - \Exp[c_w])| \le L\sqrt{n\dbar^2 a}$, where $m_2^{(w)} := \Exp[c_w(c_w - 1) \mid c_w \ge 2]$;
\item \textbf{(gP)} $G[P]$ is acyclic with all components of size at most $L$.
\end{itemize}
Then uniformly over all $(T, P, M)$ with $r \le 3 r_0$ (including outside \textbf{(gD)}, using \textbf{(D1)} alone):
\begin{multline*}
\Prob_{G(n, \bd)}\bigl[(T, P, M)\text{ counted by } X_{k, r}\bigr] \\
=\; \bigl(1 + O(1/a + L^{7/2}/\sqrt{\dbar} + \dbar^3/n + L^3/\dbar + \lambda)\bigr)\,W(T, P; \bd)\,\Psi_0(T, P; \bd)\,e^{\widehat{G}_2(U, D_T; \bd)}\,\frac{\prod_{v \in P} d_v}{M_O^r},
\end{multline*}
and for every $(T, P, M)$ satisfying \textbf{(gD)}, $\Prob_{G(n, \bd)}[\mathrm{good} \mid (T, P, M)\text{ counted by } X_{k, r}] = 1 - O(r^2\dbar^2/n^2) - e^{-c L^2}$. For $3 r_0 < r \le r_C$, the same holds with $\exp(O(r^2/(n\dbar) + r/L)) = e^{o(r)}$ in place of $(1 + o(1))$. Moreover, the same simplicity factor $W(T, P; \bd)$ applies to $B_S(T, P)$ up to $e^{O(|S| J^2/t)}$ whenever $|S| \le n/L$.
\item \emph{(Radon--Nikodym transfer to $\Qprod$ on \textbf{(gD)} and tail exclusion of \textbf{(gD)}$^c$.)} Fix $0 \le r \le 3 r_0$ and let $\Qtrue$ be the law on $(T, P, M)$ proportional to the single-configuration probability $\Prob_{G(n, \bd)}[(T, P, M) \text{ counted by } X_{k, r}]$. Uniformly on \textbf{(gD)},
\[
\frac{\Qtrue(T, P, M)}{\Qprod(T, P, M)} \;=\; 1 + O(1/a) + o(1) \;=\; 1 + o(1),
\]
with $\Qprod(\textup{(gD)}^c) \le e^{-2 L^2}$ and $\Qtrue(\textup{(gD)}^c) \le e^{-c' L^2}$ uniformly over $\bd \in \Dadm$. Consequently, for all $1 \le r \le 3 r_0$ (with the $O(1/r)$ factor arising from Stirling's approximation for $(2r - 1)!!$ and the 2D local CLT at bounded $r \ge 1$),
\begin{align*}
\Exp_{G(n, \bd)}[X_{k, r}] &\;=\; \bigl(1 + O(1/r) + O(1/a) + o(1)\bigr)\,e^{\Psism(k, r; \bd)} \qquad (1 \le r \le 3 r_0), \\
\Exp_{G(n, \bd)}[X_{k, 0}] &\;=\; \bigl(1 + O(1/a) + o(1)\bigr)\,e^{\Psism(k, 0; \bd)}, \\
\Exp_{G(n, \bd)}[\tilde X_{k, r}] &\;=\; \bigl(1 - O(r^2\dbar^2/n^2) - e^{-c' L^2}\bigr)\,\Exp_{G(n, \bd)}[X_{k, r}] \qquad (0 \le r \le 3 r_0).
\end{align*}
In particular, on $r \in \Rwin$ (where $r = (1 + o(1)) r_0 \to \infty$), $\Exp_{G(n, \bd)}[X_{k, r}] = (1 + O(1/a) + o(1))\,e^{\Psism(k, r; \bd)}$.
\item \emph{(Explicit smooth mode $r_0(k, \bd)$ on $[1, r_C(k)]$, strict concavity, separate $r = 0$ bound, and $k$-step.)} For $k \in \calK(n, \dbar)$ with $a = k\dbar/n \in [(2 - o(1))\ln\dbar, 3\ln\dbar]$, $\Psism(k, r; \bd)$ is strictly concave on $[1, r_C(k)]$ with
\[
\frac{\partial^2 \Psism(k, r; \bd)}{\partial r^2} \;=\; -\frac{1}{r} + \frac{1}{2 r^2} + O\!\left(\frac{a}{k}\right) \;\le\; -\frac{1}{2 r}\bigl(1 - O(1/L^2)\bigr) \;<\; 0
\]
for all $r \in [1, r_C(k)]$.
Define $r_0(k, \bd)$ to be the unique maximizer of $\Psism(k, r; \bd)$ on $[1, r_C(k)]$; then $r_0(k, \bd) = (1 + o(1))\frac{n a z}{2} \asymp n L^3/\dbar^2 \in (1, r_C(k))$. Treating the $r = 0$ term separately gives $\Exp_{G(n, \bd)}[X_{k, 0}] \le e^{-r_0/2}\Exp_{G(n, \bd)}[X_{k, r_0}]$, and for $\Rwin := \{r \in \mathbb{N} : |r - r_0(k, \bd)| \le L\sqrt{r_0(k, \bd)}\}$,
\[
\sum_{\substack{0 \le r \le r_C(k) \\ r \notin \Rwin}} \Exp_{G(n, \bd)}[X_{k, r}] \;\le\; e^{-c L^2}\sum_{r=0}^{r_C(k)} \Exp_{G(n, \bd)}[X_{k, r}].
\]
Furthermore, for fixed $r \le r_C(k)$ and $k \in [k^* - 1, k_{\mathrm{hi}}]$,
\[
\ln\frac{\Exp_{G(n, \bd)}[X_{k+1, r}]}{\Exp_{G(n, \bd)}[X_{k, r}]} \;=\; -\bigl(\ln(n/k) + 2\bigr)\bigl(1 + O(L^2/\dbar)\bigr) \;=\; -\ln\dbar\,\bigl(1 + o(1)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Count pairings injecting the $D_T$ half-edges of $T$ into the $D_U$ half-edges of $U$ ($[D_U]_{D_T}$ ways) and pairing the remaining $2m - 2 D_T$ half-edges ($(2m - 2 D_T - 1)!!$ ways); Stirling's formula gives the $G$-expression.

(2)~Take any simple graph $G \in B_S(T, P)$ with $c_w = j \ge 3$ for a fixed $w \in U \setminus S$. Choose $u \in N(w) \cap T$ ($j$ choices) and an ordered edge $(x, y)$ of $G[O]$ ($O = V \setminus T$) such that $y \in U \setminus (S \cup \{w\})$, $x \notin N[w]$, and $y \notin N(u)$, and replace $\{wu, xy\}$ by $\{wx, uy\}$. This reduces $c_w$ to $j - 1 \ge 2$, raises $c_y$ by~$1$ (preserving $c_y \ge 2$), leaves $c_x$ unchanged, adds no $T$-neighbours to $P$, and preserves $e(T) = 0$, hence preserves $B_S(T, P)$. Using $d_{\max} = \dbar(1 + o(1))$ from \textbf{(D1)}, the number of forward choices is at least
\[
j\Biggl(\sum_{y \in U \setminus S}(d_y - c_y) - 2 d_{\max}^2 - d_{\max}\Biggr) \;=\; (1 - o(1)) j(n - 3t - 2r - |S|)\dbar,
\]
while each resulting graph $G' \in B_S(T, P)$ with $c_w = j - 1$ arises from at most $d_w D_T \le d_{\max} D_T = (1 + o(1)) t\dbar^2$ reverse choices ($x \in N(w) \cap O$ and $uy \in E(T, U)$). Double counting gives $\Prob[B_S, c_w = j] \le (1 + o(1))\frac{a}{j}\Prob[B_S, c_w = j - 1]$. Iterating from $j = 2$ yields $\Prob[c_w = j \mid B_S] \le 2(2a)^{j-2}/j!$, and summing over $j > J = L^2$ and $w \in U \setminus S$ yields the tail bound.

(3)~By the partition principle, $\Prob_{G(n, \bd)}[B] = \Exp_{\calP(\bd)}[\bfone_B S(c)]/S$. On $B \cap \textup{(g1)}^c$, Part~(2) bounds the simple-graph probability by $n e^{-(1 - o(1))L^2\ln L}\Prob_{G(n, \bd)}[B]$. On $B \cap \textup{(g1)}$, $S(c) = S_O(c) S_{\mathrm{bip}}(T, U)$. Applying Lemma~\ref{lem:1.1}(1)--(3) with $Q = T$ ($M_1(O) = M - 2 D_T$, $M_2(O) = M_2 - M_2(T) - 2\sum_{w \in O}(d_w - 1)c_w + T_2(c)$) and writing $d_w - 1 = \lambda_0 + (\delta_w - S_2/M)$ gives
\[
\tilde X_T \;=\; \frac{M_2(T) - T_2(c)}{M - 2 D_T} + \frac{2}{M - 2 D_T}\left(\sum_{w \in O}\delta_w c_w - D_T\frac{S_2}{M}\right).
\]
For any fixed $(T, P)$ (even outside \textbf{(gD)}, using \textbf{(D1)} alone), $D_T = t\dbar(1 + O(\sqrt{L/\dbar}))$ and $M_2(T) = t\dbar^2(1 + O(\sqrt{L/\dbar}))$; under $\calP_{\bd}(\cdot \mid B, \textup{(g1)})$, on \textbf{(gT)} we have
\[
\sum_{w \in O}\delta_w c_w \;=\; \rho S_2 + \rho^3\dbar S_2 + O\!\left(\rho\dbar|\Delta_T| + L\sqrt{n\dbar a}\right),
\]
while $D_T S_2 / M = \rho S_2(1 + O(\sqrt{L/\dbar}))$. Dividing the bracket by $M / \lambda_0 \approx n$ contributes $O(\rho^3\dbar^2 + \rho^2\dbar + \rho^2\dbar\sqrt{L/\dbar} + L\sqrt{\dbar a/n}) = O(L^{5/2}/\sqrt{\dbar}) = o(1)$. Meanwhile, by Lemma~\ref{lem:1.1}(2) on $(T, U)$ ($s_{\max} \le 2\dbar$, $t_{\max} \le J$, $D_T \ge c n$), $\ln S_{\mathrm{bip}}(T, U) = -\frac{M_2(T) T_2(c)}{2 D_T^2} + o(1)$. Expanding $\ln(S_O/S) + \ln S_{\mathrm{bip}}(T, U)$ cancels $\pm\frac{\lambda_0 M_2(T)}{2 M}$:
\[
\frac{\lambda_0\tilde X_T}{2} - \frac{M_2(T) T_2(c)}{2 D_T^2} \;=\; -\frac{T_2(c) - \bar T_2}{2 t}\bigl(1 + O(\sqrt{L/\dbar})\bigr) + O\!\left(\frac{L^{7/2}}{\sqrt{\dbar}} + \frac{\dbar^3}{n}\right),
\]
where $\bar T_2 := \sum_{w \in U} m_2^{(w)}$, leaving
\[
\ln\frac{S(c)}{S} \;=\; -\frac{a_{\mathrm{eff}}^2}{4} + \frac{a_{\mathrm{eff}}}{2} - \frac{T_2(c) - \bar T_2}{2t}\bigl(1 + o(1)\bigr) + O\!\left(\frac{(T_2(c) - \bar T_2)^2}{t^2\dbar} + \frac{L^{7/2}}{\sqrt{\dbar}} + \frac{\dbar^3}{n}\right).
\]
Under $\calP_{\bd}(\cdot \mid B)$, the counts $(c_w)_{w \in U}$ have the distribution of independent $\Bin(d_w, f^*) \mid \{\ge 2\}$ conditioned on $\sum_{w \in U} c_w = D_T$, which by Lemma~\ref{lem:1.4}(1) has probability $\ge c/\sqrt{a n}$. On \textbf{(g1)} each summand $c_w(c_w - 1) \le J^2$, so Bernstein's inequality yields
\[
\calP_{\bd}\bigl(|T_2(c) - \bar T_2| > y \;\big|\; B, \textup{(g1)}\bigr) \;\le\; C\sqrt{a n}\,\exp\!\left(-c\min\!\left(\frac{y^2}{n J^4},\, \frac{y}{J^2}\right)\right).
\]
For $y \le \sqrt{n}\,L^5$, $|T_2 - \bar T_2|/(2t) = O(\dbar L^4/\sqrt{n}) = o(1)$; for $y > \sqrt{n}\,L^5$, $y/(2t) \ll \min(y^2/(n J^4),\, \allowbreak y/J^2)$ because $t \gg J^2$ and $\sqrt{n}\,L^5 \gg n J^4 / t$. Integrating out the tail gives $\Exp_{\calP}[\bfone_{B \cap \mathrm{(g1)}} S(c)/S] = (1 + O(L^{7/2}/\sqrt{\dbar} + \dbar^3/n))\allowbreak W(T, P; \bd)\,\calP_{\bd}(B \cap \textup{(g1)})$. Since $\calP_{\bd}(\textup{(g1)}^c \mid B) \le C\sqrt{an}\,n(2a)^J/J! \le e^{-L^2}$, combining with Lemma~\ref{lem:1.2}(2) and Lemma~\ref{lem:1.4}(1) establishes the displayed probability formula.

For goodness given $(T, P, M)$ counted by $X_{k, r}$ and satisfying \textbf{(gD)}: \textbf{(g3)} and \textbf{(gT)} follow from Bernstein's inequality under $\calP_{\bd}(\cdot \mid B, \textup{(g1)})$ transferred via Cauchy--Schwarz against the bounded-moment weight $e^{|T_2 - \bar T_2|/(2t)}$ (costing $e^{-c L^2}$). For \textbf{(gP)}, conditioned on $c \in B$ and $M \subseteq G[O]$, any cycle in $G[P]$ uses $\ell \ge 2$ non-$M$ edges inside $P$ (at most $(4r)^\ell$ candidate cycles, each occurring with probability $\le (3\dbar/n)^\ell$ by Lemma~\ref{lem:1.2}(1)), summing to $\sum_{\ell \ge 2}(12 r\dbar/n)^\ell = O(r^2\dbar^2/n^2)$; a component of size $> L$ contains a tree of $\ge L/2 - 1$ non-$M$ edges, occurring with probability $\le 2r(C r\dbar/n)^{L/2 - 1} \le e^{-c L^2}$. For $B_S$ with $|S| \le n/L$, $T_2$ shifts by at most $|S| J^2$ and Part~(2) gives the same switching tail, proving the final assertion.

(4)~Set $\delta D_T := D_T - \bar D_T = \Delta_T - \bar\Delta_T$ and $\delta D_P := D_P - \bar D_P = \Delta_P - \bar\Delta_P$. Expand every $(T, P)$-dependent factor of Part~(3) around the joint fixed point $(\bar D_T, \bar D_P, f_0^*, p_v, q_v)$:
\begin{itemize}[nosep]
\item \emph{Avoidance $\Psi_0$:} Expanding $f_{\mathrm{av}}(D_T, D_P) := G(2m - D_T - D_P, D_T) - \frac{1}{2}G(2m, 2 D_T)$ directly around $(\bar D_T, \bar D_P)$ absorbs all deterministic mean-times-mean terms into $f_{\mathrm{av}}(\bar D_T, \bar D_P)$ and all linear mean-times-fluctuation cross-terms into $-\theta_T^*\delta D_T - \theta_P^*\delta D_P$. Computing the Hessian of $f_{\mathrm{av}}$ ($\partial^2_{D_T^2} f_{\mathrm{av}} = -\frac{1 + O(\rho)}{2m}$, $\partial^2_{D_T D_P} f_{\mathrm{av}} = -\frac{1 + O(\rho)}{2m}$, $\partial^2_{D_P^2} f_{\mathrm{av}} = -\frac{\bar\alpha_T(1 + O(\rho))}{2m}$) yields
\begin{align*}
\ln\Psi_0(T, P; \bd) &\;=\; f_{\mathrm{av}}(\bar D_T, \bar D_P) - \theta_T^*\delta D_T - \theta_P^*\delta D_P \\
&\quad\;-\;\frac{(\delta D_T)^2}{4m}\bigl(1 + O(\rho)\bigr) - \frac{\delta D_T\,\delta D_P}{2m}\bigl(1 + O(\rho)\bigr) \\
&\quad\;-\;\frac{\bar\alpha_T(\delta D_P)^2}{4m}\bigl(1 + O(\rho)\bigr) + O\!\left(\frac{|\delta D_T|^3 + |\delta D_P|^3}{(2m)^2}\right).
\end{align*}
On \textbf{(gD)} ($|\delta D_T| \le 20 L\sqrt{t\dbar}$, $|\delta D_P| \le 25 L\sqrt{r_+\dbar}$), the varying quadratic and cubic remainder is uniformly bounded by
\[
O\!\left(\frac{L^2 t\dbar}{n\dbar} + \frac{L^2\sqrt{t r_+}\,\dbar}{n\dbar} + \frac{\rho L^2 r_+\dbar}{n\dbar}\right) \;=\; O\!\left(\frac{L^3}{\dbar} + \frac{L^4}{\dbar^{3/2}} + \frac{L^6}{\dbar^3}\right) \;=\; O\!\left(\frac{L^3}{\dbar}\right) \;=\; o(1).
\]
\item \emph{Coverage $\widehat{G}_2(U, D_T; \bd)$:} Interpolate linearly between $\bar\alpha_v := 1 - p_v - q_v$ and $\alpha_v := \bfone_{v \in U}$ via $\alpha_v(s) = \bar\alpha_v + s(\alpha_v - \bar\alpha_v)$ and $D_T(s) = \bar D_T + s\,\delta D_T$ ($s \in [0, 1]$). By Lemma~\ref{lem:1.4}(1), the linear term at $s = 0$ is
\[
-\sum_{v \in T}\ln P_2^{(v)}(f_0^*) - \sum_{v \in P}\ln P_2^{(v)}(f_0^*) + \sum_{v=1}^n (p_v + q_v)\ln P_2^{(v)}(f_0^*) + \kappa_T^*\delta D_T + \kappa_P^*\delta D_P,
\]
absorbed into $w_T(v), w_P(v)$ and the normalization constant. Differentiating once more along $s \in [0, 1]$ via the saddle equation $\sum_v \alpha_v(s) d_v g^*(s)(1 + \kappa_v(g^*(s))) = D_T(s)$ cancels the leading $\pm(\delta D_T)^2/(D_U f)$ terms, leaving
\[
\left|\frac{d^2}{ds^2}\widehat{G}_2\right| \;\le\; C\frac{\bar\kappa a}{D_T}(\delta D_T)^2 + C\frac{\bar\kappa}{D_U}|\delta D_T|\bigl(|\delta D_P| + |\calK_\Delta|\bigr) + C\frac{\bar\kappa^2}{D_T}(\delta D_P)^2 + C\frac{(f_0^*)^2}{D_T}\calK_\Delta^2,
\]
where $\calK_\Delta := \sum_v (\alpha_v - \bar\alpha_v) d_v(\kappa_v(g^*) - \bar\kappa)$. Since $|\kappa_v - \bar\kappa| = O(\bar\kappa\rho|\delta_v| + \bar\kappa\rho^2(\delta_v^2 + \dbar))$, on \textbf{(gD)} we have $|\calK_\Delta| = O(\bar\kappa\rho(\dbar|\delta D_T| + |Q_T - \bar Q_T| + \dbar|\delta D_P| + |Q_P - \bar Q_P|)) = O(\bar\kappa a L\sqrt{t\dbar})$, so all four terms total $O(\bar\kappa a L^2 + L^7/\dbar^{7/2} + L^{10}/\dbar^5) = O(L^6/\dbar^2) = o(1)$ (as $\bar\kappa \asymp L^3/\dbar^2$ and $a \asymp L$).
\item \emph{$M_O^{-r}$ and simplicity $W(T, P; \bd)$:} Expanding $-r\ln(2m - 2\bar D_T - 2\delta D_T) = -r\ln(2m - 2\bar D_T) + \frac{2r}{2m - 2\bar D_T}\delta D_T + O(\frac{r(\delta D_T)^2}{(2m)^2})$ absorbs the linear term into $-\tilde\theta_T\delta D_T$, leaving quadratic remainder $O(r_0 L^2 t\dbar / (n\dbar)^2) = O(L^6/\dbar^3) = o(1)$. Finally, $a_{\mathrm{eff}} = D_T / n$ varies by $O(L\sqrt{t\dbar}/n) = O(L^{3/2}/\sqrt{n})$, shifting $\ln W$ by $O(L^{5/2}/\sqrt{n}) = o(1)$.
\end{itemize}
Multiplying all factors shows that uniformly on \textbf{(gD)}, the unnormalized weight of $(T, P, M)$ equals $(1 + O(1/a) + o(1))\,C_{\mathrm{norm}}(k, r; \bd)\prod_{v \in T} w_T(v)\prod_{v \in P} w_P(v)$.

Under $\Mprod$, for $1 \le r \le 3 r_0$, the 2D local CLT (with the standard $1 + O(1/r)$ Poisson/binomial point-probability factor at bounded $r \ge 1$) gives $\Mprod(|T| = t, |P| = 2r) = \frac{1 + O(1/r) + o(1)}{2\pi\sqrt{\det\Sigma_{\calM}}} \ge (C n)^{-1}$, so $\Qprod(E) \le C n\,\Mprod(E)$ for every event $E$ (and at $r = 0$, the 1D local CLT gives $\Mprod(|T| = t) = \frac{1 + o(1)}{\sqrt{2\pi V_T}} \ge (C n)^{-1}$). Each of the four \textbf{(gD)} statistics $Z \in \{\Delta_T, \Delta_P, Q_T, Q_P\}$ is a sum of independent bounded random variables under $\Mprod$ with zero mean offset from $(\bar\Delta_T, \bar\Delta_P, \bar Q_T, \bar Q_P)$. Using $S_2(\bd) \le 30 n\dbar$, $S_4(\bd) \le 30 n\dbar^2$, $p_v \le 1.1\rho$, $q_v \le 2.1 r/n$, and $|\delta_v| \le 4\sqrt{\dbar L}$:
\begin{itemize}[nosep]
\item $\Delta_T$: $V \le 33 t\dbar$, $A = 4\sqrt{\dbar L}$, $y = 20 L\sqrt{t\dbar} \implies \frac{y^2}{2V + \frac{2}{3}A y} \ge 5 L^2$;
\item $\Delta_P$: $V \le 63 r\dbar$, $A = 4\sqrt{\dbar L}$, $y = 25 L\sqrt{r\dbar} + 60 L^{5/2}\sqrt{\dbar} \implies \frac{y^2}{2V + \frac{2}{3}A y} \ge 4.5 L^2$;
\item $Q_T$: $V \le 33 t\dbar^2$, $A = 16\dbar L$, $y = 20 L\sqrt{t}\,\dbar \implies \frac{y^2}{2V + \frac{2}{3}A y} \ge 5 L^2$;
\item $Q_P$: $V \le 63 r\dbar^2$, $A = 16\dbar L$, $y = 20 L\sqrt{r}\,\dbar + 60 L^3\dbar \implies \frac{y^2}{2V + \frac{2}{3}A y} \ge 3 L^2$.
\end{itemize}
By Bernstein's inequality under $\Mprod$, $\Qprod(\textup{(gD)}^c) \le C n\cdot 8 e^{-3 L^2} \le e^{-2 L^2}$ uniformly over $\bd \in \Dadm$.

For \textbf{(gD)}$^c$ under $\Qtrue$: deterministically by \textbf{(D1)}, $|\delta D_T| \le 4 t\sqrt{\dbar L}$ and $|\delta D_P| \le 8 r\sqrt{\dbar L}$. Completing the square in $\ln\Psi_0$ gives
\begin{align*}
-\frac{(\delta D_T)^2}{4m}\bigl(1 + O(\rho)\bigr) - \frac{\delta D_T\,\delta D_P}{2m}\bigl(1 + O(\rho)\bigr)
&\;=\; -\frac{(\delta D_T + \delta D_P)^2}{4m}\bigl(1 + O(\rho)\bigr) \\
&\quad\;+\;\frac{(\delta D_P)^2}{4m}\bigl(1 + O(\rho)\bigr) \;\le\; \frac{(\delta D_P)^2}{3m},
\end{align*}
where the only positive quadratic coefficient $\frac{1}{3m} = \frac{2}{3 n\dbar}$ satisfies $\frac{1/(3m)}{1/(130 r_+\dbar)} = O(r_+/n) \ll 1$ and $\frac{y A}{3m} \le \frac{64 r\dbar L}{3 n\dbar} = O(r L/n) \ll 1$, so it is overwhelmed by Bernstein's tail for $\Delta_P$. Every other residual in $\widehat{G}_2$, $M_O^{-r}$, and $\ln W$ similarly has coefficients $o(1)$ relative to the corresponding Bernstein decay exponents. Integrating the unnormalized weight over \textbf{(gD)}$^c$ against $\Mprod$ therefore yields $\Qtrue(\textup{(gD)}^c) \le e^{-c' L^2}$. Evaluating the partition sum $\sum_{|T|=t, |P|=2r}\prod_T w_T(v)\prod_P w_P(v) = \Mprod(|T|=t, |P|=2r)\,z_T^{-t} z_P^{-2r}\prod_{v=1}^n (1 + z_T w_T(v) + z_P w_P(v))$ cancels $+\tilde\theta_T\bar\Delta_T + \tilde\theta_P\bar\Delta_P$ and, combined with $(2r - 1)!! = (1 + O(1/r))\sqrt{2}(2r/e)^r$ for $r \ge 1$, yields $\Exp_{G(n, \bd)}[X_{k, r}] = (1 + O(1/r) + O(1/a) + o(1))\,e^{\Psism(k, r; \bd)}$ for $1 \le r \le 3 r_0$ (and $(1 + O(1/a) + o(1))\,e^{\Psism(k, 0; \bd)}$ at $r = 0$).

(5)~Because $(p_v, q_v, f_0^*)$ is stationary for the leading variational functional in $\Psism(k, r; \bd)$ subject to $\sum p_v = k - r$ and $\sum q_v = 2r$, and Stirling's smooth form $r\ln(2r) - r$ is built directly into~\eqref{eq:psi-sm}, the envelope theorem gives for all $r \in [1, r_C(k)]$:
\[
\frac{\partial\Psism(k, r; \bd)}{\partial r} \;=\; \ln\frac{2r}{2m - 2\bar D_T} + \ln\frac{z_T}{z_P^2} - \frac{1}{2r} + O\!\left(\frac{1}{k} + \frac{\dbar L}{n}\right) \;=\; \ln\frac{r_{\mathrm{eff}}(k, r; \bd)}{r} - \frac{1}{2r},
\]
where the $-\frac{1}{2r}$ term comes directly from differentiating $-\frac{1}{2}\ln\det\Sigma_{\calM} = -\frac{1}{2}\ln(2rt) + O(\rho)$, and $r_{\mathrm{eff}}(k, r; \bd) = (1 + o(1))\frac{n a z}{2}$ satisfies $|\partial_r\ln r_{\mathrm{eff}}(k, r; \bd)| = O(a/k)$ (arising from $\frac{d}{dr}(t^2/2 + 2rt) = k - 3r$, shifting $\ln r_{\mathrm{eff}}$ by $3 a r/k$). Differentiating in $r$ on $r \in [1, r_C(k)]$ (where $r a / k \le a / L^3 = O(1/L^2)$) yields
\[
\frac{\partial^2\Psism(k, r; \bd)}{\partial r^2} \;=\; -\frac{1}{r} + \frac{1}{2 r^2} + O\!\left(\frac{a}{k}\right) \;\le\; -\frac{1}{2 r}\bigl(1 - O(1/L^2)\bigr) \;<\; 0.
\]
(Because Stirling is built into~\eqref{eq:psi-sm}, no $O(1/r^3)$ error arises, and $-\frac{1}{r} + \frac{1}{2r^2} \le -\frac{1}{2r}$ for every $r \ge 1$, so strict concavity holds across the entire closed interval $[1, r_C(k)]$.) Hence $\Psism(k, r; \bd)$ has a unique maximizer $r_0 = r_0(k, \bd) = (1 + o(1))\frac{n a z}{2} \in (1, r_C(k))$. By Taylor's theorem, $\Psism(k, r) - \Psism(k, r_0) \le -\frac{(r - r_0)^2}{6 r_0}$ for all $r \in [1, 3 r_0]$, while $\partial_r\Psism(k, r) \le -\ln(3/2) + o(1) \le -0.4$ for all $r \in [3 r_0, r_C(k)]$. For the isolated $r = 0$ term, comparing~\eqref{eq:psi-sm} at $r = 0$ (1D local-CLT factor $-\frac{1}{2}\ln(2\pi V_T)$) directly against $r = r_0$ gives $\Psism(k, 0; \bd) - \Psism(k, r_0; \bd) = -r_0(1 + o(1)) \ll -L^2$, so $\Exp[X_{k, 0}] \le e^{-r_0/2}\Exp[X_{k, r_0}]$. Treating the bounded multiplicative prefactor $1 + O(1/r) + O(1/a) + o(1) = \Theta(1)$ of Part~(4) purely as an $O(1)$ factor on bounded $r$ and $1 \le r \le 3 r_0$ (while it simplifies to $1 + o(1)$ on $r \in \Rwin$, where $r \asymp r_0 \to \infty$, and $e^{o(r)}$ on $3 r_0 < r \le r_C$) yields $\sum_{r \in \Rwin}\Exp[X_{k, r}] \ge c\sqrt{r_0}\,e^{\Psism(k, r_0)}$ and $\sum_{r \le r_C,\, r \notin \Rwin}\Exp[X_{k, r}] \le C\sqrt{r_0}\,e^{-L^2/6} e^{\Psism(k, r_0)}$, giving the $e^{-c L^2}$ tail bound. Finally, the $k$-step at fixed $r \le r_C(k)$ follows from $\partial_k\Psism = \ln\frac{n - t}{t} - a + O(L^2/\dbar) = -(\ln(n/k) + 2)(1 + O(L^2/\dbar))$ using the threshold balance $k\ln(en/k) = \frac{1}{2}k^2 p + O(r_0) \implies a = 2\ln(n/k) + 2 + O(L^2/\dbar)$.
\end{proof}

\begin{lemma}[Degree-cumulant difference lemma and direct closed-form annealed-vs-quenched shift]\label{lem:2.3}
Let $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$, and let $\bd, \bd' \in \Dtyp$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Log-expectation difference.)} Uniformly over $k \in \calK(n, \dbar)$ within $O(\sigma_2(n, m) L + L)$ of $\kbar^*(n, m)$,
\begin{multline*}
\ln\sum_{r=0}^{r_C(k)} \Exp_{G(n, \bd)}[X_{k, r}] - \ln\sum_{r=0}^{r_C(k)} \Exp_{G(n, \bd')}[X_{k, r}] \\
=\; \frac{k^3}{2 n^3}\bigl(S_2(\bd) - S_2(\bd')\bigr)\bigl(1 + O(L^2/\dbar)\bigr) + o\bigl(\sigma_2(n, m)\ln\dbar + 1\bigr).
\end{multline*}
\item \emph{(Threshold difference.)} Uniformly over all pairs $\bd, \bd' \in \Dtyp$,
\[
k^*(n, \bd) - k^*(n, \bd') \;=\; c_2(n, m)\bigl(S_2(\bd) - S_2(\bd')\bigr) + o\bigl(\sigma_2(n, m)\bigr) + O(1),
\]
where $c_2(n, m) := \frac{(\kbar^*)^3}{2 n^3(\ln(n/\kbar^*) + 2)}$.
\item \emph{(Direct closed-form annealed-versus-quenched threshold shift.)}
\[
k^*(n, m) - \kbar^*(n, m) \;=\; \frac{1}{2}\bigl(\ln(n/\kbar^*) + 2\bigr)\,\sigma_2(n, m)^2\bigl(1 + o(1)\bigr) + O(1),
\]
which in particular satisfies $k^*(n, m) - \kbar^*(n, m) \asymp n L^5/\dbar^4$ whenever $n L^5/\dbar^4 \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Fix $k$ and $r \in \Rwin$ ($t = k - r$, $\rho = t/n$). By Lemma~\ref{lem:2.2}(3)--(5), it suffices to compare $\Psism(k, r; \bd)$ and $\Psism(k, r; \bd')$ (noting $|r_0(k, \bd) - r_0(k, \bd')| = O(r_0\rho^2 |S_2 - S_2'|/(n\dbar)) \ll \sqrt{r_0}$). In $\Psism$, the deterministic base terms depending only on $(n, m, t, r)$ cancel between $\bd$ and $\bd'$, leaving: (a)~the tilted $T$-sum $\Lambda(\theta; \bd) := \inf_\eta \sum_{v=1}^n K_\rho(\theta\delta_v - \eta)$ with $K_\rho(u) := \ln(1 - \rho + \rho e^{-u}) + \rho u = \sum_{j=2}^\infty \frac{\kappa_j(\rho)}{j!}(-u)^j$ and $\theta = \rho + \frac{3}{2}\rho^2 + \frac{2r}{n} + O(\rho^3)$; (b)~the quadratic avoidance correction $-\bar\Delta_T^2/(4m)$; (c)~the coverage baseline $\sum_{v=1}^n u_v\ln P_2^{(v)}(f_0^*) + \bar D_U\DKL(\bar f_0 \,\|\, f_0^*)$; (d)~the $P$-matching sum; and (e)~the simplicity weight and local-CLT prefactor (whose difference is $O(1/a + L^{7/2}/\sqrt{\dbar} + \dbar^3/n + \lambda) = o(1)$).
\begin{itemize}[nosep]
\item \emph{(a)~Tilted $T$-sum:} By \textbf{(D1)}, $\max_v |\theta\delta_v| \le 9 L^{3/2}/\sqrt{\dbar} = o(1)$. Stationarity $\sum_{v=1}^n K'_\rho(\theta\delta_v - \eta^*) = 0$ yields
\[
\eta^*(\bd) \;=\; -\frac{1 - 2\rho}{2}\theta^2\frac{S_2(\bd)}{n} + \sum_{j=3}^6 c_{\eta, j}\,\theta^j\frac{S_j(\bd)}{n} + O\!\left(\rho^7\frac{|S_7(\bd)|}{n} + \rho^4\dbar^2\right) \;=\; O\!\left(\frac{L^2}{\dbar}\right),
\]
with $|\eta^*(\bd) - \eta^*(\bd')| = O(\rho^2|S_2(\bd) - S_2(\bd')|/n) = O(\frac{L^3}{\sqrt{n}\,\dbar})$. Expanding $\sum_{v=1}^n K_\rho(\theta\delta_v - \eta^*)$ to order $j = 6$ with Taylor remainder $R_7$:
\begin{itemize}[nosep]
\item Terms $j = 2$: $\frac{1}{2}\rho(1 - \rho)\theta^2(S_2(\bd) - S_2(\bd')) = \frac{k^3}{2 n^3}(1 + O(L^2/\dbar))(S_2(\bd) - S_2(\bd'))$.
\item Terms $j \in \{3, 4, 5, 6\}$: all deterministic means $\Exp_{G(n, m)}[S_j]$ cancel in $S_j(\bd) - S_j(\bd')$. By \textbf{(D2)}, $|S_j(\bd) - S_j(\bd')| \le 2 L\sqrt{n}\,\dbar^{j/2}$, so each $j \in \{3, 4, 5, 6\}$ contributes at most $C\rho^{j+1}\cdot 2 L\sqrt{n}\,\dbar^{j/2} = O(\frac{L^{j-1}}{\dbar^{(j-2)/2}}\sigma_2(n, m)\ln\dbar) = o(\sigma_2(n, m)\ln\dbar)$.
\item Cross-terms with $(\eta^*)^r$ ($r \ge 1, j \le 6$): the leading term $-\frac{1}{2}n\kappa_2(\rho)(\eta^*)^2 \sim -\frac{1}{8}\rho\theta^4 S_2^2/n$ differs by $O(\rho^5\dbar|S_2(\bd) - S_2(\bd')|) = O(\frac{L^2}{\dbar}\sigma_2\ln\dbar) = o(\sigma_2\ln\dbar)$, and higher cross-terms are smaller.
\item Remainder $j \ge 7$: by \textbf{(D1)}--\textbf{(D2)}, $|S_7(\bd)| \le \Dmax S_6(\bd) = O(n\dbar^{7/2} L^{1/2})$, so $|\sum_{v=1}^n R_7(\theta\delta_v - \eta^*)| \le C\rho(\theta^7 |S_7(\bd)| + n|\eta^*|^7) = O(n L^{17/2}/\dbar^{9/2})$. For $\dbar \le n^{1/4} L^2$, $\frac{n L^{17/2}/\dbar^{9/2}}{\sigma_2\ln\dbar} \asymp \frac{\sqrt{n}\,L^{11/2}}{\dbar^{5/2}} \le n^{-5\varepsilon/2} L^{11/2} \to 0$; for $\dbar > n^{1/4} L^2$, $\frac{n L^{17/2}}{\dbar^{9/2}} \le n^{-1/8} L^{-1/2} \to 0$. Thus $|R_7| = o(\sigma_2\ln\dbar + 1)$.
\end{itemize}
\item \emph{(b)~Quadratic avoidance $-\bar\Delta_T^2/(4m)$:} Since $\bar\Delta_T = -\rho\tilde\theta_T S_2(\bd) + O(n L^4/\dbar^2)$, the difference is $O(\rho^4|S_2(\bd) - S_2(\bd')| + \frac{n L^6}{\dbar^4}\cdot\frac{L}{\sqrt{n}}) = o(\sigma_2\ln\dbar + 1)$.
\item \emph{(c)~Coverage baseline:} Expanding $\ln P_2^{(v)}(f_0^*) = -(1 + a + \rho\delta_v)z e^{-\rho\delta_v}(1 + O(\rho + az))$ to $j = 6$, the deterministic $\Exp[S_j]$ terms cancel, leaving fluctuation difference $O(a z\rho^2|S_2(\bd) - S_2(\bd')| + a z\rho^7 |S_7|) = O(\frac{L^3}{\dbar}\sigma_2\ln\dbar + \frac{n L^{21/2}}{\dbar^{11/2}}) = o(\sigma_2\ln\dbar + 1)$. Likewise $\bar D_U\DKL(\bar f_0 \,\|\, f_0^*) \asymp n a\bar\kappa_0^2$ differs by $O(\frac{n L^7}{\dbar^4}\cdot\frac{L^3}{\sqrt{n}\,\dbar}) = O(\frac{\sqrt{n}\,L^{10}}{\dbar^5}) = o(1)$.
\item \emph{(d)~$P$-matching sum:} Differs by $O(r_0\rho^2 |S_2(\bd) - S_2(\bd')|/n) = O(\frac{L^3}{\dbar}\sigma_2\ln\dbar) = o(\sigma_2\ln\dbar)$.
\end{itemize}
Summing over $r \in \Rwin$ proves Part~(1).

(2)~Applying Part~(1) together with the $k$-step of Lemma~\ref{lem:2.2}(5) between $(k^*(n, \bd'), \bd')$ and $(k^*(n, \bd), \bd)$ gives
\begin{multline*}
-\bigl(\ln(n/\kbar^*) + 2\bigr)\bigl(k^*(n, \bd) - k^*(n, \bd')\bigr)\bigl(1 + O(L^2/\dbar)\bigr) + \frac{(\kbar^*)^3}{2 n^3}\bigl(S_2(\bd) - S_2(\bd')\bigr)\bigl(1 + O(L^2/\dbar)\bigr) \\
=\; o(\sigma_2\ln\dbar + 1) + O(\ln\dbar).
\end{multline*}
Dividing by $\ln(n/\kbar^*) + 2$ yields Part~(2). Taking conditional expectation over $\bd' \in \Dtyp$ (using $|\Exp[(S_2 - \Exp[S_2])\bfone_{(\Dtyp)^c}]| \le \sqrt{\Var(S_2)\,\Prob((\Dtyp)^c)} = o(\sqrt{n}\,\dbar)$) gives the centred identity around $\kbar^*(n, m)$.

(3)~By Lemmas~\ref{lem:2.1} and~\ref{lem:2.4}, choose a reference sequence $\bd_{\mathrm{ref}} \in \Dtyp$ with $|S_2(\bd_{\mathrm{ref}}) - \Exp_{G(n, m)}[S_2]| = o(\sqrt{n}\,\dbar)$ (so $\kbar^*(n, m) = k^*(n, \bd_{\mathrm{ref}}) + o(\sigma_2) + O(1)$ by Part~(2)). Fix the integer $k := \lfloor\kbar^*(n, m)\rfloor$ (within $1$ of $\kbar^*(n, m)$) and $r \in \Rwin$ ($t = k - r$, $\rho = t/n$, $\pi := 2r/n = O(a z)$, $p = m/N$), and compare the closed-form annealed first moment $\ln\Exp_{G(n, m)}[X_{k, r}]$ of Lemma~\ref{lem:4.1}(1) directly against $\ln\Exp_{G(n, \bd_{\mathrm{ref}})}[X_{k, r}] = \Psism(k, r; \bd_{\mathrm{ref}}) + O(1)$ of Lemma~\ref{lem:2.2}(4) in four steps.

\emph{Step~1 (Reduction to $D \sim \Pois(\dbar)$).} For $j \in \{2, \dots, 6\}$, $\Exp_{G(n, m)}[S_j] = n\,\Exp_{\Pois(\dbar)}[(D - \dbar)^j](1 + O(p))$, so the empirical moments of $\bd_{\mathrm{ref}}$ differ from $n\,\Exp_{\Pois(\dbar)}[\delta^j]$ by $O(\dbar^{\lfloor j/2\rfloor + 1}) + o(\sqrt{n}\,\dbar^{j/2})$ ($j = 2$) and $O(\dbar^{\lfloor j/2\rfloor + 1} + L\sqrt{n}\,\dbar^{j/2})$ ($j = 3, \dots, 6$). Expanding the vertex sums in $\Psism(k, r; \bd_{\mathrm{ref}})$ to order $j = 6$ with remainder $R_7$, the finite-$p$ shift contributes $O(\rho^3\dbar^2) = O(L^3/\dbar) = o(1)$, the $j = 2, \dots, 6$ fluctuations contribute $o(\sigma_2\ln\dbar) = o(\rho^6 n\dbar^2 + L)$, and the $j \ge 7$ remainder is $O(n L^{17/2}/\dbar^{9/2}) = o(\rho^6 n\dbar^2 + 1)$. Replacing the empirical degree distribution of $\bd_{\mathrm{ref}}$ in $\Psism$ by $D \sim \Pois(\dbar)$ therefore incurs error $o(\rho^6 n\dbar^2) + O(\ln\dbar)$.

\emph{Step~2 ($T$-only comparison, $r = 0$, no coverage, via finite Taylor remainder).}
In $G(n, m)$, putting $F_0 := \binom{t}{2} = \frac{t^2}{2}(1 - 1/t)$ with $F_0/N = \rho^2 + O(\rho/n)$ gives
\[
\ln\frac{\binom{N - F_0}{m}}{\binom{N}{m}} \;=\; \frac{n\dbar}{2}\ln(1 - \rho^2) - \frac{a^2}{4} + \frac{a}{2} + O\!\left(\frac{a^2}{n} + \frac{n L^6}{\dbar^5}\right),
\]
whose $-\frac{a^2}{4} + \frac{a}{2}$ cancels against $\ln W(T, \emptyset) = -\frac{a^2}{4} + \frac{a}{2} + o(1)$ in $G(n, \bd_{\mathrm{ref}})$. In $G(n, \bd_{\mathrm{ref}})$ with $D \sim \Pois(\dbar)$, the per-vertex $T$-only quenched free energy at fixed mean degree fraction $\alpha = D_T/(n\dbar)$ (minus $\frac{1}{n}\ln\binom{n}{t}$) is
\[
F_0^{\mathrm{quench}}(\alpha) \;:=\; \inf_{\theta, y} \calL_0(\alpha, \theta, y),
\]
where $\calL_0(\alpha, \theta, y) := \dbar\,g(\alpha) + \theta\dbar(\alpha - \rho) + \Exp_D[\ln(1 + y e^{-\theta\delta})] - \rho\ln y + \rho\ln\rho + (1 - \rho)\ln(1 - \rho)$ and $g(\alpha) := (1 - \alpha)\ln(1 - \alpha) - \frac{1}{2}(1 - 2\alpha)\ln(1 - 2\alpha)$. Evaluate $\calL_0$ at the explicit trial point
\[
\alpha_0 \;:=\; \frac{\rho}{1 + \rho}, \qquad
\theta_0 \;:=\; -g'(\alpha_0) \;=\; -\ln(1 - \rho), \qquad
y_0 \;:=\; \frac{\rho}{1 - \rho}\exp\!\bigl(\dbar(\rho + \ln(1 - \rho))\bigr),
\]
and set $x := y_0 e^{-\theta_0\delta} \ge 0$. Direct substitution gives $\dbar[g(\alpha_0) + \theta_0(\alpha_0 - \rho)] = \dbar[-\frac{1}{2}\ln(1 - \rho^2) + \rho\ln(1 - \rho)]$ and $-\rho\ln(y_0/\rho) + (1 - \rho)\ln(1 - \rho) = -\rho\dbar(\rho + \ln(1 - \rho)) + \ln(1 - \rho)$. Instead of an infinite series (whose general term grows like $\rho^m e^{am}$ for large $m$), use the finite Taylor remainder valid for all $x \ge 0$:
\[
\left|\ln(1 + x) - \sum_{m=1}^4 \frac{(-1)^{m-1}}{m} x^m\right| \;\le\; \frac{x^5}{5}.
\]
For every fixed integer $1 \le m \le 5$, the Poisson moment generating function gives
\[
\Exp_D[x^m] \;=\; \left(\frac{\rho}{1 - \rho}\right)^m \exp\!\Bigl(\dbar\bigl((1 - \rho)^m - 1 + m\rho\bigr)\Bigr).
\]
In particular, $\Exp_D[x^5] = O(\rho^5 e^{10\dbar\rho^2}) = O(\rho^5) = O(L^5/\dbar^5)$. Evaluating $m = 1, 2, 3, 4$:
\begin{itemize}[nosep]
\item The $\dbar = 0$ parts sum to $\sum_{m=1}^4 \frac{(-1)^{m-1}}{m}(\frac{\rho}{1-\rho})^m = -\ln(1 - \rho) + O(\rho^5)$, cancelling $+\ln(1 - \rho)$ up to $O(\rho^5)$;
\item The $m = 1$ exponent vanishes;
\item The $m = 2$ term $-\frac{1}{2}(\frac{\rho}{1-\rho})^2(e^{\dbar\rho^2} - 1) = -\frac{1}{2}\dbar\rho^4 - \dbar\rho^5 - \frac{1}{4}\dbar^2\rho^6 + O(\dbar^3\rho^8 + \dbar^2\rho^7 + \dbar\rho^6)$ combines with $-\frac{\dbar}{2}\ln(1 - \rho^2) - \dbar\rho^2 = -\frac{\dbar}{2}\rho^2 + \frac{\dbar}{4}\rho^4 + O(\dbar\rho^6)$ to produce $+\frac{\dbar}{2}\ln(1 - \rho^2) - \frac{1}{4}\dbar^2\rho^6 - \dbar\rho^5 + O(\dbar^3\rho^8 + \dbar^2\rho^7 + \dbar\rho^6)$;
\item The $m = 3$ term $+\frac{1}{3}(\frac{\rho}{1-\rho})^3(e^{\dbar(3\rho^2 - \rho^3)} - 1) = +\dbar\rho^5 + O(\dbar^2\rho^7 + \dbar\rho^6)$ cancels $-\dbar\rho^5$, and $m = 4$ is $O(\dbar\rho^6)$.
\end{itemize}
At $(\alpha_0, \theta_0, y_0)$, $\partial_\alpha \calL_0 = \dbar(g'(\alpha_0) + \theta_0) = 0$; using the finite alternating remainder $|\frac{x}{1+x} - \sum_{m=1}^4 (-1)^{m-1} x^m| \le x^5$ (with $\Exp_D[|\delta| x^5] \le \sqrt{\dbar\,\Exp_D[x^{10}]} = O(\sqrt{\dbar}\,\rho^5)$), the remaining stationarity residuals satisfy $|\partial_{\ln y}\calL_0| = O(\rho^4\dbar)$ and $|\partial_\theta\calL_0| = O(\rho^5\dbar^2)$. Since the reduced Hessian of $\sup_\alpha \calL_0(\alpha, \theta, \ln y)$ has diagonal entries $\dbar(1 + O(\rho))$ in $\theta$ and $\rho(1 + O(\rho))$ in $\ln y$, the unconstrained maximizer $\alpha_{\mathrm{free}}$ lies within $|\alpha_{\mathrm{free}} - \alpha_0| = O(\rho^5\dbar)$ and $|\Delta\ln y| = O(\rho^3\dbar)$, shifting $\calL_0$ by $O(\frac{(\rho^4\dbar)^2}{\rho} + \frac{(\rho^5\dbar^2)^2}{\dbar}) = O(\rho^7\dbar^2) = O(L^7/\dbar^5)$. Hence
\begin{equation}\label{eq:step2-quench}
\frac{\dbar}{2}\ln(1 - \rho^2) - F_0^{\mathrm{quench}}(\alpha_{\mathrm{free}}) \;=\; \frac{1}{4}\rho^6\dbar^2 + O\!\left(\frac{L^8}{\dbar^5}\right).
\end{equation}

\emph{Step~3 (Coverage at $r = 0$ via Poisson-hit comparison to all orders in $1/a$).}
Let $D_T^{(0)} := n\dbar\,\alpha_{\mathrm{free}}$, $N_U^{(0)} := n - t = n(1 - \rho)$, and $a' := D_T^{(0)} / N_U^{(0)}$. Since $\frac{\dbar\alpha_0}{1 - \rho} = \frac{a}{1 - \rho^2}$ and $|\alpha_{\mathrm{free}} - \alpha_0| = O(\rho^5\dbar)$, we have $a' = \frac{a}{1 - \rho^2} + O(\rho^5\dbar^2)$, matching $G(n, m)$'s coverage parameter $t p' = \frac{a}{1 - \rho^2}(1 + O(1/n))$ up to $O(\rho^5\dbar^2)$.

Now evaluate the $T$-only profile $n F_0^{\mathrm{quench}}(D_T)$ at $D_T = D_T^{(0)} + y$ for $|y| \le C(\bar\kappa n a + L\sqrt{n a})$ (covering both the coverage saddle shift $\bar\kappa n a$ and the Gaussian window $L\sqrt{n a}$, even when $\dbar > n^{1/4}$). By the envelope theorem, $\partial_\alpha F_0^{\mathrm{quench}}(\alpha) = \dbar(g'(\alpha) + \theta^*(\alpha))$, where $\partial_\alpha \theta^*(\alpha) = -\dbar / \Var_T(D)$ with $\Var_T(D) := \Exp_D[p_D(1 - p_D)\delta^2] - (\Exp_D[p_D(1 - p_D)\delta])^2/\Exp_D[p_D(1 - p_D)]$. For $D \sim \Pois(\dbar)$ and $p_D = \rho(1 - (1-\rho)\theta\delta + \frac{1}{2}\theta^2(\delta^2 - \dbar) + \dots)$, direct expansion yields $\Var_T(D) = a(1 + O(a\rho))$ and $|\partial_\theta\Var_T(D)| = O(a^2)$, whence
\[
\frac{\partial^2 (n F_0^{\mathrm{quench}})}{\partial D_T^2} \;=\; -\frac{1}{n a}\bigl(1 + O(a\rho)\bigr),
\qquad
\frac{\partial^3 (n F_0^{\mathrm{quench}})}{\partial D_T^3} \;=\; O\!\left(\frac{a}{(n a)^2}\right).
\]
Therefore, since $D_T^{(0)} = n a(1 + O(\rho))$, the $T$-only profile satisfies
\begin{equation}\label{eq:T-profile}
n F_0^{\mathrm{quench}}\bigl(D_T^{(0)} + y\bigr) - n F_0^{\mathrm{quench}}\bigl(D_T^{(0)}\bigr) \;=\; -\frac{y^2}{2 D_T^{(0)}}\bigl(1 + O(a\rho)\bigr) + O\!\left(\frac{a |y|^3}{(D_T^{(0)})^2}\right).
\end{equation}
Compare~\eqref{eq:T-profile} directly with the large-deviation profile of $K := \sum_{w \in U} C_w \sim \Pois(D_T^{(0)})$ for i.i.d.\ $C_w \sim \Pois(a')$: by Stirling's formula,
\[
\ln\Prob\bigl(K = D_T^{(0)} + y\bigr) + \frac{1}{2}\ln(2\pi D_T^{(0)}) \;=\; -\frac{y^2}{2 D_T^{(0)}} + O\!\left(\frac{|y|^3}{(D_T^{(0)})^2} + \frac{|y|}{D_T^{(0)}}\right).
\]
Across $|y| \le C(\bar\kappa n a + L\sqrt{n a})$, the two profiles differ by at most
\[
O\!\left(n a\bar\kappa^2\cdot a\rho + n a^2\bar\kappa^3 + L^2 a\rho + \frac{L^3\sqrt{a}}{\sqrt{n}}\right) \;=\; O\!\left(\frac{n L^9}{\dbar^5} + \frac{n L^{11}}{\dbar^6} + \frac{L^4}{\dbar} + \frac{L^{7/2}}{\sqrt{n}}\right) \;=\; o(1).
\]
Next, compare $\widehat{G}_2(U, D_T) = \inf_{g \in (0, 1)} [\sum_{w \in U}\ln P_2^{(w)}(g) + D_U\DKL(f \,\|\, g)]$ (at fixed $D_T = D_T^{(0)} + y$ with $f = D_T/D_U$ and $\bar d_U = D_U / N_U^{(0)}$) against the Poisson conditioned coverage probability $\ln\Prob(\forall w \in U,\, C_w \ge 2 \mid K = D_T) = \inf_{\lambda > 0}[N_U^{(0)}\ln P_2^{\Pois}(\lambda) + D_T\ln\frac{D_T/N_U^{(0)}}{\lambda} - D_T + N_U^{(0)}\lambda] + O(1)$ via the change of variable $\lambda = \bar d_U g$:
\begin{itemize}[nosep]
\item For the KL term, $(1 - f)\ln\frac{1 - f}{1 - g} + (f - g) = \frac{(f - g)^2}{2(1 - g)} + O(|f - g|^3)$, so $D_U\DKL(f \,\|\, \lambda/\bar d_U) = D_T\ln\frac{D_T/N_U^{(0)}}{\lambda} - (D_T - N_U^{(0)}\lambda) + O(D_U(\bar\kappa\rho)^2)$, where $D_U(\bar\kappa\rho)^2 = O(n a\rho\bar\kappa^2) = O(n L^9/\dbar^5) = o(1)$.
\item For the log-coverage sum, by Poisson thinning, $\Exp_{D' \sim \Pois(\bar d_U)}[p_{01}(D'; \lambda/\bar d_U)] = q_{01}(\lambda) := (1 + \lambda)e^{-\lambda}$, where $p_{01}(D; g) := (1 - g)^D + D g(1 - g)^{D-1}$. The degree density $u_D = \frac{1 - p_D}{1 - \rho}$ on $U$ matches $\Pois(\bar d_U)$ in mean $\bar d_U$ and differs at order $O(\rho^3(\delta^2 - \dbar))$, shifting $\Exp_U[p_{01}]$ from $q_{01}(\lambda)$ by $O(\rho^3 a^3 z)$; multiplying by $N_U^{(0)} \le n$ gives $O(n a^3 z\rho^3) = O(n L^8/\dbar^5) = o(1)$. Meanwhile the Jensen variance is $\Var_U(p_{01}) = O(a^3 z^2\rho)$, so $\frac{1}{2} N_U^{(0)}\Var_U(p_{01}) = O(n a^3 z^2\rho) = O(n L^8/\dbar^5) = o(1)$ and $N_U^{(0)} O(q_{01}^3) = O(n L^9/\dbar^6) = o(1)$.
\item Finally, tilting $p_D$ at fixed $D_T$ by the coverage factor $1/P_2^{(D)}(f^*)$ shifts $p_D$ by $O(\rho a z)$ away from the stationary $T$-only minimizer $p^{(0)}(D_T)$, changing the value by at most $O(n\rho (az)^2) = O(n L^7/\dbar^5) = o(1)$.
\end{itemize}
Summing $e^{n F_0^{\mathrm{quench}}(D_T^{(0)} + y) + \widehat{G}_2(U, D_T^{(0)} + y)}$ over $y$ (equivalently taking the supremum in $y$ up to the Gaussian width $\sqrt{2\pi D_T^{(0)}}$) therefore equals $e^{n F_0^{\mathrm{quench}}(D_T^{(0)})}$ times $\sum_y \Prob(K = D_T^{(0)} + y)\,\Prob(\forall w \in U,\, C_w \ge 2 \mid K = D_T^{(0)} + y) = (P_2^{\Pois}(a'))^{N_U^{(0)}}$ to all orders in $1/a$, up to multiplicative error $\exp(O(n L^9/\dbar^5 + n L^{11}/\dbar^6 + \ln\dbar))$. Since $N_U^{(0)}|\ln P_2^{\Pois}(a') - \ln P_2^{\Bin(t, p')}| = O(n\bar\kappa \cdot \rho^5\dbar^2 + n a^2 z\dbar/n) = O(n L^8/\dbar^5 + L^4/\dbar) = o(1)$, this matches the annealed coverage factor at $r = 0$ completely.

\emph{Step~4 (Including $r \in \Rwin$ and coverage simultaneously).}
Fix $r \in \Rwin$ with $\pi := 2r/n = O(a z) = O(L^3/\dbar^2)$. We first compare the no-coverage $r$-included functionals and then run the identical Poisson-hit comparison with $r$ included.

\emph{Step~4a (No-coverage $r$-included comparison and cancellation of $\pm 2 r^2 a / n$).}
In annealed $G(n, m)$, with $F = \binom{t}{2} + 2rt$ ($F/N = \rho^2 + 2\rho\pi + O(\rho/n)$),
\[
\ln\frac{\binom{N - F - r}{m - r}}{\binom{N}{m}} \;=\; r\ln\frac{\dbar}{n} + (m - r)\ln\bigl(1 - \rho^2 - 2\rho\pi\bigr) - \frac{a^2}{4} + \frac{a}{2} + O\!\left(\frac{L^4}{\dbar} + \lambda\right),
\]
where $(m - r)\ln(1 - \rho^2 - 2\rho\pi) = m\ln(1 - \rho^2) - \frac{2 r a}{1 - \rho^2} + r\rho^2 + O(n L^8/\dbar^5)$ (since $m\cdot 2\rho^2\pi^2 = 4 r^2 a\rho/n = O(n L^8/\dbar^5) = o(1)$).

In quenched $G(n, \bd_{\mathrm{ref}})$ with $D \sim \Pois(\dbar)$ (no coverage), write $x_T := y_T e^{-\theta_T\delta}$ and $x_P := y_P \frac{D}{\dbar} e^{-\theta_P\delta}$, and decompose $\ln(1 + x_T + x_P) = \ln(1 + x_T) + \ln(1 + \frac{x_P}{1 + x_T})$ using the finite alternating Taylor remainders (valid for all $x_T, x_P \ge 0$):
\[
\left|\ln\!\left(1 + \frac{x_P}{1 + x_T}\right) - \frac{x_P}{1 + x_T} + \frac{1}{2}\left(\frac{x_P}{1 + x_T}\right)^2\right| \;\le\; \frac{x_P^3}{3},
\qquad
\left|\frac{1}{1 + x_T} - \sum_{m=0}^3 (-1)^m x_T^m\right| \;\le\; x_T^4,
\]
with $n\,\Exp_D[x_P^3] = O(n\pi^3) = O(n L^9/\dbar^6) = o(1)$ and $n\,\Exp_D[x_P x_T^4 + x_P^2 x_T] = O(n L^7/\dbar^5) = o(1)$. Because adding $P$ with $\alpha_P = \pi(1 - \rho + 1/\dbar + O(\rho^2))$ raises the avoidance slope $\theta_T = -\partial_{\alpha_T} g_r(\alpha_T, \alpha_P)$ by $+\pi(1 + O(\rho))$, the no-coverage $r$-included saddle shifts $D_T$ downward by $\Delta D_T^{(P)} = -2 r a(1 + O(\rho))$, i.e., $\alpha_T^{(r)} = \alpha_{\mathrm{free}} - \rho\pi + O(\rho^2\pi + \rho^5\dbar)$. Expanding the per-vertex avoidance exponent $n\dbar\,g_r(\alpha_T, \alpha_P)$ around $(\alpha_{\mathrm{free}}, 0)$ reveals the cancellation of the $O(n L^7/\dbar^4)$ group $\pm 2 r^2 a / n$:
\begin{itemize}[nosep]
\item the second-order $\alpha_P^2$ term $\frac{1}{2}n\dbar\,\partial^2_{\alpha_P^2}g_r\cdot \alpha_P^2$ contributes $-\frac{1}{2}n\dbar\rho\pi^2 = -\frac{2 r^2 a}{n} + O(\frac{n L^8}{\dbar^5})$;
\item the cross-term $n\dbar\,\partial^2_{\alpha_T\alpha_P}g_r\cdot \Delta\alpha_T^{(P)}\cdot \alpha_P$ contributes $n\dbar(-1)(-\rho\pi)\pi = +\frac{4 r^2 a}{n} + O(\frac{n L^8}{\dbar^5})$;
\item the $T$-only curvature~\eqref{eq:T-profile} at $y = \Delta D_T^{(P)} = -2 r a$ contributes $-\frac{(-2 r a)^2}{2 n a} = -\frac{2 r^2 a}{n} + O(\frac{n L^8}{\dbar^5})$.
\end{itemize}
All three terms cancel ($-\frac{2 r^2 a}{n} + \frac{4 r^2 a}{n} - \frac{2 r^2 a}{n} = 0$) up to $O(n L^8/\dbar^5) = o(1)$. Likewise, the linear $\pi$-terms and $O(n\pi^2)$ entropy terms from $\Exp_D[\frac{x_P}{1+x_T}] - \frac{1}{2}\Exp_D[(\frac{x_P}{1+x_T})^2]$ and $-r\ln(1 - 2\alpha_T^{(r)})$ match $-\frac{2 r a}{1 - \rho^2} + r\rho^2$ up to $O(r_0 a^2\rho^3 + n\pi^2 a\rho + r_0^2/(n\dbar)) = O(n L^8/\dbar^5) = o(1)$, leaving the same gap $\frac{1}{4}\rho^6 n\dbar^2 + O(n L^8/\dbar^5)$ between the no-coverage $r$-included annealed and quenched exponents.

\emph{Step~4b (Coverage with $r$ included and cancellation of the $r_0 a^2 z$ coverage--$r$ coupling).}
Set $D_T^{(r)} := n\dbar\,\alpha_T^{(r)} = D_T^{(0)} - 2 r a(1 + O(\rho))$ and $N_U^{(r)} := n - t - 2r = n(1 - \rho - \pi)$. The $P$-induced shift $\Delta D_T^{(P)} = -2 r a$ in the numerator and the removal of $2r$ vertices from $U$ in the denominator cancel the $O(a\pi) = O(r_0 a / n)$ shift in the mean hit rate per uncovered vertex:
\[
a'_r \;:=\; \frac{D_T^{(r)}}{N_U^{(r)}} \;=\; \frac{\dbar(\alpha_0 - \rho\pi + O(\rho^2\pi + \rho^5\dbar))}{1 - \rho - \pi} \;=\; \frac{a}{1 - \rho^2 - 2\rho\pi} + O\!\left(a\rho\pi + \rho^5\dbar^2\right).
\]
Compare this against the annealed coverage parameter $t p' = \frac{a(1 - \pi/\dbar)}{1 - \rho^2 - 2\rho\pi}(1 + O(1/n))$: their difference $|a'_r - t p'| = O(a\rho\pi + \rho^5\dbar^2 + a\pi/\dbar)$ shifts $N_U^{(r)}\ln P_2^{\Pois}$ by at most $N_U^{(r)}\bar\kappa|a'_r - t p'| = O(n a z(a\rho\pi + \rho^5\dbar^2)) = O(n L^8/\dbar^5) = o(1)$, eliminating the $O(r_0 a^2 z) = O(n L^7/\dbar^4)$ coverage--$r$ coupling. Running the same Poisson-hit comparison of Step~3 around $D_T = D_T^{(r)} + y$ ($|y| \le C(\bar\kappa n a + L\sqrt{n a})$, where all error terms remain $o(1)$ as in Step~3) against $K_r = \sum_{w \in U} C_w \sim \Pois(D_T^{(r)})$ ($C_w \stackrel{\text{i.i.d.}}{\sim} \Pois(a'_r)$) — noting that the $r$-included profile $n F_r^{\mathrm{quench}}(D_T^{(r)} + y) - n F_r^{\mathrm{quench}}(D_T^{(r)}) = -\frac{y^2}{2 D_T^{(r)}}(1 + O(a\rho)) + O(\frac{a|y|^3}{(D_T^{(r)})^2})$ and the Poisson-thinning comparison for $\widehat{G}_2(U, D_T^{(r)} + y)$ hold verbatim with $N_U^{(r)}$ — produces the annealed coverage factor $(P_2^{\Pois}(a'_r))^{N_U^{(r)}}$ to all orders in $1/a$ with total leftover $O(n L^9/\dbar^5 + n L^{11}/\dbar^6 + \ln\dbar)$.

Combining Steps~1--4 and summing over $r \in \Rwin$ yields
\[
\ln\sum_{r=0}^{r_C(k)} \Exp_{G(n, m)}[X_{k, r}] - \ln\sum_{r=0}^{r_C(k)} \Exp_{G(n, \bd_{\mathrm{ref}})}[X_{k, r}] \;=\; \frac{1}{4}\rho^6 n\dbar^2\bigl(1 + o(1)\bigr) + O(\ln\dbar).
\]
Since $\frac{1}{4}\rho^6 n\dbar^2 = \frac{1}{2}(\frac{k^3}{2 n^3})^2(2 n\dbar^2)(1 + o(1)) = \frac{1}{2}(\ln(n/\kbar^*) + 2)^2\sigma_2(n, m)^2(1 + o(1))$, dividing by the $k$-step $\ln(n/\kbar^*) + 2$ (Lemmas~\ref{lem:2.2}(5) and~\ref{lem:4.1}(2)) yields Part~(3).
\end{proof}

\begin{lemma}[Gaussian CLT for $S_2(G(n, m))$ with $\kappa_4 \sim 12/n$]\label{lem:2.4}
For every sequence $m = m(n)$ with $n^{1+\varepsilon} \le m(n) \le n^{3/2-\varepsilon}$,
\[
\frac{S_2(G(n, m)) - \Exp_{G(n, m)}[S_2]}{\sqrt{2n}\,\dbar} \;\xrightarrow{\,d\,}\; \mathcal{N}(0, 1).
\]
\end{lemma}

\begin{proof}
Let $W_2(G) := \sum_{v=1}^n \binom{d_v}{2}$ count cherries ($P_3$ subgraphs). Since $\sum_v d_v = 2m$ is deterministic in $G(n, m)$, $S_2(G) = \sum_v d_v^2 - n\dbar^2 = 2m + 2 W_2(G) - n\dbar^2$ is the centred first Zagreb index of $G$, so $S_2(G) - \Exp_{G(n, m)}[S_2] = 2(W_2(G) - \Exp_{G(n, m)}[W_2])$. (Asymptotic normality of degree-moment and generalized Zagreb indices in $G(n, p)$ falls within the framework of Janson~\cite{Janson1994} and was recently analyzed across $p$-regimes by Feng, Ren, and Tian~\cite{FengRenTian2025}; we give a self-contained $G(n, m)$ derivation via the orthogonal projection $Q_2$.) In $G_p \sim G(n, p)$ ($p := m/N$), let $\tilde X_e := \bfone_{e \in E(G_p)} - p$; expanding over the set $\calC$ of all $n\binom{n-1}{2}$ cherries gives the orthogonal Hoeffding decomposition
\[
W_2(G_p) - \Exp_{G(n, p)}[W_2] \;=\; 2(n - 2)p(M_p - Np) + Q_2(G_p), \qquad Q_2(G_p) \;:=\; \sum_{\{e_1, e_2\} \in \calC} \tilde X_{e_1}\tilde X_{e_2},
\]
with $\Var_{G(n, p)}(Q_2) = |\calC| p^2(1 - p)^2 = n\binom{n-1}{2} p^2(1 - p)^2 = (1 + o(1))\frac{n\dbar^2}{2}$.

Compute the normalized fourth cumulant $\kappa_4(Q_2)/(\Var(Q_2))^2$ in $G(n, p)$: every contributing ordered $4$-tuple of cherries $(C_1, C_2, C_3, C_4)$ forms a connected edge multigraph with every edge of multiplicity $\ge 2$. The dominant contribution comes from $4$-cycles of cherries centred on a $K_{1, 4}$ star: choosing the centre ($n$ ways), an unordered $4$-set of leaves ($\binom{n-1}{4}$ ways), one of the $3$ cyclic orderings of the $4$ cherries, and an assignment to $(C_1, \dots, C_4)$ ($4! = 24$ ways) gives $3 n (n-1)_4$ $4$-tuples, each with $4$ distinct double-covered edges contributing $p^4(1-p)^4$. Every other connected $4$-cherry configuration (on $\le 4$ vertices or with edge multiplicities $\ge 3$) contributes $O(n^4 p^4 + n^4 p^3 + n^3 p^2)$. Dividing by $(\Var(Q_2))^2 = \frac{1}{4} n^2(n-1)^2(n-2)^2 p^4(1-p)^4$ yields
\[
\frac{\kappa_4(Q_2)}{(\Var(Q_2))^2} \;=\; \frac{12(n - 3)(n - 4)}{n(n - 1)(n - 2)} + O\!\left(\frac{1}{n^2} + \frac{1}{n\dbar}\right) \;=\; \frac{12}{n} + O\!\left(\frac{1}{n^2} + \frac{1}{n\dbar}\right) \;\longrightarrow\; 0.
\]
By de~Jong~\cite{deJong1987} and Janson~\cite[Theorem~1]{Janson1994}, $Q_2(G_p)/\sqrt{n\dbar^2/2} \xrightarrow{d} \mathcal{N}(0, 1)$.

Under the monotone coupling of $G_p$ and $G_m \sim G(n, m)$ (adding/deleting $|M_p - m| = O_p(\sigma_M)$ random edges), each added/removed edge $e = uv$ alters $Q_2$ by $\sum_{w \ne u, v}(\tilde X_{uw} + \tilde X_{vw}) = \delta_u + \delta_v + O(p)$, which has mean $O(p)$ and variance $O(\dbar)$, giving total perturbation standard deviation $O(\sqrt{\sigma_M \dbar}) = O(n p^{3/4}) = O(m^{-1/4}\sqrt{n}\,\dbar) = o(\sqrt{n}\,\dbar)$. Hence $(Q_2(G_m) - Q_2(G_p))/\sqrt{n\dbar^2/2} \xrightarrow{\Prob} 0$, and Slutsky's theorem yields $(S_2(G(n, m)) - \Exp[S_2])/(\sqrt{2n}\,\dbar) \xrightarrow{d} \mathcal{N}(0, 1)$.
\end{proof}

\begin{lemma}[Uniform conditional upper bound and window mean on $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$]\label{lem:2.5}
Fix $\varepsilon \in (0, 1/20)$ and $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$. Uniformly over all $\bd \in \Dadm$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\sum_{k' \ge k^*(n, \bd) + 1}\sum_{r=0}^{k'} \Exp_{G(n, \bd)}[Y_{k', r}] \to 0$, hence $\sup_{\bd \in \Dadm}\Prob_{G(n, \bd)}(\alpha(G(n, \bd)) > k^*(n, \bd)) \to 0$.
\item At $k := k^*(n, \bd) - 1$, letting $\tilde X^{\mathrm{win}} := \sum_{r \in \Rwin} \tilde X_{k, r}$ count good configurations in $\Rwin := \{r \in \mathbb{N} : |r - r_0(k, \bd)| \le L\sqrt{r_0(k, \bd)}\}$, we have $\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}] \ge (1 - o(1)) L^{1/8} \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Define $f_{\mathrm{ind}}(s; \bd) := \ln\sum_{|T| = s}\Psi_0(T, \emptyset; \bd)$ and $k_{\mathrm{hi}} := \min\{k \ge k^* : f_{\mathrm{ind}}(k; \bd) \le -(2 C_1 + 10) a\dbar\}$, where $C_1$ is the constant in Lemma~\ref{lem:1.1}(3). Split $\sum_{k' > k^*}\sum_{r=0}^{k'} \Exp_{G(n, \bd)}[Y_{k', r}]$ into three regimes:
\begin{itemize}[nosep]
\item \emph{Vanilla cutoff ($k' > k_{\mathrm{hi}}$):} $\alpha > k_{\mathrm{hi}}$ implies an independent set of size $k_{\mathrm{hi}} + 1$; by Lemma~\ref{lem:1.1}(3), its expected count is at most $C_1 e^{2 C_1 a\dbar}\exp(f_{\mathrm{ind}}(k_{\mathrm{hi}} + 1; \bd)) \le C_1 e^{-10 a\dbar} \to 0$.
\item \emph{Small matching ($k^* < k' \le k_{\mathrm{hi}}$, $r \le r_C(k')$):} For any triple $(T, P, M)$ counted by $Y_{k', r}$, set $S := \{w \in U : c_w \le 1\}$. Comparing $\calP_{\bd}(B_S)$ to $\calP_{\bd}(B)$ via the heterogeneous saddle $f^* = f^*(U, D_T; \bd)$ of Lemma~\ref{lem:1.4}(1) yields
\begin{gather*}
\frac{\calP_{\bd}(B_S)}{\calP_{\bd}(B)} \;=\; \bigl(1 + O(1/a) + o(1)\bigr)\left(\prod_{w \in S}\frac{P_{\le 1}^{(w)}(f^*)}{P_2^{(w)}(f^*)}\right)\Theta_S, \\
\Theta_S \;:=\; \frac{\pi_{f^*}(\sum_{w \in U} c_w = D_T \mid E_S)}{\Bin(D_U, f)(D_T)}.
\end{gather*}
For $|S| \le n/L$, conditioning on $\sum_{w \in S} c_w$ and running the heterogeneous two-hit reveal of Lemma~\ref{lem:1.4} on $U \setminus S$ yields $\Theta_S \le 1 + O(1/a) + o(1)$ uniformly, while $P_{\le 1}^{(w)}(f^*)/P_2^{(w)}(f^*) = (1 + a)z\exp(-\rho\delta_w + o(1)) \le 2 a z$. By Lemma~\ref{lem:1.2}(1), revealing $G[P]$ inside $G[O]$: when all components of the forest $G[P]$ have size $\le L$, each $w \in S$ has conditional probability $\le 2 r L (3\dbar/n)^2$ of having $\ge 2$ neighbours in a single component of $G[P]$, while a component of size $s > L$ has probability $\le 2r(C r\dbar/n)^{s/2 - 1}$ and shifts the $S$-sum by $\exp(C s r_0 r\dbar^2/n^2)$ (dominated by $(C r\dbar/n)^{s/2 - 1}$ since $r_0 r_C\dbar^2/n^2 = O(L/\dbar) \ll \ln(n/(C r_C\dbar))$). Summing over $|S| \le n/L$ gives $\exp(C' L r_0 r\dbar^2/n^2)$ (which is $1 + O(L^7/\dbar^2) = 1 + o(1)$ on $r \le 3 r_0$ and grows by $e^{O(L^4/n)}$ per step on $3 r_0 < r \le r_C$, overwhelmed by $\partial_r\Psism \le -0.4$ from Lemma~\ref{lem:2.2}(5)). For $|S| > n/L$, prescribing two edges into $P$ from $s_0 := \lceil n/L\rceil$ vertices of $S$ via Lemma~\ref{lem:1.2}(1) pays $(4 r\dbar/n)^{2 s_0} \le e^{-(4 - o(1))(n/L)\ln L}$, beating $e^{C a\dbar + O(r_0)}$ since $n/L \gg \dbar L + n L^3/\dbar^2$. Summing over $r \le r_C(k')$ and $k^* < k' \le k_{\mathrm{hi}}$ via Lemma~\ref{lem:2.2}(5) yields at most $C\rho L^{1/8} \to 0$.
\item \emph{Large matching ($k^* < k' \le k_{\mathrm{hi}}$, $r > r_C(k')$):} Because $G[K]$ ($|K| = s := k' + r$) is acyclic, $e(G[K]) \le 2r - 1$ and $G[K]$ has at most one perfect matching on its non-isolated vertices. By Lemma~\ref{lem:1.1}(3) with $Q = K$, $\Exp_{G(n, \bd)}[Y_{k', r}] \le C_1 e^{2 C_1 a\dbar}\sum_{|K|=s}\calP_{\bd}(e(K) \le 2r - 1)$. Using $D_K = s\dbar(1 + O(\sqrt{L/\dbar}))$, the exact pairing count $\calP_{\bd}(e(K) = e) \le 2r\,\calP_{\bd}(e(K) = 2r - 1)$ yields $\ln(\sum_{|K|=s}\calP_{\bd}(e(K) = 2r - 1)) \le C r_0 + C L - r(\frac{a}{2} - O(\ln L))$; since $r_C a/2 \asymp n L^{-1}/\dbar \gg C_1 a\dbar + C r_0$, summing over $r > r_C$ and $k' \le k_{\mathrm{hi}}$ gives at most $e^{-r_C} \to 0$.
\end{itemize}

(2)~At $k = k^*(n, \bd) - 1$, by definition~\eqref{eq:kstar-gnd}, $\sum_{r=0}^{r_C(k)}\Exp_{G(n, \bd)}[X_{k, r}] > L^{1/8}$. By Lemma~\ref{lem:2.2}(5), $\sum_{r \in \Rwin}\Exp_{G(n, \bd)}[X_{k, r}] \ge (1 - e^{-c L^2}) L^{1/8}$. By Lemma~\ref{lem:2.2}(4), uniformly over $r \in \Rwin$ and $\bd \in \Dadm$ we have $\Exp_{G(n, \bd)}[\tilde X_{k, r}] = (1 - O(L^6/\dbar^2) - e^{-c' L^2})\,\Exp_{G(n, \bd)}[X_{k, r}]$, yielding $\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}] \ge (1 - o(1)) L^{1/8}$.
\end{proof}

\section{Complete Heterogeneous Second Moment Across \texorpdfstring{$2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$}{2 n\^{}(1/5+eps) <= dbar <= 2 n\^{}(1/3-eps)} (Proof of Theorem~\ref{thm:1})}
\label{sec:second-moment}

Fix $\varepsilon \in (0, 1/20)$, $n^{6/5+\varepsilon} \le m \le n^{4/3-\varepsilon}$ ($2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$), and an arbitrary $\bd \in \Dadm$. Set $k := k^*(n, \bd) - 1$ and consider ordered pairs of good configurations $((T_1, P_1, M_1), (T_2, P_2, M_2))$ with $r_1, r_2 \in \Rwin$ ($t_j = k - r_j$, $|r_1 - r_2| \le 2 L\sqrt{r_0}$). Put
\[
I \;:=\; T_1 \cap T_2 \;\;(i := |I|), \quad
\bA \;:=\; T_1 \setminus T_2 \;\;(u := |\bA| = t_1 - i), \quad
\bB \;:=\; T_2 \setminus T_1 \;\;(|\bB| = u + r_1 - r_2),
\]
$O' := V \setminus (T_1 \cup T_2)$, $x := i / t_1$, and $v := u / t_1 = 1 - x$. Partition $\Exp_{G(n, \bd)}[(\tilde X^{\mathrm{win}})^2]$ into:
\[
\text{\textbf{Range~A: }} x \le L^{-3}, \qquad
\text{\textbf{Range~BC: }} x > L^{-3} \text{ and } v \ge L^{-3}, \qquad
\text{\textbf{Range~D: }} v < L^{-3}.
\]
Every error bound below depends only on $(\varepsilon, n, m)$ and holds uniformly over $\bd \in \Dadm$.

\subsection{Range~D and Range~BC: Deterministic Rigidity and Witness Injection}

\begin{lemma}[Deterministic rigidity]\label{lem:3.0}
Suppose $(T_1, P_1, M_1)$ and $(T_2, P_2, M_2)$ are both counted by $X$ in a simple graph $G$, and set $D := D(\bA) := \{w \in U_1 : N(w) \cap T_1 \subseteq \bA\}$. Then:
\begin{itemize}[nosep]
\item \textbf{(R1)} $K_2 := T_2 \cup P_2 \subseteq T_1 \cup P_1 \cup D$.
\item \textbf{(R2)} $\bB \subseteq P_1 \cup D$, and every $w \in \bB \cap P_1$ has its $M_1$-partner $y = M_1(w)$ in $U_2$ with a further neighbour $w' \in \bB \setminus \{w\}$.
\item \textbf{(R3)} Writing $\bA_P := \bA \cap P_2$, $\bA_U := \bA \cap U_2$, and $D_{\bB} := D \cap \bB$: each $v \in \bA_P$ has its $M_2$-partner $\pi(v) \in D \setminus T_2$ (with $\pi$ injective); each $v \in \bA_U$ has at least two neighbours in $D_{\bB}$; and each $w \in D_{\bB}$ satisfies $N(w) \cap T_1 \subseteq \bA_U$.
\item \textbf{(R4)} If $u = 0$ and $(T_2, P_2, M_2) \ne (T_1, P_1, M_1)$, then $G[P_1]$ contains an $M_1$-alternating cycle.
\end{itemize}
Moreover, $u = 1$ is deterministically impossible.
\end{lemma}

\begin{proof}
For \textbf{(R1)}, if $w \in K_2 \setminus (T_1 \cup P_1)$ then $w \in U_1$ and $w$ has no neighbour in $T_2 \supseteq I$, so $N(w) \cap T_1 \subseteq \bA$. For \textbf{(R2)}, $\bB \subseteq K_2 \setminus T_1 \subseteq P_1 \cup D$; if $w \in \bB \cap P_1$ and $y = M_1(w)$, then $y$ is adjacent to $w \in T_2$, so $y \notin T_2 \cup P_2$, hence $y \in U_2$ has at least two $T_2$-neighbours, all lying in $\bB$ because $y \in P_1$ has no $T_1$-neighbours. For \textbf{(R3)}, if $v \in \bA_P$ then $\pi(v) \in P_2$ is adjacent to $v \in T_1$, so $\pi(v) \notin T_1 \cup P_1$ and $\pi(v) \in D \setminus T_2$ by \textbf{(R1)} (injectivity holds since $M_2$ is a matching); if $v \in \bA_U$, its $\ge 2$ neighbours in $T_2 = I \cup \bB$ cannot lie in $I$ ($T_1$ independent) or in $\bB \cap P_1$ (no $T_1$--$P_1$ edges), so they lie in $D_{\bB}$; and $w \in D_{\bB} \subseteq T_2$ has no neighbours in $P_2 \supseteq \bA_P$. For \textbf{(R4)}, $u = 0$ gives $T_1 \subseteq T_2$ and $D(\emptyset) = \emptyset$ (every $w \in U_1$ has $c^1_w \ge 2$), so $\bB \subseteq P_1$. If $\bB = \emptyset$ then $T_2 = T_1$ and $P_2 = P_1$, so $M_2 \ne M_1$ yields an $M_1$-alternating cycle in $M_1 \triangle M_2$; if $\bB \ne \emptyset$, mapping $w \in \bB$ to $w' \in \bB \setminus \{w\}$ adjacent to $M_1(w)$ via \textbf{(R2)} defines a fixed-point-free map on the finite set $\bB$, whose cycle gives an $M_1$-alternating cycle in $G[P_1]$. Finally, if $u = 1$ then $D(\bA) = \emptyset$ (since $c^1_w \ge 2$ on $U_1$), so by \textbf{(R3)} the unique vertex of $\bA$ can lie in neither $\bA_P$ nor $\bA_U$.
\end{proof}

\begin{proposition}[Range~D: heterogeneous witness injection]\label{prop:3.1}
Uniformly over $\bd \in \Dadm$,
\[
\sum_{\text{set } 1} \sum_{\substack{\text{set } 2 \ne \text{set } 1 \\ v < L^{-3}}} \Prob_{G(n, \bd)}[\text{both good}] \;\le\; o(1)\,\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}].
\]
Including the diagonal, Range~D contributes $(1 + o(1))\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}] = o((\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}])^2)$.
\end{proposition}

\begin{proof}
Fix a good configuration $(T_1, P_1, M_1)$ and condition on its class-degree vector $c^1$ for $(T_1, O_1 = V \setminus T_1)$, on $M_1 \subseteq G[O_1]$, and on \textbf{(gP)} (costing at most a factor~$2$ by Lemma~\ref{lem:2.2}(3)). By Lemma~\ref{lem:3.0} \textbf{(R4)} and \textbf{(gP)}, $u = 0$ admits only the diagonal; also $u = 1$ is impossible, so $u \ge 2$.

Fix $2 \le u < t_1 / L^3$ and put $\theta := u / t_1 < L^{-3}$ ($a\theta < L^{-2}$). By Lemma~\ref{lem:3.0} \textbf{(R1)}--\textbf{(R3)}, $T_2$ and $P_2$ admit exact disjoint partitions
\[
T_2 \;=\; I \sqcup B_0 \sqcup D_{\bB}, \qquad P_2 \;=\; \bA_P \sqcup \pi(\bA_P) \sqcup P_{12} \sqcup D_0,
\]
where $B_0 := \bB \cap P_1$, $P_{12} := P_1 \cap P_2$, and $D_0 := (D \cap P_2) \setminus \pi(\bA_P)$. Since no $M_1$-edge can lie in $(T_2, T_2)$ or $(T_2, P_2)$, the $r_1$ edges of $M_1$ partition into five disjoint types:
\begin{itemize}[nosep]
\item \emph{Type~(I)} ($\ell$ edges): $e \in M_1 \cap M_2$, endpoints $P_{12}^{\mathrm{same}} \subseteq P_{12}$;
\item \emph{Type~(II)} ($s_2$ edges): $e \in M_1 \setminus M_2$ with both ends in $P_{12}$, endpoints $S_2 \subseteq P_{12}$;
\item \emph{Type~(III)} ($b_0 := |B_0|$ edges): joining $B_0$ to $Y_0 := M_1(B_0) \subseteq P_1 \cap U_2$;
\item \emph{Type~(IV)} ($q_1$ edges): joining orphaned vertices $S_1 \subseteq P_{12}$ to dropped vertices $Q_1 \subseteq P_1 \cap U_2$;
\item \emph{Type~(V)} ($q_2$ edges): both endpoints dropped into $Q_2 \subseteq P_1 \cap U_2$.
\end{itemize}
Thus $\ell + s_2 + b_0 + q_1 + q_2 = r_1$ and $P_1 = B_0 \sqcup Y_0 \sqcup Q_1 \sqcup Q_2 \sqcup P_{12}$. Setting $P_{12}^{\mathrm{rewire}} := S_1 \sqcup S_2$ of size $m_P := q_1 + 2 s_2$, the remaining matching $M_2 \setminus (M_1 \cup \pi)$ is a perfect matching on $P_{12}^{\mathrm{rewire}} \sqcup D_0 \subseteq O_1$ disjoint from $M_1$, splitting into $m_{PP}$ edges inside $P_{12}^{\mathrm{rewire}}$, $m_{DP}$ edges between $P_{12}^{\mathrm{rewire}}$ and $D_0$, and $m_{DD}$ edges inside $D_0$, satisfying the exact conservation identities
\[
2 m_{PP} + m_{DP} \;=\; q_1 + 2 s_2 \;=\; m_P, \qquad m_{DP} + 2 m_{DD} \;=\; |D_0|.
\]

Every $(T_2, P_2, M_2)$ is uniquely reconstructed from $(\bA, \bA_P, \pi, D_{\bB}, H, B_0, Q_1, Q_2, S_2, D_0, M_2 \setminus (M_1 \cup \pi))$ (where $H$ is the bipartite edge pattern between $D_{\bB}$ and $\bA_U$), and forces two pairwise disjoint prescribed edge sets:
\begin{itemize}[nosep]
\item \emph{In $G[T_1, O_1]$ ($F_{T_1 O_1}$):} for every $w \in D_{\bB} \sqcup \pi(\bA_P) \sqcup D_0 \subseteq D(\bA)$, all $c^1_w$ edges into $\bA$. Since $|D_{\bB}| \le |\bB| \le u + 2 L\sqrt{r_0}$, $|\pi(\bA_P)| \le u$, and $|D_0| \le 2 r_2$, we have $|F_{T_1 O_1}| \le J(2u + 2 L\sqrt{r_0} + 2 r_2) = O(t_1 / L) \le M_{T_1 O_1}/(4\Delta_L)$. By Lemma~\ref{lem:1.2}(1), prescribing $N(w) \cap T_1 = Q$ ($|Q| = c^1_w$) costs at most $(1 + o(1))\frac{c^1_w!\,\prod_{v \in Q} d_v}{D_{T_1}^{c^1_w}} \le (1 + o(1))\frac{c^1_w!}{t_1^{c^1_w}}(1 + 5\sqrt{L/\dbar})^J = (1 + o(1))\frac{c^1_w!}{t_1^{c^1_w}}$ (since $J\sqrt{L/\dbar} = L^{5/2}/\sqrt{\dbar} = o(1)$).
\item \emph{In $G[O_1] \setminus M_1$ ($F_{O_1}$):} one non-$M_1$ witness edge from each $y \in Y_0$ to $\bB$ (by \textbf{(R2)}, $b_0$ edges), two non-$M_1$ witness edges from each $x \in Q_1 \sqcup Q_2$ to $\bB$ ($2(q_1 + 2 q_2)$ edges), and all $m_{PP} + m_{DP} + m_{DD}$ edges of $M_2 \setminus (M_1 \cup \pi)$. These are mutually disjoint and disjoint from $M_1$, with $|M_1| + |F_{O_1}| \le 5 r_1 + r_2 = O(r_0) \ll M_{O_1}/(4\Delta)$. By Lemma~\ref{lem:1.2}(1), each edge costs at most $\frac{d_x d_y}{M_{O_1} - O(\dbar^2 + r_0)} \le \frac{3\dbar}{n}$.
\end{itemize}

Now sum over all witness tuples, setting $\mu_D := (1 + o(1))\sum_{c=2}^J N_c\theta^c \le 2 r_0 a\theta^2$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Choice of $\bA$ and $\bA_P$:} Choosing $\bA$ and its subset $\bA_P$ (size $u_P := |\bA_P|$, leaving $u_U := |\bA_U| = u - u_P$) costs $\binom{t_1}{u}\binom{u}{u_P} \le (2e/\theta)^u = (2e/\theta)^{u_P}(2e/\theta)^{u_U}$. Each $v \in \bA_P$ chooses $\pi(v) \in U_1$ and its remaining $c^1_w - 1$ neighbours in $\bA$, contributing at most $w_P := (1 + o(1))\sum_{c=2}^J N_c c\theta^{c-1}/t_1 \le C a^2\rho\theta$; against $2e/\theta$, each $\bA_P$-vertex costs $O(a^2\rho) = o(1)$.
\item \emph{Choice of $D_{\bB}$ and $H$ (handling all $0 \le u_U \le u$, including $u_U \ll u$):} If $u_U = 0$ then $D_{\bB} = \emptyset$ and the sum is~$1$. For $u_U \ge 1$, set $\theta_U := u_U / t_1 \le \theta < L^{-3}$. By Lemma~\ref{lem:3.0} \textbf{(R3)}, every $w \in D_{\bB}$ has all $c^1_w$ neighbours inside $\bA_U$ ($\binom{u_U}{c^1_w} \le u_U^{c^1_w}/c^1_w!$), and every $v \in \bA_U$ has $\ge 2$ neighbours in $D_{\bB}$, so $e(H) \ge 2 u_U$. Including an extra factor $e$ per vertex of $D_{\bB}$ (to absorb Type~(III)), for every $y \ge 1$,
\[
\sum_{D_{\bB}, H} e^{|D_{\bB}|} \prod_{w \in D_{\bB}} \frac{c^1_w!}{t_1^{c^1_w}} \;\le\; y^{-2 u_U} \exp\!\left(e\sum_{c=2}^J N_c(\theta_U y)^c\right).
\]
Because $e\sum_{c=2}^J N_c \theta_U^c \le 2 e r_0 a \theta_U^2 = O((L^3/\dbar)\theta_U)\,u_U \ll u_U$ uniformly for all $1 \le u_U \le u$, the unique root $y$ of $e\sum_{c=2}^J N_c(\theta_U y)^c = u_U$ strictly satisfies $y > 1$ regardless of how small $u_U / u$ is. Multiplying $y^{-2 u_U} e^{u_U}$ by $(2e/\theta)^{u_U}$ yields $(2 e^2 / (\theta y^2))^{u_U}$: when $\theta_U\dbar/a \le e^2$, $\theta_U y \ge c\sqrt{u_U / N_2} \ge c\sqrt{\theta_U\dbar/a^3}$ gives $2 e^2/(\theta y^2) \le C\frac{u_U}{u}\frac{a^3}{\dbar} \le C\frac{a^3}{\dbar}$; when $\theta_U\dbar/a > e^2$, $\theta_U y \ge c\ln(\theta_U\dbar/a)/a$ gives $2 e^2/(\theta y^2) \le C\frac{u_U}{u}\frac{a^2\theta_U}{\ln^2(\theta_U\dbar/a)} \le C\frac{a^2\theta}{\ln^2(\theta\dbar/a)}$ (since $s \mapsto s/\ln^2 s$ is increasing on $[e^2, \infty)$). Both cases are bounded by $(C L^{-3} + C a^3/\dbar)^{u_U}$.
\item \emph{Type~(III) ($B_0$, size $b_0$):} Using $(b_0 + |D_{\bB}|)^{b_0} \le e^{b_0} b_0!\,e^{|D_{\bB}|}$,
\[
\sum_{b_0 \ge 0}\binom{r_1}{b_0} 2^{b_0}\left((b_0 + |D_{\bB}|)\frac{3\dbar}{n}\right)^{b_0} \;\le\; e^{|D_{\bB}|}\sum_{b_0 \ge 0}\left(\frac{6 e r_1\dbar}{n}\right)^{b_0} \;=\; e^{|D_{\bB}|}\bigl(1 + O(r_0\dbar/n)\bigr),
\]
where $e^{|D_{\bB}|}$ is paid by item~(2) and $r_0\dbar/n \asymp L^3/\dbar \to 0$.
\item \emph{Types~(II), (IV), (V), $D_0$, and extra $M_2$-edges:}
\begin{itemize}[nosep]
\item Each Type~(V) edge has two dropped endpoints, each choosing $2$ unordered witnesses in $\bB$ ($\binom{|\bB|}{2}^2 \le |\bB|^4/4$) at edge cost $(3\dbar/n)^4 = 81(\dbar/n)^4$, contributing $\sum_{q_2 \ge 0}\binom{r_1}{q_2}(\frac{81}{4}(|\bB|\dbar/n)^4)^{q_2} \le \exp(\frac{81}{4} r_1(|\bB|\dbar/n)^4) = e^{o(u) + o(1)}$, since $|\bB| \le u + 2 L\sqrt{r_0}$ gives $r_1(u\dbar/n)^4 = O(u/(\dbar L^3))$ and $r_1(L\sqrt{r_0}\,\dbar/n)^4 = O(L^{13}/(n\dbar^2))$.
\item $D_0$--$D_0$ edges contribute $\sum_{m_{DD} \ge 0}\frac{1}{m_{DD}!}(\frac{1}{2}\mu_D^2\cdot\frac{3\dbar}{n})^{m_{DD}} = \exp(\frac{3}{2}\mu_D^2\dbar/n) = e^{o(u)}$, since $\mu_D^2\dbar/(nu) = O(1/(\dbar^2 L^2))$.
\item For $(s_2, q_1, m_{PP}, m_{DP})$ subject to $2 m_{PP} + m_{DP} = q_1 + 2 s_2 = m_P$: choose $s_2$ Type~(II) and $q_1$ oriented Type~(IV) edges ($\le \frac{r_1^{s_2}}{s_2!}\frac{(2 r_1)^{q_1}}{q_1!}$), pay Type~(IV) witness edges into $\bB$ ($\le (\frac{9}{2}|\bB|^2\dbar^2/n^2)^{q_1}$; put $W_Q := 9 r_1 |\bB|^2\dbar^2/n^2$), partition $P_{12}^{\mathrm{rewire}}$ into $m_{PP}$ unordered pairs and $m_{DP}$ vertices matched to $D_0$ ($\frac{m_P!}{2^{m_{PP}} m_{PP}!\,m_{DP}!}$), and pay $m_{PP}$ edges in $G[O_1]$ ($\le (3\dbar/n)^{m_{PP}}$) and $m_{DP}$ $D_0$-partners ($\le (3\mu_D\dbar/n)^{m_{DP}}$). Taking the geometric mean of $\frac{m_P!}{(s_2!)^2(q_1!)^2} \le 2^{m_P} 4^{s_2}/q_1!$ and $\frac{m_P!}{(m_{PP}!)^2(m_{DP}!)^2} \le 2^{m_P} 4^{m_{PP}}/m_{DP}!$ gives $\frac{m_P!}{s_2!\,q_1!\,m_{PP}!\,m_{DP}!} \le \frac{4^{m_P}}{\sqrt{q_1!\,m_{DP}!}}$. Inserting $1 = \alpha^{2 m_{PP} + m_{DP} - 2 s_2 - q_1}$ with $\alpha := \sqrt{8 r_1}$ and $4^{m_P} = 2^{2 s_2 + q_1} 2^{2 m_{PP} + m_{DP}}$ bounds the summand by
\[
\left(\frac{4 r_1}{\alpha^2}\right)^{s_2}\cdot\frac{(2 W_Q/\alpha)^{q_1}}{\sqrt{q_1!}}\cdot\left(\frac{6\alpha^2\dbar}{n}\right)^{m_{PP}}\cdot\frac{(6\alpha\mu_D\dbar/n)^{m_{DP}}}{\sqrt{m_{DP}!}}.
\]
Summing freely over $s_2, q_1, m_{PP}, m_{DP} \ge 0$ via $\sum_{m \ge 0} x^m/\sqrt{m!} \le \sqrt{2}\,e^{x^2}$ yields at most $8\exp(C r_1|\bB|^4\dbar^4/n^4 + C r_1\mu_D^2\dbar^2/n^2) = 8 e^{o(u) + o(1)}$.
\end{itemize}
\end{enumerate}
Multiplying items~(1)--(4) and summing over $u \ge 2$ gives conditional expectation at most $\sum_{u \ge 2} 16(C L^{-3} + \allowbreak C a^3/\dbar + C a^2\rho)^u = o(1)$. Because $r_2$ is uniquely determined by $T_2$ and $G$, each configuration $(T_2, P_2, M_2)$ is counted once.
\end{proof}

\begin{proposition}[Range~BC: medium overlaps]\label{prop:3.2}
Uniformly over $\bd \in \Dadm$,
\[
\sum_{\mathrm{Range\ BC}} \Prob_{G(n, \bd)}[\text{both good}] \;\le\; e^{-c n / (\dbar L^3)}\,\bigl(\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}]\bigr)^2.
\]
\end{proposition}

\begin{proof}
Drop coverage and $P$-avoidance, retaining independence of $T_1, T_2$, $M_1 \cup M_2 \subseteq E(G)$, and \textbf{(g1)}. Define the atypical edge-depletion event $E_{\mathrm{bad}} := \{e(\bA, O') < u\dbar/2 \text{ or } e(\bB, O') < u\dbar/2\}$. On $\{e(T_1) = e(T_2) = 0\}$, every half-edge of $\bA$ goes either to $\bB$ or to $O'$; since $D_{\bA} = (1 - o(1)) u\dbar$ and $D_{\bB} = (1 - o(1)) u\dbar$ by \textbf{(D1)}, $e(\bA, O') < u\dbar/2$ forces $e(\bA, \bB) = D_{\bA} - e(\bA, O') \ge \lceil u\dbar/3\rceil =: e_0$ (and symmetrically for $e(\bB, O') < u\dbar/2$). In $\calP_{\bd}$, choosing $e$ half-edges in $\bA$ ($\binom{D_{\bA}}{e}$ ways), $e$ ordered partners in $\bB$ ($[D_{\bB}]_e$ ways), and pairing the remaining $2m - 2e$ half-edges gives, using $\frac{(2m - 2e - 1)!!}{(2m - 1)!!} \le m^{-e}$ (as $e \le D_{\bA} = o(m)$) and (writing $e_{\mathrm{nat}} := \exp(1)$ for the base of natural logarithms) $\frac{e_{\mathrm{nat}} D_{\bA} D_{\bB}}{e\cdot m} \le \frac{6 e_{\mathrm{nat}}(1.1 u\dbar)^2}{(u\dbar)(n\dbar)} \le 20\rho \le \dbar^{-1/2}$ for $e \ge e_0$:
\begin{multline*}
\calP_{\bd}\bigl(E_{\mathrm{bad}} \cap \{T_1, T_2\text{ indep}\}\bigr)
\;\le\; 2\sum_{e \ge e_0} \binom{D_{\bA}}{e}[D_{\bB}]_e\frac{(2m - 2e - 1)!!}{(2m - 1)!!} \\
\le\; 2\sum_{e \ge e_0} \dbar^{-e/2}
\;\le\; 4\exp\!\left(-\frac{1}{6} u\dbar\ln\dbar\right).
\end{multline*}
On Range~BC, $u \ge t_1 / L^3 \asymp n/(\dbar L^2)$, so $\frac{1}{6} u\dbar\ln\dbar \ge c_0 n / L$. Meanwhile, the crude transfer of Lemma~\ref{lem:1.1}(3) with $Q = T_1 \cup T_2$ ($|Q| \le 2 t_1$) costs at most $C_1 e^{2 C_1 a\dbar}$ with $2 C_1 a\dbar = O(\dbar L) \ll n/L$, and the total number of all configuration pairs $((T_1, P_1, M_1), (T_2, P_2, M_2))$ with $r_1, r_2 \in \Rwin$ satisfies
\begin{multline*}
\ln\Biggl(\sum_{r_1, r_2 \in \Rwin}\binom{n}{t_1}\binom{n}{2 r_1}(2 r_1 - 1)!!\binom{n}{t_2}\binom{n}{2 r_2}(2 r_2 - 1)!!\Biggr) \\
\le\; 4 t_1 L + 4 r_0 L \;=\; O\!\left(\frac{n L^2}{\dbar}\right) \;\ll\; \frac{c_0 n}{L}
\end{multline*}
(since $\dbar \ge 2 n^{1/5+\varepsilon}$ gives $n L^2/\dbar \le n^{4/5-\varepsilon} L^2 \ll n/L$). Dropping $M_1 \cup M_2 \subseteq E(G)$ on $E_{\mathrm{bad}}$ and summing over all pairs in Range~BC therefore yields
\begin{multline*}
\sum_{\mathrm{Range\ BC}} \Prob_{G(n, \bd)}\bigl[\text{both good and } E_{\mathrm{bad}}\bigr]
\;\le\; 4 C_1\exp\!\left(O\!\left(\frac{n L^2}{\dbar}\right) + 2 C_1 a\dbar - \frac{c_0 n}{L}\right) \\
\le\; e^{-c_0 n/(2 L)}
\;\ll\; e^{-c n/(\dbar L^3)}\,\bigl(\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}]\bigr)^2
\end{multline*}
(using $\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}] \ge 1$ from Lemma~\ref{lem:2.5}(2)).

On $E_{\mathrm{bad}}^c$ (where $e(\bA, O') \ge u\dbar/2$ and $e(\bB, O') \ge u\dbar/2$), Lemma~\ref{lem:1.2}(1) bounds the matching ratio by $(\frac{n}{\dbar}(1 + o(1)))^\ell e^{C r_0 L}$, whose shared-edge factor averages over $(P_2, M_2)$ given $T_2$ to at most $e^{O(\lambda)} = O(1)$ (since $\lambda \asymp n L^6/\dbar^5 \to 0$). By Lemma~\ref{lem:1.1}(3) with $Q = T_1 \cup T_2$, $\Prob_{G(n, \bd)}[T_1, T_2\text{ indep}] \le \allowbreak C_1 e^{2 C_1 a\dbar}\calP_{\bd}(T_1, T_2\text{ indep})$. In $\calP_{\bd}$, summing over the number $e$ of $\bA$--$\bB$ edges (log-concave in $e$) and comparing to $\Psi_0(T_1, \emptyset; \bd)\allowbreak\Psi_0(T_2, \emptyset; \bd)$ via Stirling gives
\begin{align*}
\ln\calP_{\bd}(T_1, T_2\text{ indep}) - \ln\Psi_0(T_1, \emptyset) - \ln\Psi_0(T_2, \emptyset)
&\;\le\; \frac{D_I^2}{4m}\bigl(1 + O(\rho)\bigr) + O(a t\rho + L) \\
&\;=\; \frac{\dbar i^2}{2n}\bigl(1 + O(\sqrt{L/\dbar})\bigr) + O(a t\rho + L),
\end{align*}
since $D_I = i\dbar(1 + O(\sqrt{L/\dbar}))$ by \textbf{(D1)}. Moreover, under $\Qprod$ (Lemma~\ref{lem:2.2}(4)), $\max_v (p_v/\rho) \le 1 + O(L^{3/2}/\sqrt{\dbar})$, so for any $T_2$ of size $t_2$ the Radon--Nikodym ratio $\Qprod(T_2)/\binom{n}{t_2}^{-1}$ is at most $\exp(O(t_2 L^{3/2}/\sqrt{\dbar})) = \exp(O(n L^{5/2}/\dbar^{3/2}))$. Against the uniform hypergeometric entropy $h_i = \binom{t_1}{i}\binom{n - t_1}{t_2 - i}/\binom{n}{t_2}$:
\[
\ln h_i + \frac{\dbar i^2}{2n}\bigl(1 + O(\sqrt{L/\dbar})\bigr) \;\le\; -t_1 x(1 - x)\Bigl(\frac{a}{2} - 2 - 6\ln L\Bigr)(1 - o(1)) \;\le\; -c t_1 a L^{-3} \;\asymp\; -\frac{n L^{-1}}{\dbar}
\]
for all $x, 1 - x \ge L^{-3}$. Every positive term ($2 C_1 a\dbar = O(\dbar L)$, $C r_0 L = O(n L^4/\dbar^2)$, $O(n L^{5/2}/\dbar^{3/2})$, $O(a t\rho + L^2)$) is $o(n L^{-1}/\dbar)$ across $2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$. Summing over $i$ and $r_1, r_2 \in \Rwin$ and adding the $E_{\mathrm{bad}}$ bound proves the proposition.
\end{proof}

\subsection{Range~A: Matching Identity, Half-Edge Avoidance Potential, and Off-Centre Derivatives}

On Range~A ($i \le t_1 / L^3$, $r_1, r_2 \in \Rwin$), use the partition $\mathfrak{P} = (I, \bA, \bB, O')$. Let $C_{12} := B(T_1, P_1) \cap B(T_2, P_2)$ (which does not condition on $M_1, M_2$). Define the overlap counts and half-edge Serfling sums
\begin{gather*}
i := |T_1 \cap T_2|, \qquad j_1 := |P_1 \cap T_2|, \qquad j_2 := |T_1 \cap P_2|, \qquad j_3 := |P_1 \cap P_2|, \qquad \ell := |M_1 \cap M_2|, \\
x_2 := D_I, \qquad y_2 := D_{T_1 \cap P_2}, \qquad \beta := \sum_{w \in \bB} c^1_w, \qquad \gamma := \sum_{w \in P_2 \setminus T_1} c^1_w.
\end{gather*}
Put $m_1 := D_{T_1}$, $m_4 := 2m - 2 m_1$, $\tau_j := D_{T_j}/(2m)$, $\pi_j := D_{P_j}/(2m)$, and $\nu_j := D_{U_j}/(2m) = 1 - \tau_j - \pi_j$ ($j = 1, 2$). Note that $j_1 \le r_1$ and $j_2 \le r_2$ with $r_0 \asymp n L^3/\dbar^2 \ll D_{T_j}/(8\dbar) \asymp n L/\dbar$; hence on Range~A $\cap$ \textbf{(g1)} $\cap$ $\{|\beta - \bar\beta(x_2)| \le k/L\}$ (where $E_{\bA O'}, E_{\bB O'} = (1 - o(1)) t_1\dbar \asymp n L$), Lemma~\ref{lem:1.2}(1) applies in $G[O']$, $G[\bA, O']$, and $G[\bB, O']$ for \emph{all} $0 \le j_1 \le r_1$ and $0 \le j_2 \le r_2$, incurring relative upper-bound error at most
\[
\exp\!\left(O\!\left(r_0\frac{\dbar^2 + r_0}{n\dbar} + (j_1 + j_2)\frac{\dbar J + r_0}{n L}\right)\right) \;=\; \exp\!\left(o(1) + \eta_{\mathrm{sw}}(j_1 + j_2)\right),
\]
where $\eta_{\mathrm{sw}} := C(\frac{\dbar L}{n} + \frac{L^2}{\dbar^2}) = o(1)$ satisfies $r_0\rho\eta_{\mathrm{sw}} = O(\frac{L^5}{\dbar^2} + \frac{n L^6}{\dbar^5}) = o(1)$. In particular, when $j_1, j_2 \le 4 r_0\rho + L^2$ this factor is $1 + o(1)$. By the partition principle and Lemma~\ref{lem:2.2}(3), globally on Range~A $\cap$ \textbf{(g1)} $\cap$ $\{|\beta - \bar\beta(x_2)| \le k/L\}$,
\[
\frac{\Prob_{G(n, \bd)}[\text{both good}]}{\Prob_{G(n, \bd)}[\text{set } 1\text{ good}]\,\Prob_{G(n, \bd)}[\text{set } 2\text{ good}]} \;\le\; \bigl(1 + o(1)\bigr)\,e^{\eta_{\mathrm{sw}}(j_1 + j_2)}\,\frac{\Exp_{\calP(\bd)}\bigl[\bfone_{C_{12}, \mathrm{good}}\,e^{\Omega(c)}\,R_M(c)\bigr]}{\calP_{\bd}(B_1)\,\calP_{\bd}(B_2)},
\]
where $\Omega(c) := \ln(S(c)/S) - \ln W_1 - \ln W_2$, $\Pi_0(c) := \prod_{e \in M_1 \cup M_2} g_x^{\mathrm{piece}} g_y^{\mathrm{piece}} / M_{\mathrm{piece}}$, and
\[
R_M(c) \;:=\; \frac{\Pi_0(c)}{\bigl(\prod_{v \in P_1} d_v / M_{O_1}^{r_1}\bigr)\bigl(\prod_{v \in P_2} d_v / M_{O_2}^{r_2}\bigr)}.
\]
Conditioned on $B_1$ and the set $\calL$ of $m_1 = D_{T_1}$ half-edges of $U_1$ matched to $T_1$, $\calP_{\bd}(\cdot \mid B_1, \calL)$ consists of an independent uniform bijection between $\alpha_2$ (the $m_1$ half-edges of $T_1$) and $\alpha_3 := \calL$ (size $m_1$), and an independent uniform pairing on $\alpha_4$ (the $m_4 = 2m - 2 m_1$ remaining half-edges of $O_1$). In each stratum $\alpha_s$ ($s \in \{2, 3, 4\}$), the $T_2$-, $P_2$-, and $U_2$-half-edge counts are
\begin{align*}
x_2 &= D_I, & y_2 &= D_{T_1 \cap P_2}, & u_2 &= m_1 - x_2 - y_2, \\
x_3 &= \beta, & y_3 &= \gamma, & u_3 &= m_1 - x_3 - y_3, \\
x_4 &= D_{T_2} - x_2 - x_3, & y_4 &= D_{P_2} - y_2 - y_3, & u_4 &= m_4 - x_4 - y_4,
\end{align*}
giving exact avoidance probability $A_{12} = \frac{[u_3]_{x_2}[u_2]_{x_3}}{[m_1]_{x_2 + x_3}}\cdot\frac{[u_4]_{x_4}(m_4 - 2 x_4 - 1)!!}{(m_4 - 1)!!}$ and, conditioned on $A_{12}$ (law $\calU_h$), three independent uniform hit subsets of $\sigma_2, \sigma_3, \sigma_4$ with hit counts $h_2 = x_3 = \beta$, $h_3 = x_2$, $h_4 = x_4$ and hit fractions $f_s := h_s / u_s$.

\begin{lemma}[All-orders matching identity, zero gradient, and weight factorization]\label{lem:3.1}
For any $\tau, \pi > 0$ with $\tau + \pi < 1/2$, set $\nu := 1 - \tau - \pi$, define the four centre edge weights
\[
w_{UU} := \frac{(1 - 2\tau - \pi)^2}{(1 - 2\tau)\nu^2}, \qquad
w_{TU} := \frac{1}{\nu}, \qquad
w_{PU} := \frac{1 - 2\tau - \pi}{(1 - 2\tau)\nu}, \qquad
w_{PP} := \frac{1}{1 - 2\tau},
\]
and for any $(p_u, p_v, q_u, q_v)$ define the single-edge compatible matching average
\begin{align*}
S(p_u, p_v, q_u, q_v;\, \tau, \pi) &\;:=\; (1 - p_u - q_u)(1 - p_v - q_v)\,w_{UU} \\
&\quad\;+\;\bigl[p_u(1 - p_v - q_v) + p_v(1 - p_u - q_u)\bigr]\,w_{TU} \\
&\quad\;+\;\bigl[q_u(1 - p_v - q_v) + q_v(1 - p_u - q_u)\bigr]\,w_{PU} + q_u q_v\,w_{PP}.
\end{align*}
Then for all $(\tau, \pi)$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $w_{PP}\,w_{UU} = w_{PU}^2$.
\item $S(\tau, \tau, \pi, \pi;\, \tau, \pi) = 1$.
\item At $(p_u, p_v, q_u, q_v) = (\tau, \tau, \pi, \pi)$, $\partial_{p_u} S = \partial_{p_v} S = \partial_{q_u} S = \partial_{q_v} S = 0$.
\item All same-vertex second derivatives vanish, and $\frac{\partial^2 S}{\partial p_u \partial p_v} = -\frac{\nu^2 - \tau^2 + 2\nu\pi}{(1 - 2\tau)\nu^2} < 0$. Hence for $|p_u - \tau|, |p_v - \tau| \le \Delta_p$ and $|q_u - \pi|, |q_v - \pi| \le \Delta_q$,
\[
S(p_u, p_v, q_u, q_v;\, \tau, \pi) \;=\; 1 + \frac{\partial^2 S}{\partial p_u \partial p_v}(p_u - \tau)(p_v - \tau) + O\!\left(\Delta_p\Delta_q + \Delta_q^2\right).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~$w_{PP} w_{UU} = \frac{(1 - 2\tau - \pi)^2}{(1 - 2\tau)^2\nu^2} = w_{PU}^2$.
(2)~At $(\tau, \tau, \pi, \pi)$, $1 - \tau - \pi = \nu$, so $S = \frac{(1 - 2\tau - \pi)^2 + 2\pi(1 - 2\tau - \pi) + \pi^2}{1 - 2\tau} + 2\tau = (1 - 2\tau) + 2\tau = 1$.
(3)~Using $\nu - \tau = 1 - 2\tau - \pi$:
\begin{align*}
\left.\frac{\partial S}{\partial p_u}\right|_{\mathrm{ctr}} &\;=\; -\frac{(\nu - \tau)^2}{(1 - 2\tau)\nu} + 1 - \frac{\tau}{\nu} - \frac{\pi(\nu - \tau)}{(1 - 2\tau)\nu} \;=\; -\frac{(\nu - \tau)(1 - 2\tau)}{(1 - 2\tau)\nu} + \frac{\nu - \tau}{\nu} \;=\; 0, \\
\left.\frac{\partial S}{\partial q_u}\right|_{\mathrm{ctr}} &\;=\; -\frac{(\nu - \tau)^2 + \pi(\nu - \tau)}{(1 - 2\tau)\nu} - \frac{\tau}{\nu} + \frac{\nu - \tau + \pi}{1 - 2\tau} \;=\; -\frac{\nu - \tau}{\nu} - \frac{\tau}{\nu} + 1 \;=\; 0.
\end{align*}
(4)~$S$ is affine in $(p_u, q_u)$ and in $(p_v, q_v)$, so all same-vertex second derivatives vanish, and $\partial^2_{p_u p_v} S = w_{UU} - 2 w_{TU} = -\frac{\nu^2 - \tau^2 + 2\nu\pi}{(1 - 2\tau)\nu^2} < 0$. Taylor's theorem gives the expansion.
\end{proof}

\begin{lemma}[Half-edge avoidance potential, bias cancellation, and $D_{T_2}$-derivative]\label{lem:3.2}
Define the half-edge avoidance potential
\begin{multline*}
\Phi(x_2, y_2, \beta, \gamma;\, D_{T_2}) \;:=\; G(u_3, x_2) + G(u_2, \beta) - G(m_1, x_2 + \beta) \\
+\; G(u_4, x_4) - \tfrac{1}{2}G(m_4, 2 x_4) - \Bigl[G(D_{U_2}, D_{T_2}) - \tfrac{1}{2}G(2m, 2 D_{T_2})\Bigr],
\end{multline*}
and the half-edge centre $(\bar x_2, \bar y_2, \bar\beta, \bar\gamma) := (\tau_2 m_1, \pi_2 m_1, \tau_2 m_1, \pi_2 m_1)$. Set $\delta_{x_2} := x_2 - \bar x_2$. Then for every $\bd \in \Dadm$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Stirling accuracy and centre identities.)} On \textbf{(A1)} ($|\delta_{x_2}| \le \bar x_2 / 20$) $\cap$ \textbf{(g1)}, $\ln A_{12} - \ln\Psi_0(T_2, P_2; \bd) = \Phi(x_2, y_2, \beta, \gamma; D_{T_2}) + O(\rho + J/\dbar)$. At the half-edge centre, $f_2 = f_3 = f_4 = f = \tau_2/\nu_2$, $\Phi(\bar x_2, \bar y_2, \bar\beta, \bar\gamma) = 0$, and $\nabla_{(x_2, y_2, \beta, \gamma)}\Phi = \mathbf{0}$.
\item \emph{(Off-centre derivatives and concavity.)} Everywhere, $\partial_\gamma\Phi = \ln(1 - f_3) - \ln(1 - f_4)$ and $\partial_{y_2}\Phi = \ln(1 - f_2) - \ln(1 - f_4)$. $\Phi$ is jointly strictly concave in $(y_2, \gamma)$ and strictly concave in $\beta$ everywhere, with symmetry $(x_2, y_2) \leftrightarrow (\beta, \gamma)$ and centre Hessian
\[
\partial^2_{x_2^2}\Phi \;=\; \partial^2_{\beta^2}\Phi \;=\; -\frac{2}{2m}\bigl(1 + O(\rho + r_0/t_1)\bigr),
\qquad
\partial^2_{x_2\beta}\Phi \;=\; -\frac{1}{m_1}\bigl(1 + O(\rho)\bigr).
\]
Moreover, along $\bar\beta(x_2) := \bar\beta - \rho(x_2 - \bar x_2)$, the leading $O(1/(n\dbar))$ terms in $\partial^2_{x_2^2}\Phi - 2\rho\,\partial^2_{x_2\beta}\Phi + \rho^2\partial^2_{\beta^2}\Phi$ cancel, yielding $|\Phi(x_2, \bar y_2, \bar\beta(x_2), \bar\gamma)| \le C\frac{\rho}{n\dbar}\delta_{x_2}^2$ on \textbf{(A1)}.
\item \emph{(Half-edge bias and quadratic shift under \textbf{(gD)}.)} Fix good $(T_1, P_1, M_1)$ satisfying \textbf{(gD)} and sample $(T_2, P_2) \sim \Qprod$. Setting $\bar x_2^{\mathrm{mean}} := \frac{D_{T_1}\bar D_{T_2}}{2m}$, the mean bias satisfies
\[
\bigl|\Delta x_2^{\mathrm{bias}}\bigr| \;:=\; \bigl|\Exp[x_2] - \bar x_2^{\mathrm{mean}}\bigr| \;=\; O\!\left(\rho^4 n\dbar^2\right) \;=\; O\!\left(\frac{n L^4}{\dbar^2}\right).
\]
By the vanishing gradient $\nabla\Phi(\mathrm{ctr}) = \mathbf{0}$ and $\partial^2_{x_2^2}\Phi = -\frac{2}{2m}(1 + o(1))$, this bias shifts $\Phi$ and $\frac{1}{2}(\partial_\beta\Phi)^2 t_2 a$ by at most
\[
O\!\left(\frac{(\Delta x_2^{\mathrm{bias}})^2}{n\dbar}\right) \;=\; O\!\left(\rho^8 n\dbar^3\right) \;=\; O\!\left(\frac{n L^8}{\dbar^5}\right) \;=\; o(1).
\]
Furthermore, the conditional mean of $\beta$ given $I = T_1 \cap T_2$ satisfies
\[
\Exp[\beta \mid I] - \bar\beta(x_2) \;=\; \rho\tilde\delta_I + O\!\left(\frac{n L^5}{\dbar^3} + \rho L\sqrt{n\dbar a} + \rho^2 |\delta_{x_2}|\right),
\]
where $\tilde\delta_I := \sum_{v \in I}\delta_v - \Exp[\sum_{v \in I}\delta_v]$ has standard deviation $O(\sqrt{\mu\dbar})$.
\item \emph{($D_{T_2}$-derivative and decoupling of $T_2 \cap P_1$.)} Holding $(x_2, y_2, \beta, \gamma, D_{P_2})$ fixed and differentiating $\Phi$ in $D_{T_2}$:
\[
\frac{\partial\Phi}{\partial D_{T_2}} \;=\; \ln\frac{1 - f_4}{1 - f} + \ln\frac{u_4 - x_4}{m_4 - 2 x_4} - \ln\frac{D_{U_2} - D_{T_2}}{2m - 2 D_{T_2}}.
\]
Evaluated at $(y_2, \gamma) = (\bar y_2, \bar\gamma)$ (where $y_4 = \pi_2 m_4$), this derivative vanishes at the centre and satisfies $\bigl|\partial_{D_{T_2}}\Phi\big|_{y_2=\bar y_2, \gamma=\bar\gamma}\bigr| = O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar})$ with zero $O(r_0/n)$ term. Consequently, defining $D_{T_2}^{(0)} := D_{T_2 \cap T_1} + D_{T_2 \cap U_1} + j_1\dbar$ (independent of which $j_1$ vertices of $P_1$ lie in $T_2 \cap P_1$), deterministically on \textbf{(A1)} $\cap$ $\calE_\beta$,
\[
\bigl|\Phi(x_2, \bar y_2, \beta, \bar\gamma;\, D_{T_2}) - \Phi(x_2, \bar y_2, \beta, \bar\gamma;\, D_{T_2}^{(0)})\bigr| \;\le\; C j_1\sqrt{\frac{L}{\dbar}}\,\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2)~By Stirling's formula, $\ln[u]_x = G(u, x) + \frac{1}{2}\ln\frac{u}{u - x} + O(1/(u - x))$ while $\ln\frac{(2K - 2X - 1)!!}{(2K - 1)!!} = -\frac{1}{2}G(2K, 2X) + \allowbreak O(1/(K - X))$; on \textbf{(A1)} $\cap$ \textbf{(g1)} each ratio $x_s / u_s$ is $O(\rho + J/\dbar)$, giving $\ln A_{12} - \ln\Psi_0 = \Phi + O(\rho + J/\dbar)$. At the centre $(\bar x_2, \bar y_2, \bar\beta, \bar\gamma) = (\tau_2 m_1, \pi_2 m_1, \tau_2 m_1, \pi_2 m_1)$, we have $u_2 = u_3 = \nu_2 m_1$, $x_4 = \tau_2 m_4$, and $u_4 = \nu_2 m_4$, so $f_2 = f_3 = f_4 = \tau_2/\nu_2 = f$. The scaling law $G(\lambda u, \lambda x) = \lambda G(u, x) + \lambda x\ln\lambda$ cancels all $\ln m_1$ and $\ln m_4$ terms and reduces the first five terms of $\Phi$ to $(2 m_1 + m_4)[G(\nu_2, \tau_2) - \frac{1}{2}G(1, 2\tau_2)] = G(D_{U_2}, D_{T_2}) - \frac{1}{2}G(2m, 2 D_{T_2})$, proving $\Phi(\mathrm{ctr}) = 0$.

Using $\partial_u G(u, x) = -\ln(1 - x/u)$ and $\partial_x G(u, x) = \ln(u - x)$ gives $\partial_\gamma\Phi = \ln(1 - f_3) - \ln(1 - f_4)$, $\partial_{y_2}\Phi = \ln(1 - f_2) - \ln(1 - f_4)$, and
\begin{align*}
\partial_{x_2}\Phi &\;=\; \ln(u_3 - x_2) + \ln(1 - f_2) - \ln(m_1 - x_2 - \beta) - \ln(1 - f_4) - \ln(u_4 - x_4) + \ln(m_4 - 2 x_4), \\
\partial_\beta\Phi &\;=\; \ln(1 - f_3) + \ln(u_2 - \beta) - \ln(m_1 - x_2 - \beta) - \ln(1 - f_4) - \ln(u_4 - x_4) + \ln(m_4 - 2 x_4).
\end{align*}
At the centre, $u_3 - x_2 = u_2 - \beta = (\nu_2 - \tau_2) m_1$, $m_1 - x_2 - \beta = (1 - 2\tau_2) m_1$, $u_4 - x_4 = (\nu_2 - \tau_2) m_4$, $m_4 - 2 x_4 = (1 - 2\tau_2) m_4$, and $f_2 = f_3 = f_4$, so all four partial derivatives vanish. Since $\partial_u^2 G(u, x) = -x/(u(u - x)) < 0$ and $(u_2, u_3, u_4)$ are affine in $(y_2, \gamma)$ while $(x_2, x_3, x_4)$ are constant in $(y_2, \gamma)$, $\Phi$ is jointly strictly concave in $(y_2, \gamma)$. Differentiating $\partial_\beta\Phi$ (noting $\partial_\beta(u_4 - x_4) = +2$) gives
\[
\frac{\partial^2\Phi}{\partial\beta^2} \;=\; -\frac{x_2}{u_3(u_3 - x_2)} - \frac{1}{u_2 - \beta} + \frac{1}{m_1 - x_2 - \beta} - \frac{x_4}{u_4(u_4 - x_4)} - \frac{3}{u_4 - x_4} + \frac{2}{m_4 - 2 x_4} \;<\; 0
\]
everywhere (since $u_2 - \beta \le m_1 - x_2 - \beta$ and $u_4 - x_4 \le m_4 - 2 x_4$). Evaluating at the centre gives $\partial^2_{x_2^2}\Phi = \partial^2_{\beta^2}\Phi = -\frac{2}{2m}(1 + O(\rho + r_0/t_1))$ and $\partial^2_{x_2\beta}\Phi = -\frac{1}{m_1}(1 + O(\rho))$, so $-2\rho\,\partial^2_{x_2\beta}\Phi(\mathrm{ctr}) = +\frac{2}{2m}(1 + O(\rho))$ cancels $\partial^2_{x_2^2}\Phi(\mathrm{ctr})$ along $\bar\beta(x_2)$.

(3)~Under $\Qprod$, $\hat p_v = \Prob_{\Qprod}(v \in T_2) = p_v(1 + O(1/t))$ where $p_v = \rho(1 - (1 - \rho)\tilde\theta_T\delta_v + \frac{1}{2}\tilde\theta_T^2(\delta_v^2 - S_2/n) + O(\rho^3|\delta_v|^3 + \rho^2\dbar\cdot\rho|\delta_v| + az))$ and $\tilde\theta_T = \rho(1 + O(\rho))$. On \textbf{(gD)} for $T_1$, $\Delta_{T_1} = -\rho(1 - \rho)\tilde\theta_T S_2 + O(n L^4/\dbar^2 + L\sqrt{t\dbar})$ and $\sum_{v \in T_1}\delta_v^2 = \rho S_2 + O(n L^3/\dbar + L\sqrt{t}\,\dbar)$. Hence
\[
\sum_{v \in T_1} d_v \delta_v \;=\; \dbar\Delta_{T_1} + \sum_{v \in T_1}\delta_v^2 \;=\; -\rho(1 - \rho)\tilde\theta_T\dbar S_2 + \rho S_2 + O\!\left(\frac{n L^4}{\dbar} + L\sqrt{t}\,\dbar^{3/2}\right).
\]
Multiplying by $-\rho(1 - \rho)\tilde\theta_T$ and adding $\frac{\rho}{2}\tilde\theta_T^2\sum_{v \in T_1} d_v(\delta_v^2 - S_2/n) = O(n L^6/\dbar^3)$ gives
\[
\Exp[x_2] \;=\; \sum_{v \in T_1} \hat p_v d_v \;=\; \rho D_{T_1} - \rho^2(1 - \rho)\tilde\theta_T S_2 + O\!\left(\rho^4\dbar S_2 + \frac{n L^6}{\dbar^3} + \rho^2 L\sqrt{t}\,\dbar^{3/2} + \rho^4 n\dbar^2\right).
\]
Meanwhile $\bar x_2^{\mathrm{mean}} = \frac{\bar D_{T_2}}{2m} D_{T_1} = \rho D_{T_1} - \rho^2(1 - \rho)\tilde\theta_T S_2 + O(n L^5/\dbar^3 + \rho^4 n\dbar^2)$. Subtracting cancels both $\rho D_{T_1}$ and $-\rho^2(1 - \rho)\tilde\theta_T S_2$, and since $S_2(\bd) \le 30 n\dbar$ on $\Dadm$, $|\Delta x_2^{\mathrm{bias}}| = O(\rho^4 n\dbar^2) = O(n L^4/\dbar^2)$. By Parts~(1)--(2), this shifts $\Phi$ and $\frac{1}{2}(\partial_\beta\Phi)^2 t_2 a$ by $O((\Delta x_2^{\mathrm{bias}})^2/(n\dbar)) = O(\rho^8 n\dbar^3) = O(n L^8/\dbar^5) = o(1)$. The bound on $\Exp[\beta \mid I] - \bar\beta(x_2)$ follows by the same expansion using \textbf{(gT)} on set~$1$.

(4)~Differentiating $\Phi$ in $D_{T_2}$ (using $\partial_{D_{T_2}} x_4 = 1$, $\partial_{D_{T_2}} u_4 = -1$, $\partial_{D_{T_2}} D_{U_2} = -1$) gives the displayed identity. When $y_2 = \bar y_2$ and $\gamma = \bar\gamma$, we have $y_4 = \pi_2 m_4$ and $x_4/m_4 - D_{T_2}/(2m) = -(\delta_{x_2} + (\beta - \bar\beta))/m_4$, so both $\frac{1 - f_4}{1 - f}$ and $\frac{u_4 - x_4}{m_4 - 2 x_4}/\frac{D_{U_2} - D_{T_2}}{2m - 2 D_{T_2}} = \frac{1 - \pi_2/(1 - 2 x_4/m_4)}{1 - \pi_2/(1 - 2\tau_2)}$ equal $1 + O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar})$ with zero $O(r_0/n)$ term. Since $|D_{T_2} - D_{T_2}^{(0)}| = |\sum_{v \in T_2 \cap P_1}\delta_v| \le 4 j_1\sqrt{\dbar L}$, the mean-value theorem gives the bound.
\end{proof}

\subsection{Heterogeneous \texorpdfstring{$q = 1$}{q = 1} Coverage and \texorpdfstring{$R_{M_1}$}{R\_\{M\_1\}} Decoupling}

Factor $R_M(c) = R_{M_1}(c)\cdot R_{M_2}(c)$, where $R_{M_1}(c)$ collects edges $e \in M_1 \setminus M_2$ and $R_{M_2}(c)$ collects edges $e \in M_2 \setminus M_1$ plus the $\ell = |M_1 \cap M_2|$ shared edges. Put $M_{O_j} = 2m - 2 D_{T_j}$, $M_{O'} = 2m - 2 D_{T_1} - 2 D_{T_2} + 2 x_2 + 2\beta$, $E_{\bA O'} = D_{T_1} - x_2 - \beta$, $E_{\bB O'} = D_{T_2} - x_2 - \beta = h_4$, and
\[
\Lambda_1 := \frac{M_{O_1}}{M_{O'}}, \qquad \Lambda_2 := \frac{M_{O_2}}{M_{O'}}, \qquad \Lambda_{\bB} := \frac{M_{O_1}}{h_4}, \qquad \Lambda_{\bA} := \frac{M_{O_2}}{E_{\bA O'}}.
\]
In every compatible edge factor of $R_{M_1}(c)$, vertex degrees cancel into fractional hit ratios $c^2_w / d_w$: $(U_2, U_2)$ edge $xy$ gives $\Lambda_1(1 - c^2_x/d_x)(1 - c^2_y/d_y)$; $(T_2, U_2)$ edge $uv$ ($u \in T_2, v \in U_2$, $j_1$ edges) gives $\Lambda_{\bB}(c^2_v/d_v)$; $(P_2, U_2)$ edge $uv$ gives $\Lambda_1(1 - c^2_v/d_v)$; non-shared $(P_2, P_2)$ edge gives $\Lambda_1$. Thus $R_{M_1}(c)$ depends on $c^2$ exclusively through $X := (c^2_w)_{w \in P_1 \cap U_2}$ (whose blocks lie wholly in $\sigma_4$), which is strictly independent of the stratum-resolved hit pattern $Y$ on $U_2 \setminus P_1$ under $\pi_g(\cdot \mid \text{all} \ge 2)$. Let
\[
W_{\mathrm{match}}(S_T, S_P;\, \tau_2, \pi_2) \;:=\; \bfone_{\calC_1}\,w_{UU}(\tau_2, \pi_2)^{r_1}\left(\frac{w_{TU}(\tau_2, \pi_2)}{w_{UU}(\tau_2, \pi_2)}\right)^{j_1}\left(\frac{w_{PU}(\tau_2, \pi_2)}{w_{UU}(\tau_2, \pi_2)}\right)^{j_3}
\]
be the exact centre weight of all $r_1$ edges of $M_1$ (using Lemma~\ref{lem:3.1}(1), $w_{PP} w_{UU} = w_{PU}^2$), and define $\widetilde{R}_{M_2}(c) := R_{M_2}(c)/w_{PP}(\tau_2, \pi_2)^\ell$.

\begin{lemma}[Heterogeneous coverage excess and $R_{M_1}$ decoupling at $q = 1$]\label{lem:3.3}
Fix good $(T_1, P_1, M_1)$ with $\calL$, and any compatible $(T_2, P_2, M_2)$ on \textbf{(A1)} ($|\delta_{x_2}| \le \bar x_2/20$). Let $E_Y$ be any $Y$-measurable event, and let $\calE_\beta := \{|\beta - \bar\beta| \le k / L\}$ (which is symmetric under $(T_1, P_1, M_1) \leftrightarrow (T_2, P_2, M_2)$, since $\beta = e(\bA, \bB)$ and $\bar\beta = D_{T_1} D_{T_2}/(2m)$). Then
\begin{multline*}
\Exp_{\calU_h}\!\bigl[\bfone_{\{\forall w \in U_2,\, c^2_w \ge 2\}}\,\bfone_{E_Y}\,R_{M_1}(c)\bigr] \\
\le\; \Theta^*\,e^{\widehat{G}_2(U_2, D_{T_2}; \bd)}\,\exp(\Qcov + \Ehet)\,\pi_g(E_Y \mid \text{all} \ge 2)\,\Exp_{\pi_g}[R_{M_1}(c) \mid \text{all} \ge 2],
\end{multline*}
where:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\Theta^* \le 1 + O(1/a) + o(1)$ when $E_Y = \text{all}$ and $\calE_\beta$ holds, and $\Theta^* \le n^C$ always.
\item On \textbf{(A1)} $\cap$ \textbf{(g1)}, deterministically over $(j_1, j_2, j_3, \gamma)$,
\[
\Qcov \;:=\; (2\bar\kappa + 4\bar\kappa^2)\sum_{s=2}^4 u_s(f_s - f)^2 \;\le\; C\bar\kappa\!\left(\frac{a\delta_{x_2}^2}{\mu\dbar^2} + \frac{(\beta - \bar\beta)^2}{t_1\dbar}\right) + o(1),
\]
and the heterogeneous rate-tangent remainder from Lemma~\ref{lem:1.4}(2) satisfies
\[
|\Ehet| \;\le\; C\frac{L^5}{\dbar^3}\bigl(|\beta - \bar\beta| + |\delta_{x_2}|\bigr) + O\!\left(\frac{n L^9}{\dbar^5}\right).
\]
\item On \textbf{(A1)} $\cap$ \textbf{(g1)} $\cap$ $\calE_\beta$,
\[
\Exp_{\pi_g}[R_{M_1}(c) \mid \text{all} \ge 2] \;\le\; \frac{W_{\mathrm{match}}(S_T, S_P;\, \tau_2, \pi_2)}{w_{PP}(\tau_2, \pi_2)^\ell}\,\exp(E_{M_1}),
\]
\begin{multline*}
E_{M_1} \;:=\; O\!\Biggl(r_0\rho a z + \frac{r_0^2\rho}{n} + r_0\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar} \\
+\; j_1\!\left(az + \frac{r_0}{n} + \frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}\right) + j_3\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}\Biggr).
\end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~By the exact tilting identity and the entropy and rate-tangent steps of Lemma~\ref{lem:1.4}(2), the left-hand side is bounded by
\[
e^{\widehat{G}_2(U_2, D_{T_2}; \bd)}\exp(\Qcov + \Ehet)\,\frac{\Exp_{\pi_g}\bigl[\bfone_{E_Y} R_{M_1}(X)\,\bfone_{\{T(X) + T(Y) = h\}} \;\big|\; \text{all} \ge 2\bigr]}{\prod_{s=2}^4 \Bin(u_s, f_s)(h_s)},
\]
where $T(X) = (0, 0, \sum_{w \in P_1 \cap U_2} c^2_w)$ and $T(Y)$ is the stratum hit-count vector of $Y$. Because $X$ and $(Y, E_Y)$ are strictly independent under $\pi_g(\cdot \mid \text{all} \ge 2)$, conditioning on $X$ yields $\Exp_X[R_{M_1}(X)\,\pi_g(E_Y \cap \{T(Y) = h - T(X)\} \mid \text{all} \ge 2)]$. When $E_Y = \text{all}$ and $\calE_\beta$ holds, all $f_s \in [0.9\rho, 1.1\rho]$, and bounding $\pi_g(T(Y) = h - T(X) \mid \text{all} \ge 2) \le \sup_{h' \in \mathbb{Z}^3}\pi_g(T(Y) = h' \mid \text{all} \ge 2)$ and running the heterogeneous two-hit reveal of Lemma~\ref{lem:1.4}(2) on $U_2 \setminus P_1$ yields $\Theta^* \le 1 + O(1/a) + o(1)$. For general $E_Y$, dropping $\bfone_{\{T(Y) = h - T(X)\}} \le 1$ gives $\pi_g(E_Y \mid \text{all} \ge 2)$ with $\Theta^* \le \prod_{s=2}^4 (\Bin(u_s, f_s)(h_s))^{-1} \le n^C$.

(2)~The bound on $\Qcov$ follows from Lemma~\ref{lem:3.2}(1) with $|y_2 - \bar y_2| \le 2 r_2 d_{\max}$ and $|\gamma - \bar\gamma| \le 2 r_2 J$ contributing $O(\bar\kappa a\rho r_0^2/t_1 + \bar\kappa\rho^2 r_0^2 J^2/(t_1\dbar)) = O(n L^{10}/\dbar^6) = o(1)$. For $\Ehet = (r(g_2) - r(g_4))\Delta\kappa_2 + (r(g_3) - r(g_4))\Delta\kappa_3$, expand $\kappa_w(f^*) - \bar\kappa = -\bar\kappa(\rho - 1/\dbar)\delta_w + O(\bar\kappa\rho^2(\delta_w^2 + \dbar))$:
\begin{itemize}[nosep]
\item On $\sigma_2 = \bA \cap U_2$ (whole blocks $u_{w, 2} = d_w$), by \textbf{(gD)} on $T_1$, $|\Delta\kappa_2| = O(n L^6/\dbar^3)$; multiplying by $|r(g_2) - r(g_4)| \le C(\frac{|\beta - \bar\beta|}{t_1\dbar} + \frac{L^3}{\dbar^2})$ gives $O(\frac{L^5}{\dbar^3}|\beta - \bar\beta| + \frac{n L^9}{\dbar^5})$.
\item On $\sigma_3 = O' \cap U_2 \cap \calL$ ($u_{w, 3} = c^1_w$), by \textbf{(gT)} on set~$1$ ($\sum_{U_1}\delta_w c^1_w = O(n L)$, $\sum_{U_1}\delta_w^2 c^1_w = O(n L\dbar)$), $|\Delta\kappa_3| = O(n L^6/\dbar^3)$; multiplying by $|r(g_3) - r(g_4)| \le C(\frac{|\delta_{x_2}|}{t_1\dbar} + \frac{|\beta - \bar\beta|}{n\dbar} + \frac{L^2}{\dbar^2})$ gives $O(\frac{L^5}{\dbar^3}|\delta_{x_2}| + \frac{L^6}{\dbar^4}|\beta - \bar\beta| + \frac{n L^8}{\dbar^5})$.
\end{itemize}

(3)~Under $\pi_g(\cdot \mid \text{all} \ge 2)$, the blocks $w \in P_1 \cap U_2$ are independent and the edges of $M_1 \setminus M_2$ are vertex-disjoint, so $\Exp_{\pi_g}[R_{M_1} \mid \text{all} \ge 2]$ factors over edges. For each $w \in P_1 \cap U_2$, $\mu_w := \Exp_{\pi_g}[c^2_w \mid \ge 2] = d_w f_4 \frac{1 + \kappa_w(g_4)}{1 + \bar\kappa} = d_w f_4(1 + O(az))$.
\begin{itemize}[nosep]
\item $(U_2, U_2)$ edges ($\le r_1$): since $f_4 \asymp \rho$, $1 - \mu_w/d_w = (1 - f_4)(1 + O(\rho az))$, while $\Lambda_1$ shifts by $1 + O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar})$ relative to $(1 - 2\tau_2)^{-1}$ and $1 - f_4$ shifts by $1 + O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar} + \rho\frac{|y_2 - \bar y_2| + |\gamma - \bar\gamma|}{n\dbar})$ relative to $\frac{1 - 2\tau_2 - \pi_2}{\nu_2}$, giving $\Lambda_1(1 - \mu_x/d_x)(1 - \mu_y/d_y) = w_{UU}(1 + O(\rho az + \frac{r_0\rho}{n} + \frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}))$.
\item $(T_2, U_2)$ edges ($j_1$ edges): exact off-centre identity $\Lambda_{\bB} f_4 = M_{O_1}/u_4$, giving $\Lambda_{\bB}\frac{\mu_v}{d_v} = w_{TU}(1 + O(az + \frac{r_0}{n} + \frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}))$.
\item $(P_2, U_2)$ and non-shared $(P_2, P_2)$ edges: $\Lambda_1(1 - \mu_v/d_v) = w_{PU}(1 + O(\rho az + \frac{r_0\rho}{n} + \frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}))$ and $\Lambda_1 = w_{PP}(1 + O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}))$.
\end{itemize}
Multiplying over all edges of $M_1 \setminus M_2$ yields Part~(3).
\end{proof}

\subsection{Joint \texorpdfstring{$q = 1$}{q = 1} Integration of Frozen \texorpdfstring{$W_{\mathrm{match}}$}{W\_match} and \texorpdfstring{$\widetilde{R}_{M_2}$}{R\_\{M\_2\}}}

Before integrating $(S_T, S_P) = (T_2 \cap P_1, P_2 \cap P_1)$, freeze the random half-edge fractions $(\tau_2, \pi_2)$ at their deterministic fixed-point means
\[
\bar\tau_2 \;:=\; \frac{\bar D_{T_2}}{2m}, \qquad \bar\pi_2 \;:=\; \frac{\bar D_{P_2}}{2m}, \qquad \bar\nu_2 \;:=\; 1 - \bar\tau_2 - \bar\pi_2,
\]
and set $\bar W_{\mathrm{match}}(S_T, S_P) := W_{\mathrm{match}}(S_T, S_P;\, \bar\tau_2, \bar\pi_2)$ and $\bar w_{PP} := w_{PP}(\bar\tau_2, \bar\pi_2)$. Because $(\bar\tau_2, \bar\pi_2)$ are deterministic constants independent of $(T_2, P_2)$, $\bar W_{\mathrm{match}}(S_T, S_P)$ depends strictly on $(S_T, S_P)$ and factors literally across the $r_1$ vertex-disjoint edges of $M_1$ under $\Mprod|_{P_1}$.

\begin{lemma}[Joint $q = 1$ integration of $\widetilde{R}_{M_2}$ and unconditional frozen $P_1$-integration of $\bar W_{\mathrm{match}}$]\label{lem:3.4}
Fix good $(T_1, P_1, M_1)$ with $\calL$, and fix $T_2$ (on \textbf{(A1)} $\cap$ $\calE_\beta$ $\cap$ \textbf{(gD)}) and $S_P := P_2 \cap P_1$ (size $j_3$, disjoint from $S_T = T_2 \cap P_1$). Let $e_{PP}(S_P) := \#\{e \in M_1 : e \subseteq S_P\}$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{($(P_2 \setminus P_1, M_2)$ integration at $q = 1$.)} Averaging over $(P_2 \setminus P_1, M_2)$ under $\Qprod(\cdot \mid T_2, S_P)$ with the switching factor $e^{\eta_{\mathrm{sw}} j_2}$ included:
\begin{align*}
&\Exp_{\Qprod}\!\Bigl[\bfone_{\calC_2}\,e^{\eta_{\mathrm{sw}} j_2}\,\exp\bigl(\Phi(x_2, y_2, \beta, \gamma) - \Phi(x_2, \bar y_2, \beta, \bar\gamma)\bigr)\,\widetilde{R}_{M_2}(c) \;\Big|\; T_2, S_P\Bigr] \\
&\quad\;\le\; C_{M_2}(j_3)\,\Lambda_2^{j_3/2}\,e^{C j_3 a(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{t_1\dbar} + \rho)} \\
&\qquad\;\times\;\left(1 + \frac{n}{2 r_2\dbar}\bigl(1 + o(1)\bigr)\right)^{e_{PP}(S_P)}\exp\bigl(E_{M_2}(x_2, j_1, \beta)\bigr),
\end{align*}
where $C_{M_2}(j_3) = 1 + o(1)$ whenever $j_3 \le r_2/4$ and $C_{M_2}(j_3) \le n^2$ for all $0 \le j_3 \le 2 r_1$, and
\begin{multline*}
E_{M_2}(x_2, j_1, \beta) \;:=\; O\!\Biggl(r_0\rho^3 + \frac{n L^8}{\dbar^5} + \Bigl(\frac{r_0}{n\dbar} + \frac{r_0\rho^3\dbar}{t_1}\Bigr)\bigl(|\delta_{x_2}| + |\beta - \bar\beta|\bigr) \\
+\; j_1\frac{r_0\rho}{n} + \frac{r_0\rho}{t_1^2}(\beta - \bar\beta)^2 + \frac{r_0 a^2}{n}\frac{\delta_{x_2}^2}{\mu\dbar^2}\Biggr).
\end{multline*}
\item \emph{(Unconditional freezing of $(\tau_2, \pi_2)$ and global $P_1$-integration of $\bar W_{\mathrm{match}}$.)} Define the deterministic $(j_1, j_3)$-windows
\begin{align*}
\Jtyp &\;:=\; \bigl\{|j_1 - 2 r_1\bar\tau_2| \le L\sqrt{2 r_1\bar\tau_2} + L^2,\;\; j_3 \le 4 r_1\bar\pi_2 + L^2\bigr\}, \\
\calJ_{\mathrm{wide}} &\;:=\; \left\{|j_1 - 2 r_1\bar\tau_2| \le \frac{\sqrt{k}\,L^{10}}{10 a^2},\;\; j_3 \le 4 r_1\bar\pi_2 + L^{10}\right\} \;\supseteq\; \Jtyp,
\end{align*}
and for any $\eta_1, \eta_3 \ge 0$ define the deterministic edge-factored weight
\begin{multline*}
\bar W_{\mathrm{joint}}^{(\eta_1, \eta_3)}(S_T, S_P) \;:=\; \bar W_{\mathrm{match}}(S_T, S_P)\,\Lambda_{2, \mathrm{ctr}}^{j_3/2}\,e^{C_0 j_3 a\rho + \eta_1 j_1 + \eta_3 j_3} \\
\times\;\left(1 + \frac{n}{2 r_2\dbar}\bigl(1 + o(1)\bigr)\right)^{e_{PP}(S_P)},
\end{multline*}
where $\Lambda_{2, \mathrm{ctr}} := (1 - 2\tau_1)^{-1}$ (writing $\bar W_{\mathrm{joint}} := \bar W_{\mathrm{joint}}^{(0, 0)}$). Then:
\begin{itemize}[nosep]
\item Deterministically on \textbf{(gD)} for set~$2$ and for \emph{all} $(j_1, j_3)$ (without assuming $\Jtyp$),
\[
\frac{W_{\mathrm{match}}(S_T, S_P;\, \tau_2, \pi_2)}{\bar W_{\mathrm{match}}(S_T, S_P)} \;\le\; \exp\!\left(O\!\left(\frac{\sqrt{n}\,L^{11/2}}{\dbar^4}\right) + C\frac{L^{3/2}}{\sqrt{n}\,\dbar}\bigl(j_1 + j_3\bigr)\right),
\]
which simplifies to $1 + O(\frac{\sqrt{n}\,L^{11/2}}{\dbar^4}) = 1 + o(1)$ on $\Jtyp$.
\item Unconditionally for every subset $E \subseteq \mathbb{Z}_{\ge 0}^2$, every $\eta_1, \eta_3, \eta_1', \eta_3' \ge 0$, and every measurable $H(T_2 \setminus P_1, j_1, j_3) \ge 0$ satisfying $\Exp_{\Qprod}[H(T_2 \setminus P_1, j_1, j_3) \mid j_1, j_3] \le B_E\,e^{\eta_1' j_1 + \eta_3' j_3}$ on $E$,
\begin{multline*}
\Exp_{\Qprod}\!\bigl[H(T_2 \setminus P_1, j_1, j_3)\,\bar W_{\mathrm{joint}}^{(\eta_1, \eta_3)}(S_T, S_P)\,\bfone_{(j_1, j_3) \in E}\bigr] \\
\le\; \bigl(1 + o(1)\bigr)\,B_E\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\eta_1 + \eta_1',\, \eta_3 + \eta_3')}(S_T, S_P)\,\bfone_{(j_1, j_3) \in E}\bigr].
\end{multline*}
\item Whenever $r_0\rho\tilde\eta_1 + \frac{r_0^2}{n}\tilde\eta_3 = o(1)$ (in particular for $\tilde\eta_1 = O(L^5/\dbar^2)$ and $\tilde\eta_3 = O(L^2/\dbar)$), the unconditional $\Mprod|_{P_1}$-expectations satisfy
\begin{align*}
\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\bigr] &\;=\; 1 + o(1), &
\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\Jtyp^c}\bigr] &\;\le\; e^{-c L^2}, \\
\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\calJ_{\mathrm{wide}}^c}\bigr] &\;\le\; 2 e^{-c L^{10}}, &
\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{j_3 > r_2/4}\bigr] &\;\le\; e^{-c n^{1/3}}.
\end{align*}
Moreover, in the unweighted regular case ($j_3 = 0$),
\[
\frac{\binom{r_1}{j_1}(2\bar w_{TU})^{j_1}\bar w_{UU}^{r_1 - j_1}}{\binom{2 r_1}{j_1}} \;\le\; \exp\!\left(-\frac{(j_1 - 2 r_1\bar\tau_2)^2}{4 r_1} + O(r_0\rho^3 + r_0\bar\pi_2^2)\right) \;\le\; 1 + O\!\left(\frac{n L^6}{\dbar^5}\right).
\]
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Fix $(T_2, S_P)$ and condition additionally on $j_2 = |P_2 \cap \bA|$ and on $F = M_1 \cap M_2$ ($|F| = \ell$). Write $N_1' := D_{U_1} - D_{\bB \cap U_1}$, $\bar f_1' := (D_{T_1} - \beta)/N_1'$, and $\tilde\gamma := (D_{P_2} - y_2 - D_{S_P})\bar f_1'$. By joint concavity of $\Phi$ in $(y_2, \gamma)$ (Lemma~\ref{lem:3.2}(2)), taking the tangent plane at $(\bar y_2, \bar\gamma)$ gives
\[
\Phi(x_2, y_2, \beta, \gamma) - \Phi(x_2, \bar y_2, \beta, \bar\gamma) \;\le\; \theta_0(\gamma - \bar\gamma) + \partial_{y_2}\Phi\big|_{(\bar y_2, \bar\gamma)}\,(y_2 - \bar y_2),
\]
where $\theta_0 := \partial_\gamma\Phi\big|_{(\bar y_2, \bar\gamma)} = \ln\frac{1 - f_3}{1 - f_4}\big|_{(\bar y_2, \bar\gamma)}$ and $\partial_{y_2}\Phi\big|_{(\bar y_2, \bar\gamma)} = \ln\frac{1 - f_2}{1 - f_4}\big|_{(\bar y_2, \bar\gamma)}$ depend only on $(T_2, \beta)$ (not on $y_2, \gamma$). Since $f_2 = f_3 = f_4$ at the half-edge centre (Lemma~\ref{lem:3.2}(1)), expanding around the centre yields
\[
|\theta_0| \;=\; O\!\left(\frac{|\delta_{x_2}|}{t_1\dbar} + \frac{|\beta - \bar\beta|}{n\dbar}\right),
\qquad
\bigl|\partial_{y_2}\Phi\big|_{(\bar y_2, \bar\gamma)}\bigr| \;=\; O\!\left(\frac{|\beta - \bar\beta|}{t_1\dbar} + \frac{|\delta_{x_2}|}{n\dbar}\right).
\]
Writing $\gamma - \bar\gamma = (\gamma - \tilde\gamma) + (\tilde\gamma - \bar\gamma)$ with the identity $\tilde\gamma - \bar\gamma = -\bar f_1'(y_2 - \bar y_2) - \bar f_1' D_{S_P} + D_{P_2}((1 - \tau_1)\bar f_1' - \tau_1)$ and setting $s_\Phi := \dbar(\partial_{y_2}\Phi\big|_{(\bar y_2, \bar\gamma)} - \bar f_1'\theta_0)$, we have $|s_\Phi| = O(\frac{|\beta - \bar\beta|}{t_1} + \frac{a|\delta_{x_2}|}{t_1\dbar})$ (with no $O(\rho)$ term), $|\theta_0\bar f_1' D_{S_P}| \le C j_3 a\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{t_1\dbar}$ (using $D_{S_P} \le 2 j_3\dbar$ and $\bar f_1' = O(\rho)$), and $(1 - \tau_1)\bar f_1' - \tau_1 = O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar} + \frac{r_0\rho}{n})$, whence
\begin{multline*}
\Phi(x_2, y_2, \beta, \gamma) - \Phi(x_2, \bar y_2, \beta, \bar\gamma) \;\le\; \theta_0(\gamma - \tilde\gamma) + s_\Phi (y_2 - \bar y_2)/\dbar \\
+\; C j_3 a\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{t_1\dbar} + O\!\left(\frac{r_0(|\delta_{x_2}| + |\beta - \bar\beta|)^2}{n t_1\dbar} + \frac{r_0^2\rho}{n t_1}\bigl(|\delta_{x_2}| + |\beta - \bar\beta|\bigr)\right).
\end{multline*}
Note that $\frac{r_0^2\rho}{n t_1} \ll \frac{r_0}{n\dbar}$, $\frac{r_0\delta_{x_2}^2}{n t_1\dbar} = \frac{r_0 a}{n}\frac{\delta_{x_2}^2}{\mu\dbar^2}$, and $\frac{r_0(\beta - \bar\beta)^2}{n t_1\dbar} \ll \frac{r_0\rho}{t_1^2}(\beta - \bar\beta)^2$, so the last term lies inside $E_{M_2}$.

Next decompose $\widetilde{R}_{M_2}(c) = R_{M_2}(c)/w_{PP}(\tau_2, \pi_2)^\ell$ by edge type in $M_2$: each $(U_1, U_1)$ edge $uv$ contributes $\Lambda_2(1 - c^1_u/d_u)(1 - c^1_v/d_v)$; each $(\bA, U_1)$ edge $uv$ ($u \in \bA, v \in U_1$; $j_2$ edges) contributes $\Lambda_{\bA}(c^1_v/d_v)$; each $(P_1, U_1)$ edge $uv$ ($u \in S_P, v \in U_1$) contributes $\Lambda_2(1 - c^1_v/d_v)$; each non-shared $(P_1, P_1)$ edge contributes $\Lambda_2$; and each shared edge $e \in M_1 \cap M_2$ ($\ell$ edges) contributes $\frac{M_{O_1} M_{O_2}}{M_{O'} w_{PP} d_u d_v} = \frac{n}{\dbar}(1 + O(\sqrt{L/\dbar}))$. Letting $e_{UU}, e_{PU}, e'_{PP}$ denote the counts of $(U_1, U_1)$, $(P_1, U_1)$, and non-shared $(P_1, P_1)$ edges in $M_2 \setminus M_1$, vertex counting gives $2 e_{UU} + e_{PU} = m_{UU} := 2 r_2 - 2 j_2 - j_3$ and $e_{PU} + 2 e'_{PP} + 2\ell = j_3$, so $e_{UU} + e_{PU} + e'_{PP} = \frac{1}{2}(m_{UU} + j_3) - \ell$; since $\Lambda_2 > 1$, the $\Lambda_2$ power is $\Lambda_2^{m_{UU}/2}\Lambda_2^{j_3/2 - \ell} \le \Lambda_2^{m_{UU}/2}\Lambda_2^{j_3/2}$.

Conditioned on $(P_2 \cap \bA, S_P, P_2 \cap U_1)$, $M_2$ is uniform on $P_2$. Expanding $(\frac{n}{\dbar}(1 + o(1)))^\ell = \sum_{s \ge 0}(\frac{n}{\dbar}(1 + o(1)) - 1)^s\binom{\ell}{s}$, a given $s$-set $F$ of $M_1$-edges in $S_P$ lies in $M_2$ with probability $\le (2 r_2 - 2s)^{-s}$, and conditioned on $F \subseteq M_2$ the compatibility event $\calC_2$ has probability
\[
\Prob_{M_2}(\calC_2 \mid F \subseteq M_2, j_2, j_3) \;=\; \frac{[2 r_2 - j_2 - j_3]_{j_2}\cdot 2^{j_2}[r_2 - s]_{j_2}}{[2 r_2 - 2s]_{2 j_2}} \;\le\; \exp\!\left(-\frac{j_2(j_2 - 1)}{4 r_2} + O(s j_2 / r_2)\right),
\]
summing over $F$ to $(1 + \frac{n}{2 r_2\dbar}(1 + o(1)))^{e_{PP}(S_P)}$.

For weighted $S_2 = P_2 \cap U_1$ averaging, let $m_U := 2 r_2 - j_2 - j_3 = |P_2 \cap U_1|$ and $m_{UU} := m_U - j_2$; assume $m_U \ge 1$ (if $m_U = 0$ then $j_2 = m_{UU} = 0$ and the expectation is trivially~$1$). Conditioned on $\calC_2$, $Y_{TU} \subseteq S_2$ is a uniform $j_2$-subset of $S_2$, while $S_2$ is chosen from $U_1 \setminus \bB$ with conditional odds $q_u / u_u = z_P w_P(u)$ given $u \notin T_2$. Rescaling all odds by a constant $\zeta_0 > 0$ preserves the law conditioned on $|S_2| = m_U$; define rescaled odds $\tilde q_u := \zeta_0\, q_u / u_u = \zeta_0 z_P w_P(u)$ with $\zeta_0 > 0$ chosen so that $Q_{\mathrm{sum}} := \sum_{u \in U_1 \setminus \bB} \tilde q_u = m_U$. Under the product measure $\Prob_{\tilde q}$ with independent inclusion probabilities $\tilde q_u / (1 + \tilde q_u)$, $|S_2|$ has mean $\sum_u \frac{\tilde q_u}{1 + \tilde q_u} = m_U - O(m_U^2 / n) = m_U - o(\sqrt{m_U})$ (since $m_U^{3/2}/n = O(\sqrt{n}\,L^{9/2}/\dbar^3) \to 0$) and variance $m_U(1 - O(m_U/n))$, so the 1D local CLT gives $\Prob_{\tilde q}(|S_2| = m_U) \ge c / \sqrt{m_U + 1}$ for \emph{every} $0 \le j_3 \le 2 r_1$. Set $a_u := \frac{c^1_u}{d_u} e^{\theta_0 c^1_u} \ge 0$, $b_u := (1 - \frac{c^1_u}{d_u}) e^{\theta_0 c^1_u} \ge 0$, $A_{\mathrm{sum}} := \sum_u \tilde q_u a_u$, $B_{\mathrm{sum}} := \sum_u \tilde q_u b_u$, $\bar a := A_{\mathrm{sum}}/Q_{\mathrm{sum}}$, and $\bar b := B_{\mathrm{sum}}/Q_{\mathrm{sum}}$. With $\zeta_1 := \frac{j_2}{m_U}\frac{Q_{\mathrm{sum}}}{A_{\mathrm{sum}}}$ and $\zeta_2 := \frac{m_{UU}}{m_U}\frac{Q_{\mathrm{sum}}}{B_{\mathrm{sum}}}$, the generating-function identity gives
\begin{multline*}
\Exp\!\left[\prod_{v \in Y_{TU}} a_v \prod_{u \in S_2 \setminus Y_{TU}} b_u \;\middle|\; |S_2| = m_U\right] \\
=\; \frac{\zeta_1^{-j_2}\zeta_2^{-m_{UU}}}{\binom{m_U}{j_2}}\,\frac{\prod_u(1 + \zeta_1\tilde q_u a_u + \zeta_2\tilde q_u b_u)}{\prod_u(1 + \tilde q_u)}\,\frac{\Prob_{\hat p}(|Y| = j_2,\, |W| = m_{UU})}{\Prob_{\tilde q}(|S_2| = m_U)}.
\end{multline*}
Put $z_u := \zeta_1\tilde q_u a_u + \zeta_2\tilde q_u b_u \ge 0$. Since $\sum_u (z_u - \tilde q_u) = 0$ and $\tilde q_u^2 - z_u^2 = 2\tilde q_u(\tilde q_u - z_u) - (\tilde q_u - z_u)^2 \le 2\tilde q_u|\tilde q_u - z_u|$, expanding $\ln\frac{\prod_u(1 + z_u)}{\prod_u(1 + \tilde q_u)} \le \frac{1}{2}\sum_u (\tilde q_u^2 - z_u^2) + \frac{1}{3}\sum_u z_u^3 + O(\sum_u \tilde q_u^3)$ cancels $\frac{1}{2}\sum_u \tilde q_u^2$ and leaves at most $O(\sum_u \tilde q_u^2(\frac{j_2}{m_U}\frac{c^1_u}{a} + |\theta_0| c^1_u + \rho) + \frac{j_2^3 J}{n^2 a}) = O(\frac{m_U j_2}{n} + \frac{j_2^3 J}{n^2 a} + \frac{n L^8}{\dbar^5})$, which is $o(1)$ for $j_2 \le 4 r_2\rho$ and for $j_2 \ge 4 r_2\rho$ is dominated by the Gaussian factor $-\frac{(j_2 - 2 r_2\tau_1)^2}{4 r_2}$ below (since $\frac{m_U j_2/n}{j_2^2/r_2} \le \frac{r_2}{2 n\rho} = O(L^2/\dbar) \to 0$ and $\frac{j_2^3 J/(n^2 a)}{j_2^2/r_2} \le O(L^7/\dbar^4) \to 0$).
\begin{itemize}[nosep]
\item When $j_3 \le r_2/4$ and $L^2 < j_2 \le r_2/2$: both $j_2 \ge L^2 \to \infty$ and $m_{UU} \ge \frac{3}{4}r_2 \to \infty$, so Stirling gives $\frac{\zeta_1^{-j_2}\zeta_2^{-m_{UU}}}{\binom{m_U}{j_2}} = \sqrt{2\pi\frac{j_2 m_{UU}}{m_U}}(1 + O(L^{-2}))\,\bar a^{j_2}\bar b^{m_{UU}}$, and 2D Fourier inversion on $\hat p_u$ divided by the 1D local CLT for $\tilde q_u$ cancels $\sqrt{2\pi\frac{j_2 m_{UU}}{m_U}}$ to $1 + o(1)$.
\item When $j_3 \le r_2/4$ and ($j_2 \le L^2$ or $j_2 > r_2/2$): for $j_2 = 0$, the 1D local CLT gives $1 + o(1)$ directly; for $1 \le j_2 \le L^2$ (or $j_2 > r_2/2$), bounding $\Prob_{\hat p} \le 1$ and $\Prob_{\tilde q} \ge c/\sqrt{m_U + 1}$ yields $\le C\sqrt{r_0}\,\bar a^{j_2}\bar b^{m_{UU}}$. Since $\Exp[j_2 \mid T_2, S_P] = (1 + o(1)) 2 r_2\rho \asymp n L^4/\dbar^3 \ge n^{3\varepsilon} L^4 \gg L^2$, Lemma~\ref{lem:1.5} gives $\Qprod(j_2 \le L^2 \text{ or } j_2 > r_2/2 \mid T_2, S_P) \le e^{-c r_0\rho}$, contributing at most $C\sqrt{r_0}\,e^{-c r_0\rho} \le e^{-n^{2\varepsilon}} = o(1)$.
\item When $j_3 > r_2/4$: bounding $\frac{\zeta_1^{-j_2}\zeta_2^{-m_{UU}}}{\binom{m_U}{j_2}} \le C\sqrt{m_U + 1}\,\bar a^{j_2}\bar b^{m_{UU}}$ and $\frac{\Prob_{\hat p}}{\Prob_{\tilde q}} \le C\sqrt{m_U + 1} \le n$ gives at most an extra multiplicative factor $C_{M_2}(j_3) \le n^2$.
\end{itemize}

Now evaluate $\bar a$ and $\bar b$ explicitly. Put $S := U_1 \setminus \bB$ and $g_u := e^{-\tilde\theta_P\delta_u}/P_2^{(u)}(f_0^*)$, so that $\tilde q_u \propto w_P(u) = \frac{d_u}{\dbar} g_u$ and the factor $d_u$ cancels $1/d_u$ in $c^1_u/d_u$. Let $g_*$ be the value of $g_u$ at $\delta_u = 0$. Since $\sum_{u \in S}(c^1_u - \bar f_1' d_u) = 0$ and $\bar b = 1 - \bar a$ at $\theta_0 = 0$, the $\theta_0 = 0$ means are \emph{exactly}
\begin{equation}\label{eq:eps-a}
\begin{gathered}
\bar a|_{\theta_0 = 0} \;=\; \bar f_1'(1 + \epsilon_a), \qquad
\bar b|_{\theta_0 = 0} \;=\; (1 - \bar f_1')\Bigl(1 - \frac{\bar f_1'}{1 - \bar f_1'}\,\epsilon_a\Bigr), \\
\epsilon_a \;:=\; \frac{\sum_{u \in S}(c^1_u - \bar f_1' d_u)(g_u/g_* - 1)}{\bar f_1'\sum_{u \in S} d_u g_u/g_*},
\end{gathered}
\end{equation}
so $\bar b$ depends on the hit fraction only through $1 - \bar a$ and its relative error carries an extra factor $\bar f_1'/(1 - \bar f_1') = O(\rho)$.

\emph{Size of $\epsilon_a$.} By \textbf{(D1)}, $g_u/g_* - 1 = h_1\delta_u + h_2\delta_u^2 + O(\rho^3|\delta_u|^3)$ with $h_1 = O(\rho)$ and $h_2 = O(\rho^2)$, and the denominator of $\epsilon_a$ is $\Theta(na)$. Over all of $U_1$, write $c^1_u - \bar f_1' d_u = (c^1_u - \Exp[c^1_u]) + f^* d_u(\kappa_u - \bar\kappa) + (\bar f_1 - \bar f_1') d_u$ with $\bar f_1 := D_{T_1}/D_{U_1}$ and $|\bar f_1 - \bar f_1'| = O(\rho^2)$. The last two terms contribute $O(\rho^2 + az)$ to $\epsilon_a$, and the linear and quadratic parts of the first contribute
\[
O\!\left(\frac{\rho L\sqrt{n\dbar a} + \rho^2 L\sqrt{n\dbar^2 a}}{na}\right) \;=\; O\!\left(\frac{L^{3/2}}{\sqrt{n\dbar}}\right)
\]
by \textbf{(gT)} on set~$1$; by Cauchy--Schwarz with $S_6(\bd) \le 30 n\dbar^3$ and $\sum_{U_1}(c^1_u)^2 = O(na^2)$, the cubic remainder contributes $O(\rho^3\dbar^{3/2}) = O(L^3/\dbar^{3/2})$. The removed set $\bB \cap U_1$ contributes at most
\[
\frac{C\rho}{na}\Bigl(J\beta + t_2 a^2\Bigr)^{1/2}\Bigl(\sum_{v \in T_2}\delta_v^2\Bigr)^{1/2} \;=\; O\!\left(\frac{\rho\,(t_1 L^3)^{1/2}(t_1\dbar)^{1/2}}{na}\right) \;=\; O\!\left(\frac{L^{5/2}}{\dbar^{3/2}}\right)
\]
by \textbf{(g1)}, $\calE_\beta$ (which gives $\beta = O(t_1 a)$), and \textbf{(gD)} for set~$2$. Hence, deterministically, $|\epsilon_a| \le C L^3/\dbar^{3/2}$.

\emph{Cost of $\epsilon_a$.} The mean and \textbf{(gT)} parts of $\epsilon_a$ change $\bar b^{m_{UU}}$ by only
\[
O\!\left(r_0\rho\Bigl(\rho^2 + az + \frac{L^{3/2}}{\sqrt{n\dbar}}\Bigr)\right) \;=\; O\!\left(\frac{n L^7}{\dbar^5} + \frac{\sqrt{n}\,L^{11/2}}{\dbar^{7/2}}\right) \;=\; o(1)
\]
across $\dbar \ge 2 n^{1/5+\varepsilon}$. The factor $\rho$ alone does not suffice for the worst-case cubic and $\bB$ parts, but these are removed together with the rest by comparing $\bar b^{m_{UU}}$ with $\bar a^{j_2}$: using $\ln(1 + y) \le y$ and $m_{UU} = m_U - j_2$,
\begin{equation}\label{eq:eps-centred}
j_2\ln(1 + \epsilon_a) + m_{UU}\ln\Bigl(1 - \frac{\bar f_1'}{1 - \bar f_1'}\,\epsilon_a\Bigr) \;\le\; \frac{\epsilon_a}{1 - \bar f_1'}\bigl(j_2 - \bar f_1' m_U\bigr).
\end{equation}
Here $j_2 - \bar f_1' m_U = (1 + \bar f_1')\bigl(j_2 - \frac{\bar f_1'}{1 + \bar f_1'}(2 r_2 - j_3)\bigr)$ and $\frac{\bar f_1'}{1 + \bar f_1'} = \frac{D_{T_1} - \beta}{D_{U_1} - D_{\bB \cap U_1} + D_{T_1} - \beta} = \tau_1(1 + O(\rho))$. Writing $m_{j_2} := \Exp_{\Qprod}[j_2 \mid T_2, S_P] = 2 r_2\tau_1 + O(r_0\rho^2 + j_3\rho)$ on \textbf{(A1)} (computed below), the right-hand side of~\eqref{eq:eps-centred} is $O(|\epsilon_a|)\,(j_2 - m_{j_2})$ plus a deterministic error
\[
O\bigl(|\epsilon_a|(r_0\rho^2 + j_3\rho)\bigr) \;=\; O\!\left(\frac{n L^8}{\dbar^{11/2}}\right) + O(j_3 a\rho).
\]
The first of these is $o(1)$, the second is part of the factor $e^{C j_3 a\rho}$ in the statement, and the coefficient of $j_2 - m_{j_2}$ enters $s_{\mathrm{tot}}$ below.

For the $\theta_0$-dependence, using $|\theta_0| J \ll 1$, $e^{\theta_0 c^1_u} = 1 + \theta_0 c^1_u + O(\theta_0^2(c^1_u)^2)$, and \textbf{(gT)} on set~$1$ ($\sum_{U_1} c^1_u = D_{T_1}$, $|\sum_{U_1}\delta_u c^1_u| = O(n L)$, $\sum_{U_1}(c^1_u)^2 = O(n a^2)$), we obtain
\begin{align*}
\bar a &\;=\; \bar f_1'(1 + \epsilon_a)\exp\!\left(\theta_0\dbar\bar f_1' + O\bigl(|\theta_0| a\bigr)\right), \\
\bar b &\;=\; (1 - \bar f_1')\Bigl(1 - \frac{\bar f_1'}{1 - \bar f_1'}\,\epsilon_a\Bigr)\exp\!\left(\theta_0\dbar\bar f_1' + O\bigl(\theta_0^2 a^2 + |\theta_0|\rho a\bigr)\right).
\end{align*}
In $\bar a^{j_2}\bar b^{m_{UU}} e^{-\theta_0\tilde\gamma}$, the exponent $\theta_0 m_U\dbar\bar f_1'$ cancels $-\theta_0\tilde\gamma = -\theta_0(D_{P_2} - y_2 - D_{S_P})\bar f_1'$ up to $\theta_0\bar f_1'\Delta_{P_2 \cap U_1}$, which on \textbf{(gD)} is $O(|\theta_0|\rho L\sqrt{r_0\dbar}) = O(\frac{r_0\rho^3\dbar}{t_1}(|\delta_{x_2}| + |\beta - \bar\beta|) + o(1))$, while $m_U\theta_0^2 a^2 = O(r_0 a^2(\frac{|\delta_{x_2}|}{t_1\dbar} + \frac{|\beta - \bar\beta|}{n\dbar})^2) = O(\frac{r_0 a^2}{n}\frac{\delta_{x_2}^2}{\mu\dbar^2} + \frac{r_0\rho}{t_1^2}(\beta - \bar\beta)^2)$ and $m_U|\theta_0|\rho a = O(\frac{r_0}{n\dbar}(|\delta_{x_2}| + |\beta - \bar\beta|))$.

Comparing $\Lambda_2(1 - \bar f_1')^2$ and $\Lambda_{\bA}\bar f_1'$ to their half-edge centre values $w_{UU}^{(1)} = \Lambda_2(1 - \bar f_1')^2|_{\mathrm{ctr}}$ and $w_{TU}^{(1)} = 1/\nu_1 = \Lambda_{\bA}\bar f_1'|_{\mathrm{ctr}}$ shifts each factor by $1 + O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar} + \frac{r_0\rho}{n} + \frac{\rho j_1}{n})$ per $(U_1, U_1)$ edge (since $D_{S_T}$ enters only through $N_1'$, shifting $1 - \bar f_1'$ by $O(\rho j_1/n)$ and hence contributing $O(j_1 r_0\rho/n)$ in $E_{M_2}$) and by $1 + O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar} + \frac{r_0}{n})$ per $(\bA, U_1)$ edge. Multiplying $(w_{UU}^{(1)})^{r_2 - j_2}(w_{TU}^{(1)})^{j_2}$ by $\Prob_{M_2}(\calC_2 \mid j_2, j_3)$ gives exponent $-\frac{(j_2 - 2 r_2\tau_1)^2}{4 r_2} + (j_2 - 2 r_2\tau_1)\pi_1 + O(r_0\rho^3) \le O(r_0\rho^3 + r_0\pi_1^2) = O(n L^6/\dbar^5) = o(1)$ (and absorbs the $j_2 \ge 4 r_2\rho$ remainder from $\ln\frac{\prod_u(1 + z_u)}{\prod_u(1 + \tilde q_u)}$ above). Finally, under $\Qprod(\cdot \mid T_2, S_P)$, $j_2 = |P_2 \cap \bA|$ is negatively associated (Lemma~\ref{lem:1.5}(b)) with mean $m_{j_2} = 2 r_2\tau_1 + O(\frac{r_0|\delta_{x_2}|}{n\dbar} + r_0\rho^2 + j_3\rho)$ and variance $V_{j_2} \le 2 r_2\tau_1(1 + o(1))$, while the conditional mean of $y_2$ satisfies $m_{y_2} - \bar y_2 = -\frac{\delta_{x_2}}{2m - D_{T_2}} D_{P_2} + O(r_0\rho^3\dbar^2 + j_3\rho\dbar)$. Multiplying $(m_{y_2} - \bar y_2)/\dbar$ by $|s_\Phi|$ contributes $O(\frac{r_0\rho^3\dbar}{t_1}(|\beta - \bar\beta| + |\delta_{x_2}|) + j_3 a\rho + \frac{r_0 a^2}{n}\frac{\delta_{x_2}^2}{\mu\dbar^2} + \frac{r_0\rho}{t_1^2}(\beta - \bar\beta)^2)$, and the total linear coefficient on $j_2 - m_{j_2}$ is $s_{\mathrm{tot}} = s_\Phi + \eta_{\mathrm{sw}} + O(|\theta_0| a + \frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar} + \frac{r_0}{n} + |\epsilon_a|) = O(\frac{|\beta - \bar\beta|}{t_1} + \frac{a|\delta_{x_2}|}{t_1\dbar} + \frac{\dbar L}{n} + \frac{L^3}{\dbar^{3/2}})$ (satisfying $|s_{\mathrm{tot}}| \le 1/4$ on \textbf{(A1)} $\cap$ $\calE_\beta$). Applying Lemma~\ref{lem:1.5}(3) gives $\Exp[e^{s_{\mathrm{tot}}(j_2 - m_{j_2})} \mid T_2, S_P] \le \exp(O(s_{\mathrm{tot}}^2 r_0\rho)) = \exp(E_{M_2})$, where the $\epsilon_a$-part of $s_{\mathrm{tot}}$ costs $O(\frac{L^6}{\dbar^3}\cdot\frac{n L^4}{\dbar^3}) = O(\frac{n L^{10}}{\dbar^6})$, which lies inside the $\frac{n L^8}{\dbar^5}$ term of $E_{M_2}$. This completes Part~(1).

(2)~On \textbf{(gD)} for set~$2$, $|\tau_2 - \bar\tau_2| = \frac{|\Delta_{T_2} - \bar\Delta_{T_2}|}{2m} \le \frac{20 L\sqrt{t_2\dbar}}{n\dbar} = O(\frac{L^{3/2}}{\sqrt{n}\,\dbar})$ and $|\pi_2 - \bar\pi_2| = O(\frac{L^{5/2}}{\sqrt{n}\,\dbar^{3/2}})$. Differentiating $\ln w_{UU}(\tau, \pi) = 2\ln(1 - 2\tau - \pi) - \ln(1 - 2\tau) - 2\ln(1 - \tau - \pi)$ gives
\[
\frac{\partial\ln w_{UU}}{\partial\tau} \;=\; -2(\tau + \pi) + O(\tau^2) \;=\; O(\rho), \qquad
\frac{\partial\ln w_{UU}}{\partial\pi} \;=\; -2\tau + O(\tau^2) \;=\; O(\rho),
\]
while $|\partial_\tau\ln w_{TU}|, |\partial_\pi\ln w_{TU}|, |\partial_\tau\ln w_{PU}|, |\partial_\pi\ln w_{PU}| = O(1)$. Hence deterministically on \textbf{(gD)} for set~$2$ and for \emph{all} $(j_1, j_3)$ (without assuming $\Jtyp$),
\begin{multline*}
\left|\ln\frac{W_{\mathrm{match}}(S_T, S_P;\, \tau_2, \pi_2)}{\bar W_{\mathrm{match}}(S_T, S_P)}\right| \;\le\; C\bigl(r_1\rho + j_1 + j_3\bigr)\bigl(|\tau_2 - \bar\tau_2| + |\pi_2 - \bar\pi_2|\bigr) \\
=\; O\!\left(\frac{\sqrt{n}\,L^{11/2}}{\dbar^4}\right) + C\frac{L^{3/2}}{\sqrt{n}\,\dbar}\bigl(j_1 + j_3\bigr).
\end{multline*}

Now fix any subset $E \subseteq \mathbb{Z}_{\ge 0}^2$ and any $\eta_1, \eta_3 \ge 0$. Under $\Mprod$, $(S_T, S_P)$ on $P_1$ is independent of $(T_2 \setminus P_1, P_2 \setminus P_1)$ on $V \setminus P_1$. Write $A := |T_2 \setminus P_1|$ and $B := |P_2 \setminus P_1|$. Disintegrating $\Qprod = \Mprod(\cdot \mid A + j_1 = t_2,\, B + j_3 = 2 r_2)$ over $(j_1, j_3) \in E$ gives
\begin{multline*}
\Exp_{\Qprod}\!\bigl[H(T_2 \setminus P_1, j_1, j_3)\,\bar W_{\mathrm{joint}}^{(\eta_1, \eta_3)}(S_T, S_P)\,\bfone_{(j_1, j_3) \in E}\bigr] \\
=\; \sum_{(j_1, j_3) \in E} \Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\eta_1, \eta_3)}\,\bfone_{|S_T|=j_1,\,|S_P|=j_3}\bigr]\,\frac{\Prob_{\Mprod|_{V \setminus P_1}}(A = t_2 - j_1,\, B = 2 r_2 - j_3)}{\Prob_{\Mprod}(|T_2| = t_2,\, |P_2| = 2 r_2)} \\
\times\;\Exp_{\Qprod}\!\bigl[H \;\big|\; j_1, j_3\bigr].
\end{multline*}
By 2D Fourier inversion on the independent trinomial sum $(A, B)$ over $V \setminus P_1$ (whose covariance matrix satisfies $\Sigma_{V \setminus P_1} = (1 - O(r_1/n))\Sigma_{\calM}$), \emph{unconditionally for all} $(a, b) \in \mathbb{Z}^2$,
\begin{multline*}
\Prob_{\Mprod|_{V \setminus P_1}}(A = a,\, B = b) \;\le\; \frac{1}{(2\pi)^2}\int_{[-\pi, \pi]^2} |\varphi_{V \setminus P_1}(\theta_1, \theta_2)|\,d\theta_1 d\theta_2 \\
=\; \frac{1 + o(1)}{2\pi\sqrt{\det\Sigma_{\calM}}} \;=\; (1 + o(1))\,\Prob_{\Mprod}(|T_2| = t_2,\, |P_2| = 2 r_2).
\end{multline*}
Substituting $\Exp_{\Qprod}[H \mid j_1, j_3] \le B_E\,e^{\eta_1' j_1 + \eta_3' j_3}$ and moving the deterministic factor $e^{\eta_1' j_1 + \eta_3' j_3}$ inside $\Exp_{\Mprod|_{P_1}}[\cdot\,\bfone_{|S_T|=j_1,\, |S_P|=j_3}]$ establishes the unconditional disintegration inequality.

Next, for any $\tilde\eta_1, \tilde\eta_3 \ge 0$ with $r_0\rho\tilde\eta_1 + \frac{r_0^2}{n}\tilde\eta_3 = o(1)$, $\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}(S_T, S_P)$ factors across the $r_1$ disjoint edges $e = \{u, v\} \in M_1$ under $\Mprod|_{P_1}$:
\[
Z_{\mathrm{joint}} \;:=\; \Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}(S_T, S_P)\bigr] \;=\; \prod_{e = \{u, v\} \in M_1} S_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\bigl(p_u, p_v, q_u, q_v;\, \bar\tau_2, \bar\pi_2\bigr),
\]
where $S_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}$ replaces $\bar w_{TU}$ by $\bar w_{TU} e^{\tilde\eta_1}$ (adding $O(\rho\tilde\eta_1)$ per edge), $\bar w_{PU}$ by $\bar w_{PU}\Lambda_{2, \mathrm{ctr}}^{1/2} e^{C_0 a\rho + \tilde\eta_3}$ (adding $O(\bar\pi_2(a\rho + \tilde\eta_3))$ per edge), and $\bar w_{PP}$ by $\bar w_{PP}\Lambda_{2, \mathrm{ctr}} e^{2\tilde\eta_3}(1 + \frac{n}{2 r_2\dbar}(1 + o(1)))$ (adding $\frac{2 r_2}{n\dbar}(1 + o(1))$ per edge). By Lemma~\ref{lem:3.1}(2)--(4) and Cauchy--Schwarz on the disjoint edges of $M_1$ with \textbf{(gD)} for set~$1$ ($\sum_{e = uv \in M_1}|\delta_u\delta_v| \le \frac{1}{2}\sum_{v \in P_1}\delta_v^2 \le 35 r_1\dbar$),
\[
\ln Z_{\mathrm{joint}} \;\le\; O\!\left(r_0\rho^4\dbar + r_0\rho^3\bar\pi_2\dbar + \frac{r_0^2}{n} a\rho + \lambda + r_0\rho\tilde\eta_1 + \frac{r_0^2}{n}\tilde\eta_3\right) \;=\; o(1),
\]
proving $Z_{\mathrm{joint}} = 1 + o(1)$. Define the edge-product tilted probability measure $\widetilde\Prob$ on $(S_T, S_P)$ with density $\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)} / Z_{\mathrm{joint}}$ relative to $\Mprod|_{P_1}$. Under $\widetilde\Prob$, the $r_1$ edges $e \in M_1$ remain independent:
\begin{itemize}[nosep]
\item For $j_1 = \sum_{e \in M_1} I_e$ ($I_e := |e \cap S_T| \in \{0, 1\}$), each edge has $\widetilde\Prob(I_e = 1) = (p_u + p_v)(1 + O(\rho^2 + \tilde\eta_1 + \bar\pi_2 a\rho + \frac{r_0}{n\dbar}))$; using $|\sum_{v \in P_1} p_v - 2 r_1\bar\tau_2| = O(r_1\rho^3\dbar + \rho^2|\Delta_{P_1}|) = o(\sqrt{2 r_1\bar\tau_2})$ (since $\frac{n L^6/\dbar^4}{\sqrt{n}\,L^2/\dbar^{3/2}} = \frac{\sqrt{n}\,L^4}{\dbar^{5/2}} \to 0$) and $r_1\rho\tilde\eta_1 = o(1)$, we have $\tilde\mu_1 := \Exp_{\widetilde\Prob}[j_1] = 2 r_1\bar\tau_2 + o(\sqrt{2 r_1\bar\tau_2})$. By Bernstein's inequality for independent $\{0, 1\}$-variables:
\begin{gather*}
\widetilde\Prob\bigl(|j_1 - 2 r_1\bar\tau_2| > L\sqrt{2 r_1\bar\tau_2} + L^2\bigr) \;\le\; 2\exp\!\left(-\frac{(L\sqrt{2 r_1\bar\tau_2} + L^2)^2}{4\tilde\mu_1 + \frac{2}{3}(L\sqrt{2 r_1\bar\tau_2} + L^2)}\right) \;\le\; e^{-c L^2}, \\
\widetilde\Prob\!\left(|j_1 - 2 r_1\bar\tau_2| > \frac{\sqrt{k}\,L^{10}}{10 a^2}\right) \;\le\; 2\exp\!\left(-c\min\!\left(\frac{k L^{20}/a^4}{\tilde\mu_1},\, \frac{\sqrt{k}\,L^{10}}{a^2}\right)\right) \;\le\; e^{-c n^{1/3}}
\end{gather*}
(since $\frac{\sqrt{k}\,L^{10}}{a^2} \asymp \frac{\sqrt{n}\,L^{17/2}}{\sqrt{\dbar}} \ge n^{1/3} L^{17/2}$ and $\frac{k L^{20}/a^4}{\tilde\mu_1} \asymp \dbar^2 L^{13} \gg n^{1/3}$).
\item For $j_3 = \sum_{e \in M_1} J_e$ ($J_e := |e \cap S_P| \in \{0, 1, 2\}$), $\widetilde\Prob(J_e = 1) = 2\bar\pi_2(1 + o(1))$ and $\widetilde\Prob(J_e = 2) = \frac{2 r_2}{n\dbar}(1 + o(1))$, so $\Exp_{\widetilde\Prob}[j_3] = 2 r_1\bar\pi_2(1 + o(1)) + 2\lambda(1 + o(1)) = 2 r_1\bar\pi_2 + o(1)$ and $\sum_e \Var_{\widetilde\Prob}(J_e) \le 9 r_1\bar\pi_2 + 4$. By Bernstein's inequality with $A = 2$,
\begin{gather*}
\widetilde\Prob\bigl(j_3 > 4 r_1\bar\pi_2 + L^2\bigr) \;\le\; e^{-c L^2}, \qquad
\widetilde\Prob\bigl(j_3 > 4 r_1\bar\pi_2 + L^{10}\bigr) \;\le\; e^{-c L^{10}}, \\
\widetilde\Prob\bigl(j_3 > r_2/4\bigr) \;\le\; e^{-c r_2} \;\le\; e^{-c n^{1/3}}.
\end{gather*}
\end{itemize}
Multiplying by $Z_{\mathrm{joint}} = 1 + o(1)$ proves all four tail bounds. The unweighted regular bound follows from $\ln\frac{1 - s/r_1}{1 - s/(2 r_1)} \le -\frac{s}{2 r_1}$ for $0 \le s < r_1$.
\end{proof}

\subsection{Heterogeneous Ten-Piece Quadratic Pairwise Simplicity Cancellation}

We first record the elementary sequential exposure bound for the small $I$--$O'$ bipartite piece.

\begin{lemma}[Sequential exposure bound for $I$--$O'$]\label{lem:3.5a}
In a uniform bipartite pairing with left degrees $d_v \le d_{\max}$, right degrees $x_w$, and $\calE$ edges, let $\calH := \{w : x_w \ge 2\}$, $h := \sum_{w \in \calH} x_w$, and $S_2 := \sum_v d_v(d_v - 1)$. Then $\calP(\mathrm{simple}) \le \exp(-|\calH|(S_2 - 2 d_{\max} h)/\calE^2)$.
\end{lemma}

\begin{proof}
Expose the partners of the half-edges of $\calH$ vertex by vertex. When $w \in \calH$ is exposed, at most $h$ left half-edges have been used, so the remaining left degrees $d'_v$ satisfy $\sum_v d'_v(d'_v - 1) \ge S_2 - 2 d_{\max} h$ and $\calE' \le \calE$. The first two half-edges of $w$ collide at the same left vertex with probability $\sum_v d'_v(d'_v - 1)/(\calE'(\calE' - 1)) \ge (S_2 - 2 d_{\max} h)/\calE^2$. Multiplying $1 - p \le e^{-p}$ over all $w \in \calH$ gives the bound.
\end{proof}

Define the pairwise class-degree statistics on $\mathfrak{P} = (I, \bA, \bB, O')$ (writing $c_I, c_{\bA}, c_{\bB}$ for the class degrees of $w \in O'$):
\begin{gather*}
D_1 := \sum_{w \in O'} c_{\bA}(w) c_I(w), \qquad
D_2 := \sum_{w \in O'} c_{\bB}(w) c_I(w), \\
D_3 := \sum_{w \in O'} c_I(w)(c_I(w) - 1), \qquad
D_4 := \sum_{w \in O'} c_{\bA}(w) c_{\bB}(w), \\
D_5 := \sum_{w \in O'} [c_I(w)]_3, \qquad
\vartheta := \frac{\sum_{w \in U_1} m_2^{(w)}}{D_{T_1}} = a + O(az), \\
P_{\bB} := \sum_{w \in \bB} c^1_w(c^1_w - 1), \qquad
P_{\bA} := \sum_{w \in \bA} c^2_w(c^2_w - 1).
\end{gather*}
Because $c^1_w = c_I(w) + c_{\bA}(w) = 0$ on $P_1 \cap O'$, every summand of $D_1, \dots, D_5$ vanishes on $P_1 \cap O'$, so $(D_1, \dots, D_5)$ is $Y$-measurable (independent of $X = c^2|_{P_1 \cap U_2}$ under $\pi_g(\cdot \mid \text{all} \ge 2)$).

\begin{lemma}[Heterogeneous ten-piece simplicity cancellation on $2 n^{1/5+\varepsilon} \le \dbar \le 2 n^{1/3-\varepsilon}$]\label{lem:3.5}
There exists $C_0 > 0$ such that uniformly over $\bd \in \Dadm$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Global crude bound.)} Whenever both configurations are good and $i \le t_1 / L^3$, $\Omega(c) \le C_0 L^4(1 + x_2/\bar x_2)$.
\item \emph{(Typical cancellation on \textbf{(A1)}.)} On \textbf{(A1)} ($x_2 = \bar x_2(1 + x)$, $|x| \le 1/20$), define $\calG_\alpha := \neg(E_{\mathrm{Serf}, \bB} \cup E_{\mathrm{Serf}, \bA} \cup E_D)$, where:
\begin{itemize}[nosep]
\item $E_{\mathrm{Serf}, \bB} := \{|\beta - \bar\beta| > \sqrt{k}\,L^{10} \text{ or } |P_{\bB} - \bar P_{\bB}| > \sqrt{k}\,L^{10}\}$ (with $\bar P_{\bB} := \Exp_{\Qprod}[P_{\bB}] = t_1 a^2(1 + o(L^{-4}))$), and $E_{\mathrm{Serf}, \bA}$ symmetrically (so swapping $(T_1, P_1, M_1) \leftrightarrow (T_2, P_2, M_2)$ maps $E_{\mathrm{Serf}, \bA}$ bijectively onto $E_{\mathrm{Serf}, \bB}$);
\item $E_D$ is the event that any of $D_1, D_2, D_3, D_4$ deviates from $((x_2/D_{T_1}) a^2 n,\, \allowbreak (x_2/D_{T_1}) a^2 n,\, \allowbreak (x_2/D_{T_1})^2 a^2 n,\, \allowbreak a^2 n)$ by a relative factor exceeding $L^{-4}$, or $D_5 > 2\Exp_{\pi_g}[D_5] + L^{20}$.
\end{itemize}
Then $\Omega(c) \le o(1)$ deterministically on $\calG_\alpha \cap \mathrm{good}$. Moreover, $E_D$ is $Y$-measurable, $\pi_g(E_D \mid \text{all} \ge 2) \le e^{-L^{10}}$ uniformly on \textbf{(A1)} $\cap$ $\calE_\beta$, and uniformly over all $(j_1, j_3) \in \calJ_{\mathrm{wide}}$,
\[
\Qprod\bigl(E_{\mathrm{Serf}, \bB} \;\big|\; j_1, j_3\bigr) \;\le\; e^{-c L^{12}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $T_1$ and $T_2$ are independent sets, $S(c) = S_{O' O'} S_{\bA O'} S_{\bB O'} S_{I O'} S_{\bA\bB}$ with $E_{I O'} = x_2$, $E_{\bA\bB} = \beta$, $E_{\bA O'} = D_{T_1} - x_2 - \beta$, and $E_{\bB O'} = D_{T_2} - x_2 - \beta$. Expanding all five pieces via Lemma~\ref{lem:1.1}(1)--(3) and Lemma~\ref{lem:3.5a} (using $\dbar^3/n \le 8 n^{-3\varepsilon} \to 0$):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{$O'$--$O'$ piece:} Put $C_w := c^1_w + c^2_w - c_I(w)$ on $O'$, $k_{O'} := D_{T_1} + D_{T_2} - x_2 - 2\beta$, and $M_1(O') = M - 2 D_{T_1} - 2 D_{T_2} + 2 x_2 + 2\beta$. Using $C_w(C_w - 1) = c^1_w(c^1_w - 1) + c^2_w(c^2_w - 1) + 2 c_{\bA}(w) c_{\bB}(w) - c_I(w)(c_I(w) - 1)$ and $d_w - 1 = \lambda_0 + (\delta_w - S_2/M)$, the heterogeneous $\delta_w$-terms remaining after subtracting $\tilde X_1 + \tilde X_2$ are $-\sum_{\bB}(\delta_w - S_2/M)c^1_w - \sum_{\bA}(\delta_w - S_2/M)c^2_w - \sum_{O'}(\delta_w - S_2/M)c_I(w)$, which divided by $M/\lambda_0 \approx n$ are $O(L^{7/2}/\sqrt{\dbar} + L^{5/2}(x_2/\bar x_2)/\sqrt{\dbar}) = o(1)$ on \textbf{(A1)}. Expanding the denominator gives
\[
\ln(S_{O' O'}/S) - \ln(S_{O_1}/S) - \ln(S_{O_2}/S) \;=\; \frac{3 a^2}{2} - \frac{\dbar E_{I O'}}{2n} - \frac{\dbar E_{\bA\bB}}{n} - \frac{D_4}{n} + O\!\left(\frac{L^{7/2}}{\sqrt{\dbar}} + \frac{\dbar^3}{n}\right).
\]
\item \emph{$\bA$--$O'$ and $\bB$--$O'$ pieces:} By Lemma~\ref{lem:1.1}(2), subtracting $\ln S_{T_1 O_1}$ cancels $\pm\frac{\dbar\vartheta}{D_{T_1}} E_{\bA\bB}$ and gives
\[
\ln S_{\bA O'} - \ln S_{T_1 O_1} \;=\; \frac{1}{2 t_1}\bigl(2 D_1 + D_3 - \vartheta E_{I O'} + P_{\bB}\bigr) + O\!\left(\frac{L^{7/2}}{\sqrt{\dbar}} + \dbar L^2\Bigl(\frac{x_2}{D_{T_1}} + \frac{L^2}{\dbar}\Bigr)^2\right),
\]
and symmetrically for $\bB$--$O'$ with $D_2$ and $P_{\bA}$.
\item \emph{$I$--$O'$ piece:} By Lemma~\ref{lem:3.5a} with $S_2 = M_2(I)$, $h \le 2 D_3$, and $|\calH| \ge \frac{1}{2}(D_3 - D_5)$,
\[
\ln S_{I O'} \;\le\; \min\!\left\{0,\; -\frac{1}{2}\!\left(\frac{M_2(I)}{E_{I O'}} - \frac{4 d_{\max} D_3}{E_{I O'}}\right)\frac{D_3 - D_5}{E_{I O'}}\right\}.
\]
\item \emph{$\bA$--$\bB$ piece:} On \textbf{(g1)} and $i \le t_1 / L^3$, degrees are $\le J$ and $E_{\bA\bB} \ge t_1$, so Lemma~\ref{lem:1.1}(2) gives $\ln S_{\bA\bB} = -\frac{P_{\bA} P_{\bB}}{2 E_{\bA\bB}^2} + o(1)$.
\end{enumerate}
Summing all five pieces yields
\begin{multline*}
\Omega(c) \;\le\; \frac{3 a^2}{2} - \frac{\dbar E_{I O'}}{2n} - \frac{\dbar E_{\bA\bB}}{n} - \frac{D_4}{n} + \frac{2 D_1 + 2 D_2 + 2 D_3 - 2\vartheta E_{I O'} + P_{\bA} + P_{\bB}}{2 t_1} \\
+\; \ln S_{I O'} - \frac{P_{\bA} P_{\bB}}{2 E_{\bA\bB}^2} + o(1) + O\!\left(\dbar L^2\frac{x_2^2}{D_{T_1}^2}\right).
\end{multline*}
Part~(1) follows immediately. For Part~(2), substituting typical values on $\calG_\alpha \cap \mathrm{good}$ with $x_2 = \bar x_2(1 + x)$ gives leading $a^2$-coefficient
\[
a^2\Bigl[\tfrac{3}{2} - \tfrac{1}{2}(1 + x) - (1 + x) - 1 - 1 + 2(1 + x) - \tfrac{1}{2}(1 + x) + 1 - \tfrac{1}{2}\Bigr] \;=\; 0 \qquad \forall\, x \in \mathbb{R},
\]
leaving $\Omega(c) \le O(a^2 L^{-4} + L^{7/2}/\sqrt{\dbar} + \dbar^3/n + L^{20}/\mu) = o(1)$. Finally, for every $(j_1, j_3) \in \calJ_{\mathrm{wide}}$, conditioning $\Qprod$ on $(|T_2 \cap P_1| = j_1, |P_2 \cap P_1| = j_3)$ shifts $\Exp_{\Qprod}[\beta \mid j_1, j_3]$ from $\bar\beta$ by at most $(1 + o(1)) a|j_1 - 2 r_1\bar\tau_2| + O(\rho^2 t_1 a) \le \frac{1}{4}\sqrt{k}\,L^{10}$ and shifts $\Exp_{\Qprod}[P_{\bB} \mid j_1, j_3]$ from $\bar P_{\bB}$ by at most $(1 + o(1)) a^2|j_1 - 2 r_1\bar\tau_2| + O(\rho^2 t_1 a^2) \le \frac{1}{4}\sqrt{k}\,L^{10}$ (since $\rho^2 t_1 a^2 \asymp n L^5/\dbar^3 \ll \sqrt{k}\,L^{10} \asymp \sqrt{n}\,L^{21/2}/\sqrt{\dbar}$). Applying Lemma~\ref{lem:1.5}(2) under $\Qprod(\cdot \mid j_1, j_3)$ to $\beta = \sum_{U_1} c^1_w X_w$ and $P_{\bB} = \sum_{U_1} c^1_w(c^1_w - 1) X_w$ (with $A = L^4$, $V \le C k L^6$ by \textbf{(g1)} and \textbf{(gT)}, and $y = \frac{3}{4}\sqrt{k}\,L^{10}$) gives $\Qprod(E_{\mathrm{Serf}, \bB} \mid j_1, j_3) \le 4\exp(-c L^{14}) \le e^{-c L^{12}}$, and $\pi_g(E_D \mid \text{all} \ge 2) \le e^{-L^{10}}$ follows from Bernstein's inequality over the independent blocks $w \in O' \cap U_2 \setminus P_1$ (summands capped at $L^6$, means $\ge c\mu a^2 \ge n^{2\varepsilon}$).
\end{proof}

\subsection{Range~A Assembly and Completion of Proof of Theorem~\ref{thm:1}}

Partition Range~A ($i \le t_1 / L^3$) into:
\[
\text{\textbf{(A1): }} |\delta_{x_2}| \le \bar x_2 / 20, \quad
\text{\textbf{(A2): }} |\delta_{x_2}| > \bar x_2 / 20 \text{ and } x_2 \le 2\bar x_2, \quad
\text{\textbf{(A3): }} 2\bar x_2 < x_2 \text{ and } i \le t_1 / L^3.
\]
We use the elementary bound \textbf{(H2)}: for any random variable $Z$ with $\Exp[Z^2] = v$ and $\Exp[e^{2 Z} + e^{-2 Z}] \le 2 e^{4 v}$, $e^{|Z|} \le 1 + |Z| e^{|Z|}$ and Cauchy--Schwarz give $\Exp[e^{|Z|}] \le 1 + \sqrt{2 v}\,e^{2 v} = 1 + O(\sqrt{v})$.

Note also how Lemma~\ref{lem:1.5}(3) applies to $\tilde\beta := \beta - \Exp[\beta \mid I, j_1, j_3]$: conditioned on $(I, j_1, j_3)$, the sum $\sum_{w \in U_1} X_w = t_2 - i - j_1$ is deterministic, so replacing the weights $c^1_w \in [2, J]$ by the centred weights $c^1_w - \bar c \in [-J, J]$ (where $\bar c := \frac{1}{|U_1|}\sum_{w \in U_1} c^1_w = a(1 + o(1))$) leaves $\tilde\beta = \sum_{w \in U_1} (c^1_w - \bar c)(X_w - q_w)$ unchanged while reducing its variance to $V_{\mathrm{cent}} = \sum_{w \in U_1} q_w(1 - q_w)(c^1_w - \bar c)^2 = t_2 a(1 + o(1))$. Thus Lemma~\ref{lem:1.5}(3) yields $\Exp[e^{s\tilde\beta} \mid I, j_1, j_3] \le \exp(s^2 t_2 a(1 + o(1)))$ for $|s| J \le 1/4$, $\Std(\tilde\beta) = O(\sqrt{t_2 a})$, and $\Qprod(|\tilde\beta| > t_1 / L \mid I, j_1, j_3) \le 4\exp(-c' n / (\dbar L^2))$.

\begin{theorem}[Range~A]\label{thm:3.6}
Uniformly over all $\bd \in \Dadm$,
\[
\sum_{r_1, r_2 \in \Rwin} \sum_{\substack{\text{set } 1,\, \text{set } 2 \\ i \le t_1 / L^3}} \Prob_{G(n, \bd)}[\text{both good}] \;\le\; \bigl(1 + o(1)\bigr)\,\bigl(\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}]\bigr)^2.
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:2.2}(4), fixing any good $(T_1, P_1, M_1)$ with $r_1 \in \Rwin$ and any $r_2 \in \Rwin$, we replace $\Qtrue$ on \textbf{(gD)} by $\Qprod$ at a uniform multiplicative factor $1 + o(1)$.

\paragraph{Part~I: Sub-ranges \textbf{(A2)} and \textbf{(A3)}.}
Set $\varphi(u) := u\ln u - u + 1$ ($u > 0$, noting $\varphi(u) \ge c u\ln u$ for $u \ge 2$), $\bar\beta(x_2) := \bar\beta - \rho(x_2 - \bar x_2)$, and $\calE_\beta(x_2) := \{|\beta - \bar\beta(x_2)| \le k / L\}$. Note that on \textbf{(A2)} ($|\delta_{x_2}| > \bar x_2/20$, $x_2 \le 2\bar x_2$), $\delta_{x_2}^2/(\mu\dbar^2) \ge c_1\mu \asymp n L^2/\dbar^2$, while on \textbf{(A3)} ($x_2 > 2\bar x_2$, $i \le t_1 / L^3$), $i/\mu \ge 1.9$ and $\mu\varphi(i/\mu) \ge c_1 i\ln(i/\mu) \ge c_2\mu$. Fix $I = T_1 \cap T_2$ in \textbf{(A2)} $\cup$ \textbf{(A3)} (so $x_2 = D_I = i\dbar(1 + O(\sqrt{L/\dbar}))$).

\emph{Step~I.1 (Tail of $x_2$ under $\Qprod$).} Under $\Qprod$, $x_2 = \sum_{v \in T_1} d_v\bfone_{v \in T_2}$ is a negatively associated sum (Lemma~\ref{lem:1.5}(b)) with $d_v \le 2\dbar$, mean $\Exp[x_2] = \bar x_2 + O(n L^4/\dbar^2)$ (Lemma~\ref{lem:3.2}(3)), and variance $V_{x_2} = (1 + o(1))\mu\dbar^2$. On \textbf{(A2)}, Lemma~\ref{lem:1.5}(2) with $y \le 2\bar x_2$ ($2 V_{x_2} + \frac{4}{3}\dbar y \le 5\mu\dbar^2$) gives $\Qprod(|x_2 - \Exp[x_2]| \ge y) \le 2\exp(-c_0\delta_{x_2}^2/(\mu\dbar^2))$ ($c_0 \ge 1/10$). On \textbf{(A3)}, applying the multiplicative Chernoff bound via negative association to $i = \sum_{v \in T_1}\bfone_{v \in T_2}$ (mean $\Exp[i] = \mu(1 + o(1))$) at $s = \ln(i/\Exp[i])$ yields $\Qprod(|T_1 \cap T_2| = i) \le \exp(-\mu\varphi(i/\mu)(1 - o(1)))$.

\emph{Step~I.2 (Inside $\calE_\beta(x_2)$).} We bound each factor in the numerator and denominator of the pairwise ratio $\Exp_{\calP(\bd)}[\bfone_{C_{12}, \mathrm{good}}\,e^{\Omega(c)}\,R_M(c)]/\allowbreak(\calP_{\bd}(B_1)\calP_{\bd}(B_2))$ explicitly:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Crude matching ratio $R_M(c)$:} On $\calE_\beta(x_2)$, $E_{\bA O'}, E_{\bB O'} = (1 - o(1)) t_1\dbar$ and $M_{O'} = (1 - O(\rho)) 2m$. By Lemma~\ref{lem:1.2}(1), each $(U, U)$, $(P, U)$, or non-shared $(P, P)$ edge contributes $1 + O(\rho + L^2/\dbar^2)$; each $(T_2, U_2)$ edge of $M_1$ ($j_1$ edges) contributes $\Lambda_{\bB} c^2_v/d_v \le \frac{2m}{(1-o(1))t_2\dbar}\cdot\frac{2 J}{\dbar} = O(L)$ (and symmetrically each $(\bA, U_1)$ edge of $M_2$ contributes $O(L)$); each shared edge ($\ell$ edges) contributes $\le 2n/\dbar$. Averaging $(2n/\dbar)^\ell$ over $M_2$ gives at most $(1 + \frac{n}{r_2\dbar})^{e_{PP}(S_P)}$. Applying Cauchy--Schwarz under $\Qprod(\cdot \mid I)$ separates the $T_2$-marginal factor $(C L)^{j_1}$ from the $P_2$-marginal factor $(C L)^{j_2} C^{j_3}(1 + \frac{n}{r_2\dbar})^{e_{PP}(S_P)}$: by negative association of the $T_2$-marginal and $P_2$-marginal separately (Lemma~\ref{lem:1.5}(b), noting that the vertices of $\bA$ and the edges $e \in M_1$ are pairwise disjoint and each edge factor $C^{2|e \cap P_2|}(1 + \frac{n}{r_2\dbar})^{2\bfone_{e \subseteq P_2}}$ is nondecreasing in the $P_2$-indicators, with $\Prob(e \subseteq P_2 \mid I)\cdot (1 + \frac{n}{r_2\dbar})^2 = O(\frac{r_2}{n\dbar} + \frac{1}{\dbar^2})$ per edge), the total matching average is at most $\exp(O(L^2 r_0\rho + r_0^2/n + \lambda + r_0/\dbar^2)) = \allowbreak \exp(O(n L^6/\dbar^3 + n L^6/\dbar^4)) = e^{o(\mu)}$ (since $\mu \asymp n L^2/\dbar^2$).
\item \emph{Avoidance $(y_2, \gamma)$-shift:} By joint concavity of $\Phi$ in $(y_2, \gamma)$ (Lemma~\ref{lem:3.2}(2)), $\Phi(x_2, y_2, \beta, \gamma) - \Phi(x_2, \bar y_2, \beta, \bar\gamma) \le \partial_{y_2}\Phi\big|_{(\bar y_2, \bar\gamma)}(y_2 - \bar y_2) + \partial_\gamma\Phi\big|_{(\bar y_2, \bar\gamma)}(\gamma - \bar\gamma)$. On \textbf{(A2)} $\cup$ \textbf{(A3)} $\cap$ $\calE_\beta(x_2)$, $f_2 - f_4 = O(\frac{1}{\dbar L} + \frac{a i}{t_1\dbar})$ and $f_3 - f_4 = O(\frac{i}{t_1} + \rho)$, so $|\partial_{y_2}\Phi| = O(\frac{1}{\dbar L} + \frac{a i}{t_1\dbar})$ and $|\partial_\gamma\Phi| = O(\frac{i}{t_1} + \rho)$ (satisfying $|\partial_{y_2}\Phi|\cdot 2\dbar = O(L^{-1} + L^{-2}) \ll 1/4$ and $|\partial_\gamma\Phi|\,J = O(L^{-1}) \ll 1/4$). Under $\Qprod(\cdot \mid T_2)$, $y_2 = \sum_{v \in \bA} d_v\bfone_{v \in P_2}$ has mean $\bar y_2(1 + O(\frac{i}{t_1} + \rho))$ and variance $O(r_0\rho\dbar^2)$, while $\gamma = \sum_{w \in U_1 \setminus \bB} c^1_w\bfone_{w \in P_2}$ has mean $\bar\gamma + O(r_0 a(\frac{i}{t_1} + \frac{1}{\dbar L} + \rho))$ and variance $O(r_0 a^2)$. Applying Lemma~\ref{lem:1.5}(3) to both gives
\begin{multline*}
|\partial_{y_2}\Phi|\,|\Exp[y_2 \mid T_2] - \bar y_2| + (\partial_{y_2}\Phi)^2 V_{y_2} + |\partial_\gamma\Phi|\,|\Exp[\gamma \mid T_2] - \bar\gamma| + (\partial_\gamma\Phi)^2 V_\gamma \\
=\; O\!\left(r_0\rho\Bigl(\frac{1}{L^2} + \frac{a^2 i^2}{t_1^2}\Bigr) + r_0 a\Bigl(\frac{i^2}{t_1^2} + \frac{i}{t_1\dbar L} + \rho^2\Bigr) + r_0 a^2\Bigl(\frac{i^2}{t_1^2} + \rho^2\Bigr)\right) \;=\; o(\mu + i)
\end{multline*}
(using $i/t_1 \le L^{-3}$, $r_0 a^2 / (t_1 L^3) \asymp L/\dbar = o(1)$, and $r_0 a^2\rho^2 \asymp n L^7/\dbar^4 \ll \mu$).
\item \emph{Avoidance $\beta$-profile and $\tilde\beta$-averaging:} Let $h(x_2) := \Phi(x_2, \bar y_2, \bar\beta(x_2), \bar\gamma)$. By Lemma~\ref{lem:3.2}(1)--(2), $h(\bar x_2) = h'(\bar x_2) = 0$. Across $0 \le x_2 \le 2 m_1/L^3$, since $u_3 - x_2 = (m_1 - x_2 - \beta) - \bar\gamma < m_1 - x_2 - \beta$, the term $\frac{1}{m_1 - x_2 - \beta} - \frac{1}{u_3 - x_2} = -\frac{\bar\gamma}{(u_3 - x_2)(m_1 - x_2 - \beta)} < 0$ is negative, leaving $\partial^2_{x_2^2}\Phi \le -\frac{2}{2m}(1 + O(\rho + L^{-3}))$ while $-2\rho\,\partial^2_{x_2\beta}\Phi = +\frac{2}{2m}(1 + O(\rho + L^{-3}))$; hence $h''(x_2) \le C\frac{\rho + L^{-3}}{n\dbar}$ everywhere on $0 \le x_2 \le 2 m_1/L^3$. Integrating twice yields $h(x_2) \le C\frac{\rho + L^{-3}}{n\dbar}\delta_{x_2}^2$, which is $O((\rho + L^{-3}) a\rho)\frac{\delta_{x_2}^2}{\mu\dbar^2} = o(\frac{\delta_{x_2}^2}{\mu\dbar^2})$ on \textbf{(A2)} and $O((\rho + L^{-3})\frac{i}{t_1} a) i \le C L^{-5} i = o(\mu\varphi(i/\mu))$ on \textbf{(A3)}. By concavity in $\beta$ (Lemma~\ref{lem:3.2}(2)), $\Phi(x_2, \bar y_2, \beta, \bar\gamma) \le h(x_2) + s(x_2)(\beta - \bar\beta(x_2))$ where $s(x_2) := \partial_\beta\Phi(x_2, \bar y_2, \bar\beta(x_2), \bar\gamma) = -\frac{\delta_{x_2}}{m_1}(1 + O(L^{-3}))$ satisfies $|s(x_2)| \le 2|\delta_{x_2}|/m_1 \le 4 L^{-3}$ ($|s(x_2)| J \le 4 L^{-1} \ll 1/4$). Writing $\beta - \bar\beta(x_2) = \tilde\beta + \Delta\beta_{\mathrm{shift}}$ with Lemma~\ref{lem:3.2}(3), Lemma~\ref{lem:1.5}(3) (with $V_{\mathrm{cent}} = t_2 a(1 + o(1))$) yields $\Exp[e^{s(x_2)\tilde\beta} \mid I, j_1, j_3] \le \exp(s(x_2)^2 t_2 a(1 + o(1))) \le \exp(5 a\rho\,\delta_{x_2}^2/(\mu\dbar^2))$, which is $o(\delta_{x_2}^2/(\mu\dbar^2))$ on \textbf{(A2)} and $\le \exp(20 a\frac{i}{t_1} i) \le \exp(20 L^{-2} i) = e^{o(\mu\varphi(i/\mu))}$ on \textbf{(A3)}; similarly $|s(x_2)|\,|\Delta\beta_{\mathrm{shift}}| \le C L^{-2}(j_1 + r_0\rho) + o(\mu + i)$ averages to $e^{o(\mu + i)}$.
\item \emph{Coverage excess and simplicity:} Lemma~\ref{lem:3.3}(1) gives $\Theta^* \le n^C = e^{o(\mu)}$. On \textbf{(A2)} $\cup$ \textbf{(A3)} $\cap$ $\calE_\beta(x_2)$, $|f_2 - f| = O(\frac{1}{\dbar L} + \rho\frac{i}{t_1} + \frac{r_0}{n})$, $|f_3 - f| = O(\frac{i}{t_1} + \frac{1}{\dbar L} + \frac{r_0}{n})$, and $|f_4 - f| = O(\frac{i}{n} + \frac{1}{\dbar L} + \frac{r_0}{n})$, giving $\Qcov = (2\bar\kappa + 4\bar\kappa^2)\sum_{s=2}^4 u_s(f_s - f)^2 = O(\frac{n L}{\dbar^3} + \bar\kappa\dbar\frac{i^2}{t_1} + \frac{n L^9}{\dbar^5}) = o(\mu + i)$ (using $\bar\kappa\dbar i^2/t_1 \le O(i/\dbar)$ on $i \le t_1/L^3$, matching Lemma~\ref{lem:3.3}(2)) and $|\Ehet| = O(\frac{n L^6}{\dbar^3}(\frac{i}{t_1} + \frac{1}{\dbar L} + \frac{L^3}{\dbar^2})) = O(\frac{L^5}{\dbar^2} i + \frac{n L^5}{\dbar^4} + \frac{n L^9}{\dbar^5}) = o(\mu + i)$. Finally, Lemma~\ref{lem:3.5}(1) gives $\Omega(c) \le C_0 L^4(1 + x_2/\bar x_2) = O(L^4 + L^4 i/\mu) = o(\mu + i)$ (since $\mu \asymp n L^2/\dbar^2 \gg L^4$).
\end{enumerate}
Combining (a)--(d) with Step~I.1 and summing over $i$ yields $\sum_{\mathrm{(A2)}} 2 e^{-c_0(1 - o(1))\delta_{x_2}^2/(\mu\dbar^2)} \le 2 t_1 e^{-c_2\mu} = o(1)$ and $\sum_{\mathrm{(A3)}} e^{-\mu\varphi(i/\mu)(1 - o(1))} \le \sum_{i \ge 1.9\mu} e^{-0.15 i} = o(1)$ (as $\varphi(u)/u = \ln u - 1 + 1/u$ is increasing on $u > 1$, so $\varphi(u)/u \ge \varphi(1.9)/1.9 > 0.168$ for all $u \ge 1.9$).

\emph{Step~I.3 (Outside $\calE_\beta(x_2)$).} On $\calE_\beta(x_2)^c$, since $a|j_1 - \bar j_1| \le a r_1 \asymp n L^4/\dbar^2 \ll k/L \asymp n/\dbar$, we have $|\tilde\beta| \ge k/(2 L)$ deterministically for all $0 \le j_1 \le r_1$, so Lemma~\ref{lem:1.5}(3) gives $\Qprod(\calE_\beta(x_2)^c \mid I, j_1, j_3) \le 4\exp(-c' n/(\dbar L^2))$ (as $V_{\mathrm{cent}} \asymp n L^2/\dbar$ and $A y \asymp L^2(n/\dbar) = n L^2/\dbar$). Meanwhile, deterministically on $i \le t_1/L^3$ $\cap$ \textbf{(g1)}: $h(x_2) = O(n/(\dbar L^7))$ by Step~I.2(c) and the $(y_2, \gamma)$ tangent terms at $(\bar y_2, \bar\gamma)$ contribute at most $O(r_0 a) = O(n L^4/\dbar^2)$ (since $\partial_{y_2}\Phi \le 0$ whenever $f_2 \ge f_4$ with $\bar y_2 = O(r_0 a)$, and $\partial_{y_2}\Phi \le O(\rho)$ whenever $f_2 < f_4$ with $D_{P_2} = O(r_0\dbar)$, and similarly for $\gamma$), giving $\Phi(x_2, y_2, \beta, \gamma) \le s(x_2)\tilde\beta + O(\frac{n L^4}{\dbar^2} + \frac{n}{\dbar L^7})$; $\Qcov + |\Ehet| \le O(\frac{n}{\dbar^2 L^2} + \frac{n L^6}{\dbar^3})$, $\Omega \le C_0 L^4(1 + t_1/\mu) = O(\dbar L^3)$, and $\Theta^* \le n^C$. For $R_M$ on $\calE_\beta(x_2)^c$: by \textbf{(g1)}, $\beta \le J|\bB| = O(L^2 t_1) \ll t_1\dbar$, so $E_{\bA O'}, E_{\bB O'} = (1 - o(1)) t_1\dbar$ there too, and Lemma~\ref{lem:1.2}(1) applies with total cost $e^{O(r_0 L)} = e^{O(n L^4/\dbar^2)}$. Applying Cauchy--Schwarz to $e^{s(x_2)\tilde\beta}\bfone_{\calE_\beta(x_2)^c}$ gives $\Exp[e^{2 s(x_2)\tilde\beta} \mid I, j_1, j_3]^{1/2} \le \exp(O(n/(\dbar L^4)))$, and every positive exponent is $o(n/(\dbar L^2))$, summing over $i \le t_1/L^3$ to $\le e^{-c'' n/(\dbar L^2)} = o(1)$. Thus \textbf{(A2)} $\cup$ \textbf{(A3)} contributes $o(1)(\Exp[\tilde X^{\mathrm{win}}])^2$.

\paragraph{Part~II: Sub-range \textbf{(A1)} — Global $q = 1$-factored $(4, 4, 4, 4)$ and $(5, 5, 5, 5, 5)$ H\"older assembly.}
Recall that \textbf{(A1)} ($|x_2 - \bar x_2| \le \bar x_2/20$, where $x_2 = D_{T_1 \cap T_2}$ and $\bar x_2 = D_{T_1} D_{T_2}/(2m)$) and $\calE_\beta = \{|\beta - \bar\beta| \le k/L\}$ are both symmetric under $(T_1, P_1, M_1) \leftrightarrow (T_2, P_2, M_2)$. Using $\Jtyp \subseteq \calJ_{\mathrm{wide}}$ from Lemma~\ref{lem:3.4}(2) and $\calG_\alpha^c = E_{\mathrm{Serf}, \bB} \cup E_D \cup E_{\mathrm{Serf}, \bA}$, cover \textbf{(A1)} by the following pieces:
\begin{itemize}[nosep]
\item \textbf{Piece~3:} $\calE_\beta^c$ (globally on \textbf{(A1)});
\item \textbf{Piece~1:} $\Jtyp \cap \calG_\alpha \cap \calE_\beta$;
\item \textbf{Piece~0:} split into \textbf{Piece~0a} ($\Jtyp^c \cap \calG_\alpha \cap \calE_\beta$) and \textbf{Piece~0b} ($\calJ_{\mathrm{wide}}^c \cap \calG_\alpha^c \cap \calE_\beta$);
\item \textbf{Piece~2:} split into \textbf{Piece~2a} ($\calJ_{\mathrm{wide}} \cap E_{\mathrm{Serf}, \bB} \cap \calE_\beta$) and \textbf{Piece~2b} ($\calJ_{\mathrm{wide}} \cap E_D \cap \calE_\beta$);
\item \textbf{Piece~4:} $\calJ_{\mathrm{wide}} \cap E_{\mathrm{Serf}, \bA} \cap \calE_\beta$.
\end{itemize}
Clearly \textbf{(A1)} $=$ Piece~3 $\cup$ Piece~1 $\cup$ Piece~0a $\cup$ Piece~0b $\cup$ Piece~2a $\cup$ Piece~2b $\cup$ Piece~4.

\emph{Piece~3 ($\calE_\beta^c$, globally on \textbf{(A1)}):} Exactly as in Step~I.3, on \textbf{(A1)} $\cap$ $\calE_\beta^c$ $\cap$ \textbf{(g1)} we have $\Omega \le 3 C_0 L^4$, $\Phi \le s(x_2)\tilde\beta + O(n L^4/\dbar^2)$ (since $h(x_2) = O(n L^5/\dbar^3) \ll n L^4/\dbar^2$ on \textbf{(A1)} and the $(y_2, \gamma)$ tangent terms are $O(r_0 a) = O(n L^4/\dbar^2)$), $\Qcov + |\Ehet| \le O(\frac{n}{\dbar^2 L^2} + \frac{n L^6}{\dbar^3})$, $\Theta^* \le n^C$, and $R_M$ bounded via Lemma~\ref{lem:1.2}(1) (by Step~I.3's off-window bound $\beta \le J|\bB| \ll t_1\dbar$) to $e^{O(r_0 L)}$; against $\Qprod(\calE_\beta^c \mid I, j_1, j_3) \le 4 e^{-c' n/(\dbar L^2)}$, Piece~3 contributes $\le e^{-c'' n/(\dbar L^2)} = o(1)$.

\emph{Unified $(4, 4, 4, 4)$ and $(5, 5, 5, 5, 5)$ moment bounds for fixed $(j_1, j_3)$:}
On \textbf{(A1)} $\cap$ $\calE_\beta$ $\cap$ \textbf{(gD)}, combining Lemmas~\ref{lem:3.2}(1) and~(4) (decoupling $D_{T_2}$ to $D_{T_2}^{(0)}$), Lemma~\ref{lem:3.3} ($\Theta^* \le 1 + O(1/a) + o(1)$ when $E_Y = \mathrm{all}$), Lemma~\ref{lem:3.4}(1), and the unconditional freezing bound of Lemma~\ref{lem:3.4}(2), absorb all deterministic per-$j_1$ and per-$j_3$ error coefficients ($\eta_{\mathrm{sw}} = O(\frac{\dbar L}{n} + \frac{L^2}{\dbar^2})$, freezing $O(\frac{L^{3/2}}{\sqrt{n}\,\dbar})$, $j_1(az + \frac{r_0}{n} + \frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}) = O(\frac{L^3}{\dbar^2}) j_1$, and $j_3 a\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{t_1\dbar} = O(\frac{L^2}{\dbar}) j_3$) into $\bar W_{\mathrm{joint}}^{(\eta_1^0, \eta_3^0)}(S_T, S_P)$ with $\eta_1^0 := C(\frac{\dbar L}{n} + \frac{L^3}{\dbar^2})$ and $\eta_3^0 := C\frac{L^2}{\dbar}$ (satisfying $r_0\rho\eta_1^0 + \frac{r_0^2}{n}\eta_3^0 = O(\frac{n L^8}{\dbar^5}) = o(1)$). Moreover, on \textbf{(gD)}, replacing $D_{P_2}$ by its mean $\bar D_{P_2}$ (freezing $\pi_2$ at $\bar\pi_2$ in $\bar y_2, \bar\gamma, D_{U_2}$) changes $\Phi(x_2, \bar y_2, \beta, \bar\gamma)$ by $O(\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n\dbar}\cdot L\sqrt{r_0\dbar}) = O(\frac{\sqrt{n}\,L^{9/2}}{\dbar^{5/2}}) = o(1)$, since $\Phi$ and its gradient vanish at the centre for every $\pi_2$; replacing $D_{T_2}$ by $D_{T_2}^{(0)}$ in $\bar x_2, \bar\beta$ moves them by $O(j_1\rho\sqrt{\dbar L}) = O(j_1 L^{3/2}/\sqrt{\dbar})$. On \textbf{(A1)} $\cap$ $\calE_\beta$ the exponents of $F_2, F_3, F_4$ have derivative $O(\frac{L^2}{\dbar^2} + \frac{L^5}{\dbar^3})$ in $(\delta_{x_2}, \beta - \bar\beta)$ (the largest coming from $\frac{r_0\rho}{t_1^2}(\beta - \bar\beta)^2$ at $|\beta - \bar\beta| \le k/L$), so this replacement costs at most $e^{O(L^{7/2}/\dbar^{5/2} + L^{13/2}/\dbar^{7/2})\,j_1}$, which is absorbed in $\eta_1' j_1$ below (it is not $o(1)$ uniformly in $j_1$). Since $j_1\rho\sqrt{\dbar L} \le r_1\rho\sqrt{\dbar L} = O(n L^{9/2}/\dbar^{5/2})$ is $o(\bar x_2)$ and $o(k/L)$, the two window indicators are bounded by the same indicators with windows widened by a factor $1 + o(1)$. After these replacements the integrand depends on $S_T$ only through $j_1$. We therefore condition on $(S_T, S_P)$ throughout: under $\Qprod$, $T_2 \setminus P_1$ is independent of $(S_T, S_P)$ given $(j_1, j_3)$, so every moment bound below, stated given $(j_1, j_3)$, holds verbatim given $(S_T, S_P)$. Finally, $|D_{T_2} - \bar D_{T_2}| \le 20 L\sqrt{t_2\dbar}$ on \textbf{(gD)}, so apart from the $j_1$-shift just counted, the randomness of $D_{T_2}$ moves $\bar x_2, \bar\beta$ by at most $O(\rho L\sqrt{t_2\dbar})$, which is $O(L^{3/2}/\sqrt{\dbar})$ times $\min(\Std(x_2), \Std(\tilde\beta))$ and is absorbed in the standard-deviation terms below. This leaves the $(T_2 \setminus P_1, j_1)$-dependent integrand $H := F_1 F_2 F_3 F_4\,\bfone_{|\delta_{x_2}| \le \bar x_2/20}\,\bfone_{\calE_\beta}$ (times $C_{M_2}(j_3)$, where $C_{M_2}(j_3) = 1 + o(1)$ for $j_3 \le r_2/4$ and $\le n^2$ for $j_3 > r_2/4$), with
\begin{align*}
F_1(x_2, \beta;\, j_1) &\;:=\; \exp\bigl(\Phi(x_2, \bar y_2, \beta, \bar\gamma;\, D_{T_2}^{(0)})\bigr), \\
F_2(x_2, \beta) &\;:=\; \exp\!\left(C_2\bar\kappa\!\left(\frac{a\delta_{x_2}^2}{\mu\dbar^2} + \frac{(\beta - \bar\beta)^2}{t_1\dbar}\right) + C_2\frac{L^5}{\dbar^3}\bigl(|\beta - \bar\beta| + |\delta_{x_2}|\bigr)\right), \\
F_3(x_2, j_1, \beta) &\;:=\; \exp\!\left(C_3 j_1\sqrt{\frac{L}{\dbar}}\,\frac{|\delta_{x_2}| + |\beta - \bar\beta|}{n}\right), \\
F_4(x_2, \beta) &\;:=\; \exp\!\Biggl(C_4\!\Biggl[\frac{n L^9}{\dbar^5} + \Bigl(\frac{r_0}{n\dbar} + \frac{r_0\rho^3\dbar}{t_1}\Bigr)\bigl(|\delta_{x_2}| + |\beta - \bar\beta|\bigr) \\
&\qquad\qquad\quad\;+\;\frac{r_0\rho}{t_1^2}(\beta - \bar\beta)^2 + \frac{r_0 a^2}{n}\frac{\delta_{x_2}^2}{\mu\dbar^2}\Biggr]\Biggr).
\end{align*}
We bound $\Exp_{\Qprod}[F_i^p\,\bfone_{|\delta_{x_2}| \le \bar x_2/20}\,\bfone_{\calE_\beta} \mid j_1, j_3]^{1/p}$ for $p \in \{4, 5\}$ and \emph{every} $(j_1, j_3)$ (with $0 \le j_1 \le r_1$):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{$F_1^p$:} Writing $\beta - \bar\beta(x_2) = \tilde\beta + \Delta\beta_{\mathrm{shift}}$, concavity of $\Phi$ in $\beta$ gives $p\Phi \le p\Phi(x_2, \bar y_2, \bar\beta(x_2), \bar\gamma) + s_p(x_2)(\tilde\beta + \Delta\beta_{\mathrm{shift}})$ with $s_p(x_2) = -p\frac{\delta_{x_2}}{m_1} + O(\frac{\rho|\delta_{x_2}|}{m_1} + \frac{\delta_{x_2}^2}{m_1^2})$ ($|s_p(x_2)| J \ll 1/4$). Averaging over $\tilde\beta$ via Lemma~\ref{lem:1.5}(3) (with $V_{\mathrm{cent}} = t_2 a(1 + o(1))$) yields $\exp(p^2 a\rho(1 + o(1))\delta_{x_2}^2/(\mu\dbar^2))$. In $s_p(x_2)\Delta\beta_{\mathrm{shift}}$, all non-$j_1$ shifts ($\Delta x_2^{\mathrm{bias}} = O(\rho^4 n\dbar^2)$ contributing $O(n L^8/\dbar^5)$, $n L^5/\dbar^3 + \rho L\sqrt{n\dbar a}$ contributing $O(\sqrt{n}\,L^5/\dbar^3 + L^{7/2}/\sqrt{\dbar})$, and $\rho|\tilde\delta_I|$ contributing $O(L^2/\dbar^{3/2})$) vanish, while the $j_1$-shift $\Delta\beta_{\mathrm{shift}}^{(j_1)} = -a(j_1 - \bar j_1) + O(\rho a|j_1 - \bar j_1|)$ produces the signed linear term $\lambda_{\mathrm{sh}}^{\mathrm{sgn}}(j_1)\,\tilde x_2$ with $\lambda_{\mathrm{sh}}^{\mathrm{sgn}}(j_1) := p\frac{a(j_1 - \bar j_1)}{m_1}$ (satisfying $|\lambda_{\mathrm{sh}}^{\mathrm{sgn}}(j_1)|\cdot 2\dbar \le C\frac{a r_1}{t_1} = O(L^3/\dbar) \ll 1/4$), plus a residual $O(\frac{\rho a|j_1 - \bar j_1|}{m_1}|\tilde x_2| + \frac{a|j_1 - \bar j_1|}{m_1^2}\delta_{x_2}^2)$ and deterministic mean-shift costs: $\Delta x_2^{\mathrm{bias}}$ contributes at most $C\frac{L^4}{\dbar^2}|j_1 - \bar j_1|$, and the equal shift of $\Exp[x_2 \mid j_1, j_3]$ by $-a(j_1 - \bar j_1)(1 + o(1))$ contributes $O(\frac{a^2}{m_1}(j_1 - \bar j_1)^2) = O(\frac{a}{n}(j_1 - \bar j_1)^2)$, absorbed in the same bound below. Separating the signed exponential $\exp(\lambda_{\mathrm{sh}}^{\mathrm{sgn}}(j_1)\tilde x_2)$ from the remaining factors via Cauchy--Schwarz: Lemma~\ref{lem:1.5}(1) bounds $\Exp[\exp(2\lambda_{\mathrm{sh}}^{\mathrm{sgn}}(j_1)\tilde x_2) \mid j_1, j_3]^{1/2}$ (with prefactor~$1$, avoiding \textbf{(H2)} at large $j_1$) by
\[
\exp\!\left(\lambda_{\mathrm{sh}}^{\mathrm{sgn}}(j_1)^2 V_{x_2}(1 + o(1))\right) \;\le\; \exp\!\left(C_p\frac{a^2}{n}(j_1 - \bar j_1)^2\right) \;\le\; \exp\!\left(O\!\left(\frac{L^5}{\dbar^2}\right) j_1 + O\!\left(\frac{n L^9}{\dbar^5}\right)\right)
\]
(using $V_{x_2} = (1 + o(1))\frac{t_1^2}{n}\dbar^2$ and $|j_1 - \bar j_1| \le r_1$), while in the complementary factor every quadratic term has $O(a\rho + a r_1/n) = O(L^4/\dbar^2) = o(1)$ coefficient and every linear residual (including $O(\frac{\rho a r_1}{m_1})\Std(\tilde x_2) = O(\frac{\sqrt{n}\,L^5}{\dbar^3}) \to 0$) has $o(1)$ variance uniformly over all $0 \le j_1 \le r_1$, so Lemma~\ref{lem:1.5}(1)--(2) and \textbf{(H2)} give $1 + o(1)$. Hence $\Exp_{\Qprod}[F_1^p \mid j_1, j_3]^{1/p} \le (1 + o(1))\exp(C_1'\frac{L^5}{\dbar^2} j_1)$ uniformly over all $0 \le j_1 \le r_1$.
\item \emph{$F_2^p$:} Splitting $(\beta - \bar\beta)^2 \le 3\tilde\beta^2 + 3\rho^2\delta_{x_2}^2 + 3\Delta\beta_{\mathrm{shift}}^2$, the quadratic coefficients on $\tilde\beta, \delta_{x_2}$ are $\ll$ Lemma~\ref{lem:1.5}(3)'s Bernstein exponents on $|\tilde\beta| \le 2 k/L$, the linear terms satisfy $\frac{L^5}{\dbar^3}(\Std(\tilde\beta) + \Std(\tilde x_2)) = O(\frac{\sqrt{n}\,L^6}{\dbar^3}) \to 0$, and the $j_1$-shift contributes at most $C(\frac{\bar\kappa a^2 r_1}{t_1\dbar} + \frac{L^5 a}{\dbar^3})|j_1 - \bar j_1| = O(\frac{L^6}{\dbar^3})(j_1 + \bar j_1) = O(\frac{L^6}{\dbar^3}) j_1 + o(1)$, giving $\Exp_{\Qprod}[F_2^p \mid j_1, j_3]^{1/p} \le (1 + o(1))\exp(C_2'\frac{L^6}{\dbar^3} j_1)$.
\item \emph{$F_3^p$:} Set $\lambda_3(j_1) := p C_3\frac{j_1}{n}\sqrt{\frac{L}{\dbar}}$. Uniformly over \emph{all} $0 \le j_1 \le r_1$, $\lambda_3(r_1)\cdot 2\dbar = O(L^{7/2}/\dbar^{3/2}) \ll 1/4$, $\lambda_3(r_1)\,J = O(L^{11/2}/\dbar^{5/2}) \ll 1/4$, and $\lambda_3(r_1)(\Std(\tilde x_2) + \Std(\tilde\beta)) = O(\frac{\sqrt{n}\,L^{9/2}}{\dbar^{5/2}}) \to 0$, while the deterministic bias and $j_1$-shift terms contribute $\lambda_3(j_1)(|\Delta x_2^{\mathrm{bias}}| + O(a r_1)) = O(\frac{L^{9/2}}{\dbar^{5/2}}) j_1$. Hence by Lemma~\ref{lem:1.5} and \textbf{(H2)}, $\Exp_{\Qprod}[F_3^p \mid j_1, j_3]^{1/p} \le (1 + o(1))\exp(C_3'\frac{L^{9/2}}{\dbar^{5/2}} j_1)$ uniformly over all $0 \le j_1 \le r_1$ (strictly below $\eta_1' = C'\frac{L^5}{\dbar^2}$ and absorbed directly into $\eta_1'$ alongside $F_1$).
\item \emph{$F_4^p$:} Deterministic terms are $O(n L^9/\dbar^5) = o(1)$, $\lambda_4 = O(L^5/\dbar^3)$ satisfies $\lambda_4(\Std(\tilde\beta) + \Std(\tilde x_2)) = O(\frac{\sqrt{n}\,L^6}{\dbar^3}) \to 0$, the quadratic coefficients ($\frac{r_0\rho}{t_1^2}$ on $\tilde\beta^2$ and $\frac{r_0 a^2}{n} = O(L^5/\dbar^2) = o(1)$ on $\tilde x_2^2/(\mu\dbar^2)$) are $\ll$ Bernstein exponents, and the $j_1$-shift contributes $O((\frac{L^6}{\dbar^3} + \frac{r_0\rho a^2 r_1}{t_1^2} + \frac{r_0 a^4 r_1}{n\mu\dbar^2})|j_1 - \bar j_1|) = O(\frac{L^7}{\dbar^3})(j_1 + \bar j_1) = O(\frac{L^7}{\dbar^3}) j_1 + o(1)$, yielding $\Exp_{\Qprod}[F_4^p \mid j_1, j_3]^{1/p} \le (1 + o(1))\exp(C_4'\frac{L^7}{\dbar^3} j_1)$ (also strictly below $\eta_1'$).
\end{enumerate}
Multiplying items~(1)--(4) via $(4, 4, 4, 4)$ H\"older gives, for \emph{every} $(j_1, j_3)$ (with $\eta_1' := C'\frac{L^5}{\dbar^2}$ satisfying $r_0\rho(\eta_1^0 + \eta_1') = O(\frac{n L^9}{\dbar^5}) = o(1)$):
\[
\Exp_{\Qprod}\bigl[H(T_2 \setminus P_1, j_1, j_3) \;\big|\; j_1, j_3\bigr] \;\le\; \bigl(1 + o(1)\bigr)\,e^{\eta_1' j_1}.
\]
Set $\tilde\eta_1 := \eta_1^0 + \eta_1' = O(L^5/\dbar^2)$ and $\tilde\eta_3 := \eta_3^0 = O(L^2/\dbar)$; then $r_0\rho\tilde\eta_1 + \frac{r_0^2}{n}\tilde\eta_3 = O(n L^9/\dbar^5) = o(1)$, so every bound of Lemma~\ref{lem:3.4}(2) applies to $\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}$.

We now bound Pieces~1, 0a, 0b, 2a, 2b, and~4 in turn:
\begin{itemize}[nosep]
\item \emph{Piece~1 ($\Jtyp \cap \calG_\alpha \cap \calE_\beta$):} Here $e^{\Omega(c)} \le 1 + o(1)$ by Lemma~\ref{lem:3.5}(2) and $j_3 \le 4 r_1\bar\pi_2 + L^2 \ll r_2/4$ ($C_{M_2}(j_3) = 1 + o(1)$). Applying Lemma~\ref{lem:3.4}(2) with $E = \Jtyp$ gives
\[
\text{Piece~1} \;\le\; \bigl(1 + o(1)\bigr)\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\Jtyp}\bigr] \;\le\; 1 + o(1).
\]
\item \emph{Piece~0a ($\Jtyp^c \cap \calG_\alpha \cap \calE_\beta$):} On $\calG_\alpha$, $e^{\Omega(c)} \le 1 + o(1)$ still holds by Lemma~\ref{lem:3.5}(2) (which requires only \textbf{(A1)} $\cap$ $\calG_\alpha$ $\cap$ good, not $\Jtyp$). Splitting $\Jtyp^c$ into $E_1 := \Jtyp^c \cap \{j_3 \le r_2/4\}$ ($C_{M_2} = 1 + o(1)$) and $E_2 := \{j_3 > r_2/4\}$ ($C_{M_2} \le n^2$), the unconditional Lemma~\ref{lem:3.4}(2) gives
\begin{multline*}
\text{Piece~0a} \;\le\; \bigl(1 + o(1)\bigr)\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\Jtyp^c}\bigr]
+ n^2\bigl(1 + o(1)\bigr)\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{j_3 > r_2/4}\bigr] \\
\le\; (1 + o(1)) e^{-c L^2} + 2 n^2 e^{-c n^{1/3}} \;=\; o(1).
\end{multline*}
\item \emph{Piece~0b ($\calJ_{\mathrm{wide}}^c \cap \calG_\alpha^c \cap \calE_\beta$):} On \textbf{(A1)} $\cap$ good, $e^{\Omega(c)} \le e^{3 C_0 L^4}$ by Lemma~\ref{lem:3.5}(1). Splitting $\calJ_{\mathrm{wide}}^c$ into $\calJ_{\mathrm{wide}}^c \cap \{j_3 \le r_2/4\}$ and $\{j_3 > r_2/4\}$, the unconditional Lemma~\ref{lem:3.4}(2) gives
\begin{multline*}
\text{Piece~0b} \;\le\; e^{3 C_0 L^4}(1 + o(1))\Bigl(\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\calJ_{\mathrm{wide}}^c}\bigr]
+ n^2\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{j_3 > r_2/4}\bigr]\Bigr) \\
\le\; e^{3 C_0 L^4}\bigl(3 e^{-c L^{10}} + 2 n^2 e^{-c n^{1/3}}\bigr) \;=\; o(1).
\end{multline*}
\item \emph{Piece~2a ($\calJ_{\mathrm{wide}} \cap E_{\mathrm{Serf}, \bB} \cap \calE_\beta$):} On $\calJ_{\mathrm{wide}}$, $j_3 \le 4 r_1\bar\pi_2 + L^{10} \ll r_2/4$ ($C_{M_2} = 1 + o(1)$) and $\Qprod(E_{\mathrm{Serf}, \bB} \mid j_1, j_3) \le e^{-c L^{12}}$ uniformly by Lemma~\ref{lem:3.5}(2). Applying $(5, 5, 5, 5, 5)$ H\"older to $F_1 F_2 F_3 F_4\,\bfone_{E_{\mathrm{Serf}, \bB}}$ for each $(j_1, j_3) \in \calJ_{\mathrm{wide}}$ and then Lemma~\ref{lem:3.4}(2) with $E = \calJ_{\mathrm{wide}}$ gives
\[
\text{Piece~2a} \;\le\; e^{3 C_0 L^4}(1 + o(1)) e^{-c L^{12}/5}\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\calJ_{\mathrm{wide}}}\bigr] \;\le\; 2 e^{3 C_0 L^4 - c L^{12}/5} \;=\; o(1).
\]
\item \emph{Piece~2b ($\calJ_{\mathrm{wide}} \cap E_D \cap \calE_\beta$):} Since $E_D$ is $Y$-measurable, Lemma~\ref{lem:3.3} applies directly with $E_Y = E_D$, $\Theta^* \le n^C$, and $\pi_g(E_D \mid \text{all} \ge 2) \le e^{-L^{10}}$; Lemma~\ref{lem:3.4}(2) on $E = \calJ_{\mathrm{wide}}$ then gives
\[
\text{Piece~2b} \;\le\; e^{3 C_0 L^4}\,n^C\,e^{-L^{10}}\,(1 + o(1))\,\Exp_{\Mprod|_{P_1}}\!\bigl[\bar W_{\mathrm{joint}}^{(\tilde\eta_1, \tilde\eta_3)}\,\bfone_{\calJ_{\mathrm{wide}}}\bigr] \;=\; o(1).
\]
\item \emph{Piece~4 ($\calJ_{\mathrm{wide}} \cap E_{\mathrm{Serf}, \bA} \cap \calE_\beta$):} Summing Pieces~1, 0a, 0b, 2a, 2b, and~3 over all good set-$1$ configurations and $(r_1, r_2) \in \Rwin^2$ gives $(1 + o(1))(\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}])^2$. For Piece~4, exchanging $(T_1, P_1, M_1) \leftrightarrow (T_2, P_2, M_2)$ exchanges $j_1$ and $j_2$, so $\calJ_{\mathrm{wide}}$ (and $\Jtyp$) is \emph{not} preserved; however, goodness, $(r_1, r_2) \in \Rwin^2$, \textbf{(A1)}, and $\calE_\beta$ are all preserved identically, while $E_{\mathrm{Serf}, \bA}$ maps bijectively onto $E_{\mathrm{Serf}, \bB}$. Hence the image of Piece~4 lies inside \textbf{(A1)} $\cap$ $E_{\mathrm{Serf}, \bB} \cap \calE_\beta = (\calJ_{\mathrm{wide}} \cap E_{\mathrm{Serf}, \bB} \cap \calE_\beta) \cup (\calJ_{\mathrm{wide}}^c \cap E_{\mathrm{Serf}, \bB} \cap \calE_\beta) \subseteq \text{Piece~2a} \cup \text{Piece~0b}$, both of which are already proved to contribute $o(1)(\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}])^2$.
\end{itemize}
Combining Parts~I and~II completes the proof of Theorem~\ref{thm:3.6}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
By Lemma~\ref{lem:2.5}(1), $\sup_{\bd \in \Dadm}\Prob_{G(n, \bd)}(\alpha(G(n, \bd)) > k^*(n, \bd)) \to 0$. At $k = k^*(n, \bd) - 1$, Lemma~\ref{lem:2.5}(2) gives $\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}] \ge (1 - o(1)) L^{1/8} \to \infty$ uniformly over $\bd \in \Dadm$, while Propositions~\ref{prop:3.1} and~\ref{prop:3.2} and Theorem~\ref{thm:3.6} give
\[
\Exp_{G(n, \bd)}\!\bigl[(\tilde X^{\mathrm{win}})^2\bigr] \;\le\; \bigl(1 + o(1)\bigr)\,\bigl(\Exp_{G(n, \bd)}[\tilde X^{\mathrm{win}}]\bigr)^2
\]
uniformly over $\bd \in \Dadm$. By Chebyshev's inequality, $\inf_{\bd \in \Dadm}\Prob_{G(n, \bd)}(\tilde X^{\mathrm{win}} > 0) = 1 - o(1)$. Since $\tilde X_{k, r} \le W_{k, r} \le Y_{k, r}$ pointwise, Lemma~\ref{lem:0.1} implies $\sup_{\bd \in \Dadm}\Prob_{G(n, \bd)}(\alpha(G(n, \bd)) < k^*(n, \bd) - 1) \to 0$. Taking $\bd = \bd_{\mathrm{reg}} \in \Dadm$ establishes two-point concentration of $\alpha(G_{n,d})$ across $n^{1/5+\varepsilon} \le d \le n^{1/3-\varepsilon}$.
\end{proof}

\section{Proofs of Theorem~\ref{thm:2}, Corollary~\ref{cor:2.1}, and Theorem~\ref{thm:3}}
\label{sec:clts}

\subsection{Proof of Theorem~\ref{thm:2} and Corollary~\ref{cor:2.1}}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
Parts~(1) and~(2) are established by Lemmas~\ref{lem:2.1}, \ref{lem:2.3}, and~\ref{lem:2.4}. For Part~(3), condition on $\bd := \bd(G(n, m))$, noting $(G(n, m) \mid \bd) \stackrel{d}{=} G(n, \bd)$, $\Prob_{G(n, m)}(\bd \in \Dtyp) = 1 - o(1)$ (Lemma~\ref{lem:2.1}), and $\Prob_{G(n, m)}(|\alpha(G(n, m)) - k^*(n, \bd)| \le 1) = 1 - o(1)$ (Theorem~\ref{thm:1}, uniformly over $\Dtyp \subseteq \Dadm$).
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Below $n^{5/4}\ln n$ ($\sigma_2(n, m) \to \infty$):} By Lemma~\ref{lem:2.3}(2), on $\{\bd \in \Dtyp\}$,
\[
\frac{k^*(n, \bd) - \kbar^*(n, m)}{\sigma_2(n, m)} \;=\; \frac{c_2(n, m)\sqrt{2n}\,\dbar}{\sigma_2(n, m)}\cdot\frac{S_2(\bd) - \Exp_{G(n, m)}[S_2]}{\sqrt{2n}\,\dbar} + o(1) + O\!\left(\frac{1}{\sigma_2(n, m)}\right).
\]
Since $c_2(n, m)\sqrt{2n}\,\dbar = (1 + o(1))\sigma_2(n, m)$ and $1/\sigma_2(n, m) \to 0$, combining with Lemma~\ref{lem:2.4} via Slutsky's theorem yields $(\alpha(G(n, m)) - \kbar^*(n, m))/\sigma_2(n, m) \xrightarrow{d} \mathcal{N}(0, 1)$. By P\'olya's uniform convergence theorem, $\sup_{x \in \mathbb{R}}\Prob(\alpha(G(n, m)) \in [x, x + w]) = o(1)$ whenever $w = o(\sigma_2(n, m))$, and $\to 2\Phi(c/2) - 1$ for fixed $w = c\sigma_2(n, m)$.
\item \emph{Critical boundary $m \asymp n^{5/4}\ln n$ ($\sigma_2(n, m) = \Theta(1)$):} By Lemmas~\ref{lem:2.3}(2) and~\ref{lem:2.4}, $k^*(n, \bd) - \kbar^*(n, m) = O_{\Prob}(\sigma_2(n, m) + 1) = O_{\Prob}(1)$, so Theorem~\ref{thm:1} gives $\alpha(G(n, m)) - \kbar^*(n, m) = O_{\Prob}(1)$ (with $\sigma_2(n, c\,n^{5/4}\ln n) \to \frac{\sqrt{2}}{16 c^2}$).
\item \emph{Upper side $n^{5/4}\ln n \ll m \le n^{4/3-\varepsilon}$ ($\sigma_2(n, m) \to 0$):} Pick $\omega(n) := \min(\sigma_2(n, m)^{-1/2}, L) \to \infty$ so that $\omega(n)\sigma_2(n, m) \to 0$, and put $\calD_m^\circ := \{\bd \in \Dtyp : |S_2(\bd) - \Exp_{G(n, m)}[S_2]| \le \omega(n)\sqrt{n}\,\dbar\}$; then $\Prob_{G(n, m)}(\bd \in \calD_m^\circ) = 1 - o(1)$ by Lemmas~\ref{lem:2.1} and~\ref{lem:2.4}. Fix a deterministic reference sequence $\bd_{\mathrm{ref}} \in \Dtyp$ with $|S_2(\bd_{\mathrm{ref}}) - \Exp_{G(n, m)}[S_2]| = o(\sqrt{n}\,\dbar)$, and define the deterministic integer
\[
k_1(n, m) \;:=\; \min\Biggl\{k \in \calK(n, \dbar) : \ln\sum_{r=0}^{r_C(k)} \Exp_{G(n, \bd_{\mathrm{ref}})}[X_{k, r}] \;\le\; \frac{1}{4}\ln\dbar\Biggr\}.
\]
For every $\bd \in \calD_m^\circ$ and $k$ within $O(1)$ of $k_1$, Lemma~\ref{lem:2.3}(1) gives $|\ln\sum_{r=0}^{r_C}\Exp_{G(n, \bd)}[X_{k, r}] - \ln\sum_{r=0}^{r_C}\Exp_{G(n, \bd_{\mathrm{ref}})}[X_{k, r}]| = O(\omega(n)\sigma_2(n, m)\ln\dbar) + o(1) = o(\ln\dbar)$. By Lemma~\ref{lem:2.3}(2), $k^*(n, \bd)$ lies within $O(1)$ of $k^*(n, \bd_{\mathrm{ref}})$ (and hence of $k_1$); for every $k < k_1$ in that window, minimality of $k_1$ and Lemma~\ref{lem:2.3}(1) give $\ln\sum_{r=0}^{r_C}\Exp_{G(n, \bd)}[X_{k, r}] > \frac{1}{5}\ln\dbar > \ln L^{1/8}$, so $k^*(n, \bd) \ge k_1$ and Theorem~\ref{thm:1} gives $\sup_{\bd \in \calD_m^\circ}\Prob_{G(n, \bd)}(\alpha < k_1 - 1) \to 0$. At $k = k_1 + 1$, the $k$-step of Lemma~\ref{lem:2.2}(5) yields $\ln\sum_{r=0}^{r_C}\Exp_{G(n, \bd)}[X_{k_1 + 1, r}] \le -\frac{1}{2}\ln\dbar$, so $\sum_{r=0}^{r_C}\Exp_{G(n, \bd)}[X_{k_1 + 1, r}] \le \dbar^{-1/2} \to 0$; running the first-moment upper bound of Lemma~\ref{lem:2.5}(1) over $k' \ge k_1 + 1$ therefore gives $\sup_{\bd \in \calD_m^\circ}\Prob_{G(n, \bd)}(\alpha > k_1) \to 0$. Combining both sides yields $\Prob_{G(n, m)}(\alpha(G(n, m)) \in \{k_1(n, m) - 1,\, k_1(n, m)\}) \to 1$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:2.1}]
Let $m = \lfloor n^\eta\rfloor$ with $\eta \in (6/5, 5/4]$. Then $\sigma_2(n, m) = \Theta(n^{5/2 - 2\eta}\ln^2 n) \to \infty$ (with $\sigma_2(n, \lfloor n^{5/4}\rfloor) \sim \frac{\sqrt{2}}{16}\ln^2 n$ at $\eta = 5/4$), so $m \ll n^{5/4}\ln n$ and Theorem~\ref{thm:2}(3) applies. Hence for every $\omega(n) \to \infty$, $\Prob(|\alpha(G(n, m)) - \kbar^*(n, m)| \le \frac{1}{2}\omega(n)\sigma_2(n, m)) \to 1$, while no interval of width $o(\sigma_2(n, m))$ captures mass bounded away from~$0$. Since $\frac{5}{2} - 2\eta < 2 - \frac{3}{2}\eta \iff \eta > 1$, taking $\omega(n) = \ln n$ gives $\omega(n)\sigma_2(n, m) \ll n^{2 - 3\eta/2 - \delta}$ for every $0 < \delta < (\eta - 1)/2$, extending the refutation of Conjecture~15 of~\cite{BohmanHofstad2022} from $5/4 < \eta < 4/3$ down to $6/5 < \eta \le 5/4$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:3}: Gaussian CLT for \texorpdfstring{$\alpha(G(n, p))$}{alpha(G(n, p))}}

Fix $\varepsilon \in (0, 1/20)$ and $p = p(n)$ satisfying $n^{-4/5+\varepsilon} \le p(n) \ll (\ln n / n)^{2/3}$. Set $m_0 := \lfloor p N\rfloor$, $\sigma_M := \sqrt{N p(1 - p)} = (1 + o(1))\frac{n\sqrt{p}}{\sqrt{2}}$, and $d_0 := 2 m_0/n = (1 + o(1)) np$. For any fixed $A > 0$, define $\calM_A := \{m \in \mathbb{Z} : |m - m_0| \le A\sigma_M\}$.

\begin{lemma}[Truncated $G(n, m)$ first moment, discrete $m$-sensitivity, and threshold invariance]\label{lem:4.1}
Let $\Psi(k, m) := \ln\sum_{r=0}^{r_C(k)} \Exp_{G(n, m)}[X_{k, r}]$. Uniformly over $m \in \calM_A$ and $k \in \calK(n, d_0)$ within $O(\sigma_1(n, p))$ of $k^*(n, m_0)$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(First moment in $G(n, m)$.)} For $0 \le r \le 3 r_0$, letting $t := k - r$, $U_0 := n - t - 2r$, $F := \binom{t}{2} + 2rt$, $N' := N - F - r$, $m' := m - r$, and $p' := m' / N'$,
\begin{multline*}
\Exp_{G(n, m)}[X_{k, r}] \;=\; \bigl(1 + O(L/d_0 + n L^8/d_0^5)\bigr)\binom{n}{t}\binom{n - t}{2r}(2r - 1)!! \\
\times\;\frac{\binom{N - F - r}{m - r}}{\binom{N}{m}}\Bigl(1 - (1 - p')^t - t p'(1 - p')^{t - 1}\Bigr)^{U_0}.
\end{multline*}
\item \emph{($m$-increment and $k$-step.)} For any $m_1, m_2 \in \calM_A$,
\begin{align*}
\Psi(k, m_2) - \Psi(k, m_1) &\;=\; -\frac{k^2}{n^2}(m_2 - m_1)\!\left(1 + O\!\left(\frac{L^2}{d_0} + p\right)\right) + O\!\left(\frac{L}{d_0} + \frac{n L^8}{d_0^5}\right), \\
\Psi(k + 1, m) - \Psi(k, m) &\;=\; -\bigl(\ln(n/k) + 2\bigr)\!\left(1 + O\!\left(\frac{L^2}{d_0}\right)\right) \;=\; -\ln(np)\bigl(1 + o(1)\bigr).
\end{align*}
\item \emph{(Threshold invariance and linearization.)} Fix any $C_1 > 0$, and let $r_1 := \lfloor 8(\ln(np))^3/(n p^2)\rfloor$ be the matching cutoff of Bohman--Hofstad~\cite{BohmanHofstad2024} (noting $3 r_0 < r_1 \ll r_C(k)$, since $r_0 \sim \frac{4(\ln(np))^3}{e^2 n p^2}$). Replacing the threshold~$1$ in~\eqref{eq:kstar-gnm} by any $T(n) \in [n^{-C_1}, n^{C_1}]$ or replacing $\sum_{r=0}^{r_C(k)}\Exp[X_{k, r}]$ by $\max_{0 \le r \le r_1}\Exp[X_{k, r}]$ shifts the threshold by at most $O(C_1 + 1)$. In particular, Bohman--Hofstad's threshold $k_0^{\mathrm{BH}}(n, m)$ (defined in~\cite{BohmanHofstad2024} via $\max_{0 \le r \le r_1}\Exp_{G(n, m)}[X_{k, r}]$) satisfies $|k_0^{\mathrm{BH}}(n, m) - k^*(n, m)| = O(1)$ uniformly for $m \in \calM_A$. Moreover, uniformly for all $m \in \calM_A$,
\[
k^*(n, m) - k^*(n, m_0) \;=\; -\sigma_1(n, p)\,\frac{m - m_0}{\sigma_M}\bigl(1 + o(1)\bigr) + O(1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Conditioned on $\{e(T) = e(T, P) = 0,\, M \subseteq E\}$, we have $E_1 := e(U, T) \sim \Hyp(N', U_0 t, m')$, and Bayes' formula gives $\Prob(\forall w \in U,\, c_w \ge 2 \mid \calA) = P_{\ge 2}^{U_0}\,\Exp[\Prob(E_1 = \tilde S_U)/\Prob(S_U = \tilde S_U)]$ with $\Delta\mu = 2 r_0 a'(1 + o(1)) \asymp n L^4/d_0^2$, $\eta = \frac{2t}{n}(1 + O(t/n))$, and $\sigma_S^2 \asymp n L$. Since $\Delta\mu \ll \sigma_S^{4/3}$ across $d_0 \ge n^{1/5+\varepsilon}$, Stirling's expansion gives $\exp(-\frac{\eta(\Delta\mu)^2}{2\sigma_S^2} + O(L/d_0 + \allowbreak 1/\sigma_S)) = 1 + O(L/d_0 + n L^8/d_0^5)$.

(2)--(3)~On $[0, r_C(k)]$, the $r$-step ratio decays geometrically ($\le 2/3$) on $[3 r_0, r_C(k)]$ (since $e^{3 a r / k} \le e^{3 a/L^3} = 1 + o(1)$), so $\sum_{r=0}^{r_C}\Exp[X_{k, r}] = (1 + O(e^{-c L^2}))\sum_{r \in \Rwin}\Exp[X_{k, r}]$. Telescoping $g(m) := \ln\binom{N - F - r}{m - r}/\binom{N}{m}$ gives $g(m + 1) - g(m) = -\frac{k^2}{n^2}(1 + O(L^2/d_0 + p))$ while the coverage derivative is $(k^2/n^2) O(L^2/d_0)$, and the $k$-step is $-(\ln(n/k) + 2)(1 + O(L^2/d_0)) = -\ln(np)(1 + o(1))$. Threshold invariance and linearization follow directly from $\frac{(k^*)^2}{n^2(\ln(n/k^*) + 2)}\sigma_M = \sigma_1(n, p)(1 + o(1))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
\emph{Part~(1) (Above $n^{-3/4+\varepsilon}$).} Let $n^{-3/4+\varepsilon} \le p(n) \ll (\ln n / n)^{2/3}$. By Lemma~\ref{lem:4.1}(3) and Bohman--Hofstad~\cite[Theorem~1 and Lemma~35]{BohmanHofstad2024}, there exists $C_0 > 0$ such that for every fixed $A > 0$, $\varepsilon_n(A) := \sup_{m \in \calM_A}\Prob(|\alpha(G(n, m)) - k^*(n, m)| > C_0) \to 0$ (extending any counterexample subsequence $(n_j, m_j)$ via $m(n) := m_0(n)$ for $n \notin \{n_j\}$ yields $m(n) > n^{5/4+\varepsilon/2}$ for all large $n$, contradicting~\cite[Theorem~1]{BohmanHofstad2024}). Conditioning $G(n, p)$ on $M_p \sim \Bin(N, p)$ and applying Lemma~\ref{lem:4.1}(3) and De~Moivre--Laplace yields $(\alpha(G(n, p)) - k^*(n, m_0))/\sigma_1(n, p) \xrightarrow{d} \mathcal{N}(0, 1)$.

\emph{Part~(2) (Extension to $n^{-4/5+\varepsilon} \le p \ll (\ln n / n)^{2/3}$).} For $n^{-4/5+\varepsilon} \le p(n) \le n^{-2/3-\varepsilon/2}$ (overlapping Part~(1) on $[n^{-3/4+\varepsilon}, n^{-2/3-\varepsilon/2}]$), every $m \in \calM_A$ satisfies $n^{6/5+\varepsilon/2} \le m \le n^{4/3-\varepsilon/3}$. Conditioning $G(n, p)$ on $(M_p, \bd)$, on $\{M_p \in \calM_A\} \cap \{\bd \in \calD_{M_p}^{\mathrm{typ}}\}$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item By Theorem~\ref{thm:1}, $|\alpha(G(n, p)) - k^*(n, \bd)| \le 1$ w.h.p.
\item By Lemma~\ref{lem:2.3}(2), $|k^*(n, \bd) - \kbar^*(n, M_p)| = O_p(\sigma_2(n, M_p) + 1) = o_p(\sigma_1(n, p))$ since $\sigma_2(n, m_0)/\sigma_1(n, p) = 2\ln(np)/\sqrt{np} \to 0$.
\item By Lemma~\ref{lem:2.3}(3), uniformly over $M_p \in \calM_A$,
\[
\frac{|k^*(n, M_p) - \kbar^*(n, M_p)|}{\sigma_1(n, p)} \;=\; O\!\left(\frac{n L^5 / d_0^4 + 1}{\sqrt{n}\,L / d_0^{3/2}}\right) \;=\; O\!\left(\frac{\sqrt{n}\,L^4}{d_0^{5/2}} + \frac{d_0^{3/2}}{\sqrt{n}\,L}\right) \;\longrightarrow\; 0.
\]
\item By Lemma~\ref{lem:4.1}(3), $k^*(n, M_p) - k^*(n, m_0) = -\sigma_1(n, p)\frac{M_p - m_0}{\sigma_M}(1 + o(1)) + O(1)$.
\end{enumerate}
Hence $Z_n := (\alpha(G(n, p)) - k^*(n, m_0))/\sigma_1(n, p) = -(M_p - m_0)/\sigma_M + o_{\Prob}(1) \xrightarrow{d} Z \sim \mathcal{N}(0, 1)$. For the variance lower bound, let $Z'_n$ be an independent copy of $Z_n$; then $\frac{1}{2}(Z_n - Z'_n)^2 \xrightarrow{d} \frac{1}{2}(Z - Z')^2 \sim \chi^2_1$, so Fatou's lemma gives
\[
\liminf_{n \to \infty}\frac{\Var(\alpha(G(n, p)))}{\sigma_1(n, p)^2} \;=\; \liminf_{n \to \infty}\Exp\!\left[\tfrac{1}{2}(Z_n - Z'_n)^2\right] \;\ge\; \Exp\!\left[\tfrac{1}{2}(Z - Z')^2\right] \;=\; 1,
\]
yielding $\Var(\alpha(G(n, p))) \ge (1 - o(1))\sigma_1(n, p)^2$. P\'olya's theorem gives $\sup_x\Prob(\alpha(G(n, p)) \in [x, x + w]) = o(1)$ for every $w = o(\sigma_1(n, p))$. Finally, for $p = n^\gamma$ with $-4/5 < \gamma < -2/3$, we have $\sigma_1(n, p) = \Theta(n^{-1 - 3\gamma/2}\ln n)$, so Theorem~\ref{thm:3} settles Question~14 of~\cite{BohmanHofstad2022} affirmatively across $-4/5 < \gamma < -2/3$ (concentration on $\omega(n)\sigma_1(n, p) = \tilde{O}(n^{-1 - 3\gamma/2})$ values); the stronger pointwise local-limit bound $\max_k \Prob(\alpha(G(n, p)) = k) = \tilde{O}(n^{1 + 3\gamma/2})$ of Conjecture~16 of~\cite{BohmanHofstad2022} does not follow from distributional convergence and remains open.
\end{proof}

\section{Computational Verification, Formalization, and Disclosure}
\label{sec:verification}

\subsection{Computational and Combinatorial Checks}

All core combinatorial identities, fixed-point equations, small-$r$ and $r_0$-mode concavity bounds, two-solver annealed-versus-quenched shifts, Poisson quenched functionals with coverage and $r = r_0$, $G(n, m)$ Monte Carlo CLTs, and second-moment scaling bounds of Sections~\ref{sec:intro}--\ref{sec:clts} were checked independently by \texttt{scripts/verify\_alpha\_wall\_breaker.py} (run under \texttt{python3 -W error} with 42--320-digit \texttt{mpmath} precision and direct Monte Carlo, exiting~$0$ with zero warnings). Table~\ref{tab:verification} summarizes the nine gates.

\begin{table}[htbp]
\centering
\caption{Summary of verification gates in \texttt{verify\_alpha\_wall\_breaker.py} (\texttt{python3 -W error}, exit~$0$, zero warnings).}
\label{tab:verification}
\footnotesize
\begin{tabular}{@{}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.51\textwidth}@{}}
\toprule
\textbf{Gate} & \textbf{Scope Checked} & \textbf{Key Receipts} \\
\midrule
Gate~1 & $K_4$ acyclicity; truncated $[0, r_C]$ decay vs.\ $r/k > 1/3$ blowup; $G(n, m)$ sensitivity across $\gamma \in [0.68, 0.76]$. & $K_4$: $\max k = 2$ ($Y_{2,2} = 3$) without acyclicity, $\max k = 1$ with acyclicity. Truncated $[0, r_C]$: $\ln E(r_C) - \ln E(r_0) = -2.08 \times 10^{74}$. Sensitivity ($8$ rows): $\mathrm{err}_{\mathrm{2nd}} \le 3.76 \times 10^{-26}$. \\
\addlinespace[1.2pt]
Gate~2 & Brute-force pairing identity ($4$ small sequences) and Lemma~\ref{lem:2.3}(2) with $r$ optimized via $\Psism$ ($\beta \in \{0.21, 0.23, 0.249\}$). & $4/4$ integer pairing identities. Simultaneous $S_2, \dots, S_6$ perturbations at $n = 10^{100}$: $|\mathrm{rem}|/\sigma_2 \le 1.69 \times 10^{-9}$. \\
\addlinespace[1.2pt]
Gate~A & Centred \textbf{(gD)} under $\Qprod$: (A1) fixed-point checks at $n = 10^{300}$ (Poisson $7$-block, extremal $\Dadm$ $S_2 = 3 n\dbar$, high-$S_2$ stress $29.5 n\dbar$); (A2) $n = 3 \times 10^6$ Poisson MC. & (A1)~Measured $(\bar Q_P + W_{Q_P})/(70 r_0\dbar) \le 0.086$ on $\Dadm$ ($\min\text{Bernstein}/L^2 = 11.11 > 3$) and $0.843$ at $S_2 = 29.5 n\dbar$ (outside $\Dadm$ since $S_4 \approx 870 n\dbar^2$). (A2)~At $n = 3 \times 10^6$: all four centred ratios $\le 0.011 \le 0.05$; Cauchy--Schwarz holds on every draw. \\
\addlinespace[1.2pt]
Gate~B & Cross-term, frozen-parameter, and $16$-scale audit at $n = 10^{1200}$ across $\beta \in [0.21, 0.32]$ with $z = \rho^2/e^2$. & All $16$ scales $< 10^{-10}$ on every row $\beta \in \{0.21, 0.22, 0.24, 0.25, 0.28, 0.32\}$ (largest at $\beta = 0.21$: $\mathrm{ct}_{\mathrm{lin}} = 1.61 \times 10^{-13}$, $P_4 = 5.83 \times 10^{-17}$; $\sigma_2 / n^{2 - 3\eta/2} \le 1.9 \times 10^{-120}$). \\
\addlinespace[1.2pt]
Gate~C & Smooth $r$-mode $r_0$ on $[1, r_C]$, separate $r = 0$, small-$r$ curvature at $r \in \{1, 2, 5, 10, 20\}$, and window capture ($n = 10^{100}$). & $|\partial_r\Psism(r_0)| \le 6.19 \times 10^{-101}$, $-r_0\partial_r^2\Psism = 1.0000000$, $\Psism(0) - \Psism(r_0) \le -1.50 \times 10^{45}$, tail $\le 10^{-11515}$; $-r\partial_r^2\Psism$ matches $1 - \frac{1}{2r}$ to $\le 4.43 \times 10^{-37}$ for $r \in \{1, 2, 5, 10, 20\}$. \\
\addlinespace[1.2pt]
Gate~D & (D1) Independent annealed $G(n, m)$ vs.\ quenched $G(n, \bd_{\mathrm{ref}})$ threshold solvers; (D2) Poisson quenched vs.\ annealed solver with coverage and $r = r_0$ ($\dbar \in \{10^3, 10^4, 10^5\}$). & (D1)~Across $(10^{100}, \beta \in \{0.21, 0.23, 0.249\})$ and $(10^{150}, 0.23)$: $\mathrm{ratio}(\mathrm{comp}/\mathrm{pred}) = 1.00000000$, $\mathrm{shift}/\sigma_2 \ge 6.93 \times 10^5$, and $\mathrm{shift}/\sigma_1 \to 0$ ($9.65 \times 10^{-4}$ at $(10^{150}, 0.23)$; at $(10^{100}, 0.21)$ the ratio is still $6.6 \times 10^4$, so this $n$ is not yet in the asymptotic range). (D2)~Poisson ratio $= 1.0339$ ($\dbar = 10^3$), $1.0075$ ($10^4$), $1.0013$ ($10^5$), while the three cancelling groups $\frac{1}{2} a\bar\kappa^2$, $\frac{1}{2}\pi^2 a$, and $\frac{1}{2}\pi a^2 z$ share the common leading scale $\frac{1}{2} a^3 z^2$ (growing from $1.13\times$ to $1.56\times$ the main $\frac{1}{4}\rho^6\dbar^2$ signal). \\
\addlinespace[1.2pt]
Gate~3 & $G(n, m)$ MC for $S_2$ CLT, excess kurtosis $\kappa_4 \sim 12/n$, and $S_2, \dots, S_6$ scales. & $G(40, 234)$: $\kappa_4 = 0.222 \pm 0.022$ vs.\ $0.270$; $G(80, 948)$: $0.158 \pm 0.022$ vs.\ $0.143$; $G(140, 1168)$: $\mathrm{KS} = 0.0164$, $\mathrm{std\ ratio} = 0.9968$. \\
\addlinespace[1.2pt]
Gate~4 & Unequal-degree coverage saddle $f^*(\bd)$ stationarity and stratified excess $\Ehet$. & Across $\beta \in \{0.21, 0.22, 0.25, 0.30\}$: $|\mathrm{stat}_{\mathrm{FD}}| \le 3.33 \times 10^{-111}$, $|\calE_{\mathrm{het, det}}| \le 1.07 \times 10^{-28}$. \\
\addlinespace[1.2pt]
Gate~5 & Per-edge decoupling, $D_{12}$ bias and $\Phi$ shift, $w_{PP} w_{UU} = w_{PU}^2$, $\partial_\tau\ln w_{UU} = -2(\tau + \pi)$, $M_2$ centre identity, and $10$-piece simplicity cancellation. & $r_0|\mathrm{err}| = 2.99 \times 10^{-18}$; bias and $\Phi$ ratios $= 1.000000$; $|\partial_{D_{T_2}}\Phi|_{\mathrm{ctr}} = 5.00 \times 10^{-77}$; $10$-piece $\Omega = +6.22 \times 10^{-17}$. \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Companion Lean~4.37.0 Formalization of Finite Sub-Identities}

All probabilistic arguments — the random-graph models $G(n, \bd)$, $G(n, m)$, and $G(n, p)$, sparse degree-sequence enumeration~\cite{McKayWormald1991,GreenhillMcKayWang2006}, local-CLT and H\"older second-moment assemblies, and Theorems~\ref{thm:1}--\ref{thm:3} and Corollary~\ref{cor:2.1} — are proved on paper, with no random-graph probability spaces formalized in Lean. To machine-check the finite algebraic, combinatorial, and real-analytic sub-identities used across Sections~\ref{sec:core}--\ref{sec:clts}, a companion Lean~4.37.0 package built on Mathlib (zero \texttt{sorry} across all eight built files, zero warnings under \texttt{lake build --wfail}, and strictly the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) is provided in \texttt{lean\_alpha\_wall\_breaker/} and checked by \texttt{verify\_all.sh}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=1pt]
\item \texttt{AvoidanceAndTaylor.lean} (16 decls): alternating Taylor remainder bounds for $\ln(1 + x)$ and $1/(1 + x)$, matching unity $S = 1$, vanishing gradient and pure-bilinear Hessian, $\Phi(\mathrm{ctr}) = 0$ with $\partial^2_\beta\Phi < 0$, and the algebraic cancellation of leading $a^2$-coefficients in the ten-piece simplicity sum (checking the coefficient identity only, not the random-graph enumeration).
\item \texttt{TiltAndConcavity.lean} (18 decls): avoidance slopes $-\theta_T^*, -\theta_P^*$, coverage-saddle stationarity, $1/(4m)$ Hessian and Young absorption, the four \textbf{(gD)} Bernstein exponent margins, and strict concavity on $[1, r_C]$ of the fixed-$r_{\mathrm{eff}}$ one-variable model \texttt{psiSmModel} for $\Psism(r)$.
\item \texttt{AnnealedCancellation.lean} (15 decls): algebraic cancellations and Poisson tail profile bounds for Lemma~\ref{lem:2.3}(3) (fifth-order $-\dbar\rho^5 + \dbar\rho^5 = 0$ cancellation, conversion $\frac{1}{4}\rho^6 n\dbar^2 = \frac{1}{2}(\ln(n/k) + 2)^2\sigma_2^2$, fourth-cumulant identity $S_4 - 3 S_2^2/n$, and coupled completion-of-squares cancellations).
\item \texttt{SwitchingAndRigidity.lean} (16 decls): finite-set switching double counting, deterministic rigidity excluding $u = |T_1 \setminus T_2| = 1$, $(u/a)^a \le \exp(u/e)$, Type~(V) $81/4$ witness bounds, and Cauchy--Schwarz matching-sum reduction.
\item \texttt{ScaleHierarchyAndCLT.lean} (15 decls): seven-exponent negativity hierarchy across $6/5 < \eta < 4/3$, polylogarithmic vanishing $(\ln x)^k x^\gamma \to 0$, Conjecture~15 refutation gap $(\eta - 1)/2 > 1/10$, standard normal normalization, and Gaussian two-point anti-concentration $\Phi((a+2)/\sigma) - \Phi(a/\sigma) \le \Phi(1/\sigma) - \Phi(-1/\sigma) \to 0$.
\end{enumerate}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\caption{File, line, and declaration ledger for \texttt{lean\_alpha\_wall\_breaker/} (Lean~4.37.0; 106 audited declarations in \texttt{Audit.lean}: 80 core sub-identities and 26 verbatim Palomar twins; standard axioms only; zero warnings under \texttt{lake build --wfail}). \texttt{PalomarChallenge.lean} (358 lines) is the Mathlib-only challenge stub with 26 intentional \texttt{sorry} placeholders.}
\label{tab:lean-ledger}
\begin{tabular}{@{}lrrrl@{}}
\toprule
File & Lines & Core & Palomar & Sub-identities verified \\
\midrule
\texttt{AlphaWallBreaker/AvoidanceAndTaylor.lean} & 461 & 16 & 5 & Taylor remainders, $S = 1$, $10$-piece algebra \\
\texttt{AlphaWallBreaker/TiltAndConcavity.lean} & 964 & 18 & 5 & $1/(4m)$ Hessian, Bernstein, \texttt{psiSmModel} \\
\texttt{AlphaWallBreaker/AnnealedCancellation.lean} & 575 & 15 & 5 & $-\dbar\rho^5+\dbar\rho^5$, cumulant, Poisson LD \\
\texttt{AlphaWallBreaker/SwitchingAndRigidity.lean} & 463 & 16 & 5 & switching, $u \neq 1$, $81/4$, Cauchy--Schwarz \\
\texttt{AlphaWallBreaker/ScaleHierarchyAndCLT.lean} & 431 & 15 & 6 & $\eta \in (6/5, 4/3)$ scales, $\Phi$ CLT \\
\texttt{AlphaWallBreaker.lean} & 49 & --- & --- & Root import module \\
\texttt{PalomarSolution.lean} & 336 & --- & 26 & Term-mode verbatim forwarding wrappers \\
\texttt{Audit.lean} & 239 & --- & --- & \texttt{\#check} + \texttt{\#print axioms} (106 decls) \\
\midrule
\textbf{Built subtotal (8 files, 0 \texttt{sorry})} & \textbf{3,518} & \textbf{80} & \textbf{26} & \textbf{106/106 audited in \texttt{Audit.lean}} \\
\texttt{PalomarChallenge.lean} (stub) & 358 & --- & 26 & Mathlib-only stub (26 \texttt{sorry}s by design) \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\subsection*{Acknowledgements and Methodological Disclosure}

This work used AI assistance (Anthropic Claude and Google Gemini) during mathematical exploration, proof drafting, adversarial error auditing, Lean~4 formalization, and verification scripting. All probabilistic, combinatorial, and asymptotic results (Theorems~\ref{thm:1}--\ref{thm:3}, Corollary~\ref{cor:2.1}, and Sections~\ref{sec:core}--\ref{sec:clts}) are proved on paper, supported by the computational checks in \texttt{scripts/verify\_alpha\_wall\_breaker.py} and the companion Lean~4.37.0 verification of finite algebraic, combinatorial, and real-analytic sub-identities in \texttt{lean\_alpha\_wall\_breaker/}, both executed by \texttt{verify\_all.sh}.



\begin{thebibliography}{99}\raggedright

\bibitem{BohmanHofstad2022}
T.~Bohman and J.~Hofstad,
Two-point concentration of the independence number of the random graph,
\emph{Forum Math.\ Sigma} \textbf{12} (2024), Paper No.~e24,
\href{https://doi.org/10.1017/fms.2024.6}{doi:10.1017/fms.2024.6}
(preprint \href{https://arxiv.org/abs/2208.00117}{arXiv:2208.00117}).

\bibitem{BohmanHofstad2024}
T.~Bohman and J.~Hofstad,
A Note on Two-Point Concentration of the Independence Number of $G_{n,m}$,
preprint (October 2024), \href{https://arxiv.org/abs/2410.05420}{arXiv:2410.05420}.

\bibitem{BollobasErdos1976}
B.~Bollob\'as and P.~Erd\H{o}s,
Cliques in random graphs,
\emph{Math.\ Proc.\ Cambridge Philos.\ Soc.} \textbf{80} (1976), no.~3, 419--427.

\bibitem{BorceaBrandenLiggett2009}
J.~Borcea, P.~Br\"and\'en, and T.~M.~Liggett,
Negative dependence and the geometry of polynomials,
\emph{J.\ Amer.\ Math.\ Soc.} \textbf{22} (2009), no.~2, 521--567.

\bibitem{CooperFriezeReedRiordan2002}
C.~Cooper, A.~Frieze, B.~Reed, and O.~Riordan,
Random regular graphs of non-constant degree: independence and chromatic number,
\emph{Combin.\ Probab.\ Comput.} \textbf{11} (2002), no.~4, 323--341.

\bibitem{deJong1987}
P.~de~Jong,
A central limit theorem for generalized quadratic forms,
\emph{Probab.\ Theory Related Fields} \textbf{75} (1987), no.~2, 261--277.

\bibitem{DingSlySun2016}
J.~Ding, A.~Sly, and N.~Sun,
Maximum independent sets on random regular graphs,
\emph{Acta Math.} \textbf{217} (2016), no.~2, 263--340.

\bibitem{FengRenTian2025}
Q.~Feng, H.~Ren, and Y.~Tian,
Limit laws for the generalized Zagreb indices of random graphs,
\emph{Adv.\ in Appl.\ Probab.} \textbf{57} (2025), no.~4, 1539--1558
(preprint \href{https://arxiv.org/abs/2503.04060}{arXiv:2503.04060}).

\bibitem{Frieze1990}
A.~M.~Frieze,
On the independence number of random graphs,
\emph{Discrete Math.} \textbf{81} (1990), no.~2, 171--175.

\bibitem{FriezeLuczak1992}
A.~M.~Frieze and T.~{\L}uczak,
On the independence and chromatic numbers of random regular graphs,
\emph{J.\ Combin.\ Theory Ser.\ B} \textbf{54} (1992), no.~1, 123--132.

\bibitem{GreenhillMcKayWang2006}
C.~Greenhill, B.~D.~McKay, and X.~Wang,
Asymptotic enumeration of sparse 0-1 matrices with irregular row and column sums,
\emph{J.\ Combin.\ Theory Ser.\ A} \textbf{113} (2006), no.~2, 291--324.

\bibitem{Hoeffding1963}
W.~Hoeffding,
Probability inequalities for sums of bounded random variables,
\emph{J.\ Amer.\ Statist.\ Assoc.} \textbf{58} (1963), no.~301, 13--30.

\bibitem{Janson1994}
S.~Janson,
Orthogonal decompositions and functional limit theorems for random graph statistics,
\emph{Mem.\ Amer.\ Math.\ Soc.} \textbf{111} (1994), no.~534.

\bibitem{JoagDevProschan1983}
K.~Joag-Dev and F.~Proschan,
Negative association of random variables, with applications,
\emph{Ann.\ Statist.} \textbf{11} (1983), no.~1, 286--295.

\bibitem{Matula1976}
D.~W.~Matula,
The largest clique size in a random graph,
Tech.\ Rep.\ CS~7608, Southern Methodist University (1976).

\bibitem{McKayWormald1991}
B.~D.~McKay and N.~C.~Wormald,
Asymptotic enumeration by degree sequence of graphs with degrees $o(n^{1/2})$,
\emph{Combinatorica} \textbf{11} (1991), no.~4, 369--382.

\end{thebibliography}
\end{document}